\documentclass[10pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,mathrsfs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=442pt,textheight=659pt,headsep=16pt,headheight=12pt,top=76pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered,pdfusetitle]{hyperref}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}

\newcommand{\CC}{\mathbb C}\newcommand{\QQ}{\mathbb Q}\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}\newcommand{\AAA}{\mathbb A}\newcommand{\PP}{\mathbb P}
\newcommand{\GG}{\mathbb G}
\newcommand{\cC}{\mathcal C}\newcommand{\cD}{\mathcal D}\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}\newcommand{\cU}{\mathcal U}\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}\newcommand{\cL}{\mathcal L}\newcommand{\cV}{\mathcal V}
\newcommand{\cO}{\mathcal O}\newcommand{\cM}{\mathcal M}\newcommand{\cX}{\mathcal X}
\newcommand{\cF}{\mathcal F}\newcommand{\cW}{\mathcal W}\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}\newcommand{\cN}{\mathcal N}\newcommand{\cQ}{\mathcal Q}
\newcommand{\fM}{\mathfrak M}\newcommand{\fD}{\mathfrak D}\newcommand{\fm}{\mathfrak m}
\newcommand{\fg}{\mathfrak g}\newcommand{\fh}{\mathfrak h}\newcommand{\fso}{\mathfrak{so}}
\newcommand{\op}{\mathrm{op}}\newcommand{\env}{\mathrm e}
\newcommand{\id}{\mathrm{id}}
\newcommand{\HH}{\mathrm{HH}}\newcommand{\HP}{\mathrm{HP}}
\newcommand{\ch}{\operatorname{ch}}\newcommand{\td}{\operatorname{td}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\tr}{\operatorname{tr}}\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Perf}{\operatorname{Perf}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}\newcommand{\RGamma}{\mathbf R\Gamma}
\newcommand{\cHom}{\mathbf R\mathcal{H}om}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\MC}{\operatorname{MC}}\newcommand{\KS}{\operatorname{KS}}
\newcommand{\At}{\operatorname{At}}\newcommand{\cone}{\operatorname{cone}}
\newcommand{\rad}{\operatorname{rad}}\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}\newcommand{\pr}{\operatorname{pr}}
\renewcommand{\hom}{\operatorname{hom}}\newcommand{\ext}{\operatorname{ext}}

\renewcommand{\Re}{\operatorname{Re}}\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\sfs}{\mathsf s}\newcommand{\sft}{\mathsf t}
\newcommand{\sfA}{\mathsf A}\newcommand{\sfE}{\mathsf E}\newcommand{\sfD}{\mathsf D}
\newcommand{\EE}{\mathbb E}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Stability conditions and deformations of Calabi--Yau categories]{Stability conditions and deformations\\ of $2$-Calabi--Yau categories}
\author{Buer Baji}
\address{Qiuzheng College, Tsinhua University}
\email{buerbajimath@gmail.com}
\hypersetup{pdfauthor={Buer Baji},pdftitle={Stability conditions and deformations of 2-Calabi--Yau categories}}
\begin{document}
\begin{abstract}
Let $\cC$ be a smooth proper connected $2$-Calabi--Yau dg category over $\CC$ admitting a
locally finite Bridgeland stability condition with the support property with respect to a
lattice of finite rank. We show that the Hochschild numbers of $\cC$ are those of a K3
surface or those of an abelian surface, and that the formal moduli problem defined by the
Hochschild cochains of $\cC$ is equivalent to that of the corresponding surface. We
construct deformations of $\cC$ over all infinitesimal neighborhoods of the origin of a
formal disc of dimension $22$ or $6$, and we give a criterion for $\cC$ to be deformation
equivalent to the derived category of a surface. If $\cC$ has the Hochschild numbers of
a K3 surface and admits a projective four-dimensional moduli space of simple objects,
then $\cC$ is deformation equivalent to the derived category of a K3 surface.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

The derived category of a K3 surface or of an abelian surface is a smooth proper
$2$-Calabi--Yau category which carries Bridgeland stability conditions \cite{Bri08}. In this
paper, we study the converse problem for an arbitrary smooth proper $2$-Calabi--Yau category
$\cC$ over $\CC$ with a stability condition: we determine the Hochschild numbers and the formal
deformation theory of $\cC$, and we give criteria for $\cC$ to be deformation equivalent to the
derived category of a surface.

\subsection{Main results}
Throughout this paper, a \emph{dg category} is a small, pretriangulated, idempotent-complete dg
category over $\CC$. For a smooth proper dg category $\cD$, we put
$\HH^i(\cD)\coloneqq\Ext^i_{\cD^\env}(\cD,\cD)$, where $\cD^\env\coloneqq\cD^\op\otimes\cD$, we write
$\HH_i(\cD)$ for its Hochschild homology and $h_i(\cD)\coloneqq\dim_\CC\HH_i(\cD)$.

\begin{definition}\label{def:cy}
A \emph{connected $2$-Calabi--Yau category} is a smooth proper dg category $\cC$ such that
$\HH^0(\cC)=\CC$ and such that the Serre functor of $\cC$ is isomorphic to $[2]$ as an
enhanced functor, that is, $\cC^\vee\cong\cC[2]$ in $\Perf(\cC^\env)$ for the dual bimodule
$\cC^\vee\coloneqq\Hom_\CC(\cC,\CC)$.
\end{definition}

\begin{definition}\label{def:support}
Let $\sigma=(Z,\cP)$ be a locally finite stability condition \cite{Bri07} on the homotopy
category of a dg category $\cC$, and let $v\colon K_0(\cC)\to\Lambda$ be a homomorphism to a
free abelian group of finite rank. Fix a norm $\|\cdot\|$ on $\Lambda_\RR$. We say that
$\sigma$ satisfies the \emph{support property with respect to $v$} if $Z$ factors through $v$
and there is $C>0$ such that $\|v(E)\|\le C|Z(E)|$ for every $\sigma$-semistable object $E$.
\end{definition}

Our first result determines the Hochschild numbers.

\begin{theorem}\label{thm:main}
Let $\cC$ be a connected $2$-Calabi--Yau category admitting a locally finite stability
condition which satisfies the support property with respect to a homomorphism
$v\colon K_0(\cC)\to\Lambda$. Then $h_i(\cC)=0$ for $|i|>2$, and exactly one of the following holds.
\begin{enumerate}
\item $(h_{-2}(\cC),h_{-1}(\cC),h_0(\cC),h_1(\cC),h_2(\cC))=(1,0,22,0,1)$.
\item $(h_{-2}(\cC),h_{-1}(\cC),h_0(\cC),h_1(\cC),h_2(\cC))=(1,4,6,4,1)$, and the natural map
$\bigwedge^\bullet\HH^1(\cC)\to\HH^\bullet(\cC)$ is an isomorphism of graded algebras.
\end{enumerate}
\end{theorem}

We say that $\cC$ is of \emph{K3 type} in case \textup{(a)} and of \emph{abelian type} in case
\textup{(b)}. If $X$ is a projective K3 surface (resp.\ an abelian surface), then $\Perf(X)$
satisfies the assumptions of Theorem~\ref{thm:main} and is of K3 type (resp.\ of abelian
type) by Proposition~\ref{prop:occur}.

Next we consider formal deformations. Let $\fg_\cC\coloneqq C^\bullet(\cC)[1]$ be the dg Lie
algebra of shifted Hochschild cochains of $\cC$. For a local Artin $\CC$-algebra $A$ with
maximal ideal $\fm_A$ and residue field $\CC$, we put
$\fD_\cC(A)\coloneqq\MC_\bullet(\fg_\cC\otimes\fm_A)$, where $\MC_\bullet$ is the
Maurer--Cartan simplicial set \cite{Get09}. For a ring $A$, an $A$-linear category
is \emph{$2$-Calabi--Yau over $A$} if it is smooth and proper over $A$ and if there is a section
of $\HH_2(\cC_A/A)$ inducing an isomorphism between the inverse dualizing bimodule of $\cC_A$
and $\cC_A[-2]$.

\begin{theorem}\label{thm:formal}
Let $\cC$ be as in Theorem~\ref{thm:main}, and put $b\coloneqq\dim\HH^2(\cC)\in\{22,6\}$.
\begin{enumerate}
\item The dg Lie algebra $\fg_\cC$ is homotopy abelian. In particular, there is a weak equivalence
$\fD_\cC(A)\simeq\fD_{\Perf(X)}(A)$, natural in $A$, where $X$ is any projective K3 surface if
$\cC$ is of K3 type and any abelian surface if $\cC$ is of abelian type.
\item There is an isomorphism $\pi_0\fD_\cC(A)\cong\HH^2(\cC)\otimes\fm_A$, natural in $A$.
\item Put $R\coloneqq\CC[[t_1,\dots,t_b]]$ with maximal ideal $\fm$ and
$R_k\coloneqq R/\fm^{k+1}$. There is a compatible system $(\cC_k)_{k\ge0}$ of
$2$-Calabi--Yau categories over $R_k$ such that $\cC_0=\cC$ and such that the Kodaira--Spencer
map $(\fm/\fm^2)^\vee\to\HH^2(\cC)$ of $\cC_1$ is an isomorphism.
\end{enumerate}
\end{theorem}

We now turn to deformations over algebraic bases.

\begin{definition}\label{def:defeq}
Two dg categories $\cC$ and $\cC'$ are \emph{deformation equivalent} if there are dg categories
$\cC=\cC_0,\cC_1,\dots,\cC_N=\cC'$ and, for each $1\le i\le N$, a connected complex variety
$S_i$, points $s_i,s_i'\in S_i(\CC)$ and a smooth proper $S_i$-linear category whose fibers at
$s_i$ and $s_i'$ are Morita equivalent to $\cC_{i-1}$ and $\cC_i$, respectively.
\end{definition}

For an algebraic space $X$ and a class $\alpha\in H^2(X,\GG_m)$, we write $\Perf(X,\alpha)$ for
the dg category of $\alpha$-twisted perfect complexes on $X$.

\begin{theorem}\label{thm:classes}
The following hold.
\begin{enumerate}
\item The dg categories $\Perf(X,\alpha)$, where $X$ is a projective K3 surface and
$\alpha\in\Br(X)$, are pairwise deformation equivalent.
\item The dg categories $\Perf(X,\alpha)$, where $X$ is an abelian surface and
$\alpha\in\Br(X)$, are pairwise deformation equivalent.
\item If $\cC$ and $\cC'$ satisfy the assumptions of Theorem~\ref{thm:main} and are
deformation equivalent, then $\dim\HH^2(\cC)=\dim\HH^2(\cC')$.
\end{enumerate}
\end{theorem}

An object $E$ of a dg category is \emph{simple} if $\End(E)=\CC$ and $\Ext^i(E,E)=0$ for
$i<0$. We put $\hom^i(E,F)\coloneqq\dim\Ext^i(E,F)$,
$\ext^1(E,F)\coloneqq\hom^1(E,F)$ and $\chi(E,F)\coloneqq\sum_i(-1)^i\hom^i(E,F)$.

\begin{theorem}\label{thm:global}
Let $\cC$ be as in Theorem~\ref{thm:main}. The following are equivalent.
\begin{enumerate}
\item $\cC$ is deformation equivalent to $\Perf(X)$ for a projective surface $X$ which is a
K3 surface or an abelian surface.
\item There are a dg category $\cC'$ which is deformation equivalent to $\cC$ and satisfies
the assumptions of Theorem~\ref{thm:main}, and a simple object $E$ of $\cC'$ with $\ext^1(E,E)=2$.
\item There are a dg category $\cC'$ which is deformation equivalent to $\cC$ and satisfies
the assumptions of Theorem~\ref{thm:main}, a locally finite stability condition
$\sigma'=(Z',\cP')$ on $\cC'$, $\phi\in\RR$ and $0\ne P\in\cP'(\phi)$ such that $\chi(P,S)=0$ for
every $\sigma'$-stable factor $S$ of $P$.
\end{enumerate}
Moreover, if $\cC$ itself contains a simple object $E$ with $\ext^1(E,E)=2$, then
$\cC\simeq\Perf(X,\alpha)$ for a projective surface $X$ which is a K3 surface or an abelian
surface and a class $\alpha\in\Br(X)$.
\end{theorem}

Our last result concerns categories of K3 type with a moduli space of dimension four.

\begin{definition}\label{def:family}
Let $\cC$ be a connected $2$-Calabi--Yau category. A \emph{simple family} of dimension $2n$ in
$\cC$ is a triple $(M,\alpha,\cU)$, where $M$ is a smooth connected proper complex algebraic
space of dimension $2n\ge2$, $\alpha\in H^2(M,\GG_m)$, and $\cU\in\cC\otimes\Perf(M,\alpha)$,
such that the following hold for all $x,y\in M(\CC)$.
\begin{enumerate}
\item $\Ext^i(\cU_x,\cU_y)=0$ for $i<0$, $\Hom(\cU_x,\cU_x)=\CC$, and $\Hom(\cU_x,\cU_y)=0$ if $x\ne y$.
\item The Kodaira--Spencer map $\KS_x\colon T_xM\to\Ext^1(\cU_x,\cU_x)$ is an isomorphism.
\end{enumerate}
\end{definition}

Here $\cU_x$ denotes the fiber of $\cU$ at $x$, which is well defined up to isomorphism.
Under the assumptions of Theorem~\ref{thm:main}, a simple family exists by
Corollary~\ref{cor:produce}.

\begin{theorem}\label{thm:K3}
Let $\cC$ be a connected $2$-Calabi--Yau category with $\HH^1(\cC)=0$, and let
$(M,\alpha,\cU)$ be a simple family of dimension $2n\ge4$ in $\cC$ such that $M$ is projective.
\begin{enumerate}
\item There are a smooth connected complex variety $S$, a smooth proper $S$-linear category
$\cC_S$ whose fibers are connected $2$-Calabi--Yau categories, and points $o,s\in S(\CC)$ such
that $\cC_o\simeq\cC$ and such that the quadratic space $(N(\cC_s)_\QQ,-\chi)$ has rank $22$ and
signature $(2,20)$.
\item If $n=2$, then $\cC$ is deformation equivalent to $\Perf(X)$ for a projective K3 surface $X$.
\end{enumerate}
\end{theorem}

Here $N(\cC)\coloneqq K_0(\cC)/\rad\chi$ is the numerical Grothendieck group. If $\cC$ is as in
Theorem~\ref{thm:main}, the assumption $\HH^1(\cC)=0$ means that $\cC$ is of K3 type.

\subsection{Sketch of the proofs}
The assumptions of Theorem~\ref{thm:main} do not bound the numbers
$\ext^1(E,E)=2-\chi(E,E)$ for $\sigma$-stable objects $E$ with a fixed central charge, since
$\chi$ need not factor through $v$. The following result, proved in
Sections~\ref{sec:mass}--\ref{sec:descent}, provides a stability condition for which these numbers
are bounded.

\begin{theorem}\label{thm:allstable}
Let $\cC$ be as in Theorem~\ref{thm:main}. There is a locally finite stability condition
$\tau=(Z_\tau,\cP_\tau)$ on $\cC$ such that $Z_\tau(K_0(\cC))\subset\CC$ is discrete and such that,
for every $z\in\CC$, the set $\{[E]\in N(\cC)\mid E\ \text{is $\tau$-stable and}\ Z_\tau(E)=z\}$
is finite.
\end{theorem}

To prove Theorem~\ref{thm:allstable}, we consider all stability conditions with discrete central
charge on a lattice $\Gamma$ which surjects onto $N(\cC)$, together with their support homomorphisms
$v\colon\Gamma\to\Lambda$. On $\Gamma_\RR$ we use the form $\pair xy\coloneqq-\chi(x,y)$, and for a
subspace $V\subset\Gamma_\RR$ we write $i(V)$ for the maximal dimension of a subspace of $V$ on
which this form is positive semidefinite. We choose a stability condition for which $i(\ker v_\RR)$,
and then $\dim\ker v_\RR$, is minimal. If Theorem~\ref{thm:allstable} fails, we construct a sector
of central charges and a subspace $F\subset\Gamma_\RR$ such that the classes of the stable objects
in the sector lie in $F\cup F^\perp$ (Proposition~\ref{prop:sector}). After minimizing $\dim F$, we
show that $F$ is unchanged under small deformations of the central charge
(Proposition~\ref{prop:persist}), and we deduce that a modification of the real part of the central
charge decreases $i(\ker v_\RR)$, which is a contradiction.

Theorem~\ref{thm:allstable} and the theory of good moduli spaces \cite{HR25} yield a simple
family $(M,\alpha,\cU)$ in $\cC$ (Proposition~\ref{prop:produce}). If $\dim M=2$, then
$\cC\simeq\Perf(M,\alpha^{-1})$ (Lemma~\ref{lem:surface}). If $\dim M=2n\ge4$, the relative $\Ext$
complex $\cE$ of $\cU$ on $M\times M$ satisfies $c_{2n}(\cE)=[\delta(M)]$ for the diagonal
$\delta\colon M\to M\times M$, and $c_j(\cE)=0$ for $j=2n-1$ and $j>2n$, as in \cite{Mar02}. Since
$\ch(\cE)$ is the kernel of a correspondence which factors through $\HH_*(\cC)$, these identities relate the Hodge numbers of $M$ to the Hochschild numbers of
$\cC$: we obtain $\dim\HH^1(\cC)=h^{1,0}(M)$, and, if this number vanishes,
$\dim\HH^2(\cC)=b_2(M)-1$ (Section~\ref{sec:moduli}). In the latter case, $H^2(M,\QQ)$ carries a
quadratic form $q_M$ satisfying the Fujiki relation, and $\ch(\cE)$ is invariant under
$\fso(q_M)$ (Section~\ref{sec:orth}). The identities for $c_{2n}(\cE)$ and $c_{2n+2}(\cE)$ then force
$b_2(M)=23$ (Section~\ref{sec:moments}). The vanishing $h_i(\cC)=0$ for $|i|>2$ follows from a
vanishing theorem for Hochschild traces of nilpotent endomorphisms (Theorem~\ref{thm:nil}).

Theorem~\ref{thm:formal} follows from Theorem~\ref{thm:main}, the Bogomolov--Tian--Todorov theorem
for Calabi--Yau categories \cite{Iwa22} and the removal of curvature of \cite{LVdB15}
(Section~\ref{sec:marked}). For Theorem~\ref{thm:global}, we show that a simple object $E$ with
$\ext^1(E,E)=2$ produces a simple family of dimension two (Section~\ref{sec:recogn}). For
Theorem~\ref{thm:K3}, we deform $\cC$ together with the polarized variety $M$, using that the unit
$\id_\cC\to\Phi\Phi^L$ of the transform $\Phi\colon\Perf(M,\alpha^{-1})\to\cC$ with kernel $\cU$ splits
(Sections~\ref{sec:effect}--\ref{sec:four}).

\subsection{Conventions}\label{subsec:conv}
We work over $\CC$. All functors are derived. For a scheme $S$, we use $S$-linear
categories and their base change, smoothness and properness as in \cite[Section~2]{Per22}
and \cite[Section~4]{HP24}; the fiber of an $S$-linear category $\cC_S$ at $s\in S(\CC)$ is denoted
by $\cC_s$. For a dg category $\cC$ and an algebraic space $T$, an object of $\cC\otimes\Perf(T)$
is called a \emph{family} of objects of $\cC$ over $T$. For a class $\alpha\in H^2(X,\GG_m)$ on an
algebraic space $X$ represented by a $\GG_m$-gerbe $\cX\to X$, the category $\Perf(X,\alpha)$
consists of the perfect complexes on $\cX$ on which the inertia acts with weight one
\cite[Section~2.2]{HP24}. We write $K_0(\cC)$ for the Grothendieck group, $[E]$ for the class of
an object $E$ in $K_0(\cC)$ and in its quotients, and $\pair xy\coloneqq-\chi(x,y)$. For a smooth
proper dg category $\cD$, the Chern character $\ch\colon K_0(\cD)\to\HH_0(\cD)$ and the perfect
pairing on $\HH_*(\cD)$ computing $\chi$ are those of \cite{Shk13}. For a smooth projective
variety $Y$, we put $H^{p,q}(Y)\coloneqq H^q(Y,\Omega^p_Y)$, and we identify $\HH_i(\Perf(Y))$ with
$\bigoplus_{p-q=i}H^{p,q}(Y)$ by the Hochschild--Kostant--Rosenberg isomorphism followed by the
multiplication with $\sqrt{\td(Y)}$. The kernel $\cK\in\Perf(Y'\times Y)$ of a functor
$\Perf(Y)\to\Perf(Y')$ is written with the target as the first factor; by
\cite[Theorem~1.2]{MS09}, the induced map $\HH_*(\Perf(Y))\to\HH_*(\Perf(Y'))$ is then
$\beta\mapsto\pr_{1*}(\ch(\cK)\sqrt{\td(Y'\times Y)}\cdot\pr_2^*\beta)$, and we say that it is given by
the correspondence $\ch(\cK)\sqrt{\td(Y'\times Y)}$.

\section{Stable objects of bounded mass}\label{sec:mass}

In this section, $\cC$ is a connected $2$-Calabi--Yau category and $\sigma=(Z,\cP)$ is a locally
finite stability condition on $\cC$. The goal is to prove Theorem~\ref{thm:properness}, which shows
that a bound for the numbers $\ext^1(S,S)$ of the $\sigma$-stable objects $S$ is equivalent to a
bound for the dimensions of the spaces $\Ext^i(E,F)$ in terms of the masses of $E$ and $F$, and to
the finiteness of the numerical classes of the stable objects of bounded central charge.

\subsection{The numerical Grothendieck group}
Serre duality gives $\Ext^i(E,F)\cong\Ext^{2-i}(F,E)^\vee$ for all $E,F\in\cC$, so $\chi$ is
symmetric. If $E$ is simple, then $\hom^0(E,E)=\hom^2(E,E)=1$ and the Serre pairing
$\Ext^1(E,E)\times\Ext^1(E,E)\to\Ext^2(E,E)\cong\CC$ is nondegenerate and alternating. Hence
\begin{equation}\label{eq:tangent}
\ext^1(E,E)=2-\chi(E,E)\in2\ZZ_{\ge0}\quad\text{for every simple object }E .
\end{equation}

\begin{lemma}\label{lem:numeric}
The group $N(\cC)$ is free of finite rank. If $y_1,\dots,y_r\in K_0(\cC)$ map to a basis of
$N(\cC)_\QQ$, then the homomorphism $N(\cC)\to\ZZ^r$, $x\mapsto(\chi(x,y_j))_{j}$, is injective.
\end{lemma}
\begin{proof}
By the Hirzebruch--Riemann--Roch formula of \cite{Shk13}, $\chi(E,F)$ is the value at
$(\ch(E),\ch(F))$ of a bilinear form on $\HH_0(\cC)$. If the classes of $x_1,\dots,x_k\in K_0(\cC)$
in $N(\cC)_\QQ$ are linearly independent, there are $y_1,\dots,y_k\in K_0(\cC)$ with
$\det(\chi(x_i,y_j))\ne0$, so $\ch(x_1),\dots,\ch(x_k)$ are linearly independent in $\HH_0(\cC)$. Hence
$\dim N(\cC)_\QQ\le h_0(\cC)$. If $y_1,\dots,y_r$ are as in the statement and $\chi(x,y_j)=0$ for all $j$, then
$\chi(x,y)=0$ for all $y\in K_0(\cC)$, so $x=0$ in $N(\cC)$. Thus $N(\cC)$ is a subgroup of $\ZZ^r$.
\end{proof}

\begin{lemma}\label{lem:nofinite}
The heart of a bounded t-structure on $\cC$ is not of finite length. In particular,
$Z(K_0(\cC))$ spans $\CC$ over $\RR$.
\end{lemma}
\begin{proof}
Suppose that the heart $\cA$ of a bounded t-structure is of finite length, and let $G$ be a
classical generator of $\cC$. The objects of $\cC$ whose cohomology objects are finite
extensions of the simple factors $S_1,\dots,S_k$ of $\bigoplus_i H^i_\cA(G)$ form a thick
subcategory containing $G$. Hence $S_1,\dots,S_k$ are all the simple objects of $\cA$, and
$S\coloneqq\bigoplus_jS_j$ is a classical generator. Let $E$ be a strictly unital minimal
$A_\infty$-model of $\RHom(S,S)$ over $\CC^k$. Then $E^i=0$ for $i<0$ and $E^0=\CC^k$, so
$E^{>0}$ is an $A_\infty$-ideal and the simple $E$-modules $\CC_j\coloneqq E/E^{>0}\cdot e_j$
have finite-dimensional cohomology. Since $E$ is smooth, they are perfect. Under
$\cC\simeq\Perf(E)$, $X\mapsto\RHom(S,X)$, the module $\CC_1$ corresponds to an object $P\ne0$
with $\Ext^i(S_j,P)=0$ for all $i\ne0$ and all $j$. Let $l\le h$ be the minimal and maximal
integers with $H^l_\cA(P)\ne0\ne H^h_\cA(P)$. A simple subobject $S_j\subset H^l_\cA(P)$ gives
$\Ext^l(S_j,P)\ne0$, so $l=0$. A simple quotient $H^h_\cA(P)\to S_j$ gives
$0\ne\Hom(P,S_j[-h])\cong\Ext^{h+2}(S_j,P)^\vee$, so $h=-2<l$, a contradiction.

If $Z(K_0(\cC))\subset\RR z$ for some $z\in\CC$, then $\cP(\phi)=\cP((\phi-1,\phi])$ for some
$\phi$. This is the heart of a bounded t-structure, and it is of finite length since $\sigma$ is
locally finite.
\end{proof}

\subsection{Homomorphisms between stable objects}
For $E\in\cC$ with Harder--Narasimhan factors $A_1,\dots,A_k$, the \emph{mass} of $E$ is
$m_\sigma(E)\coloneqq\sum_i|Z(A_i)|$. For $\sigma$-stable objects $A,B$, we write $\phi(A)$ for
the phase of $A$ and put $\Delta(A,B)\coloneqq\Im(\overline{Z(A)}Z(B))$. We consider the following
conditions.
\begin{description}[leftmargin=2.7em,itemsep=2pt,topsep=3pt,parsep=0pt]
\item[(F)] For every $r>0$, the set $\{Z(S)\mid S\ \text{is $\sigma$-stable and}\ |Z(S)|\le r\}$ is finite.
\item[(D)] For every $r>0$, we have
$d(r)\coloneqq\sup\{\ext^1(S,S)\mid S\ \text{is $\sigma$-stable and}\ |Z(S)|\le r\}<\infty$.
\end{description}

\begin{lemma}\label{lem:cone}
Let $A,B$ be $\sigma$-stable objects with $\alpha\coloneqq\phi(A)$, $\beta\coloneqq\phi(B)$ and
$0<\beta-\alpha<1$. Let $0\ne f\in\Hom(A,B)$, let $C_f\coloneqq\cone(f)$, and let $F_1,\dots,F_k$
be the $\sigma$-stable factors of $C_f$, counted with multiplicity. Then:
\begin{enumerate}
\item $\beta<\phi(F_i)<\alpha+1$ for all $i$.
\item $\sum_i\Delta(A,F_i)=\Delta(A,B)$ and $\Delta(A,F_i)>0$ for all $i$.
\item $\sum_i|Z(F_i)|\le|Z(A)|+|Z(B)|$.
\item $\hom^0(A,B)\le1+\sum_i\hom^0(A,F_i)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The triangle $B\to C_f\to A[1]\xrightarrow{f[1]}B[1]$ gives $C_f\in\cP([\beta,\alpha+1])$. If
$\phi(F_i)=\alpha+1$ for some $i$, there is a stable object $S$ with $\phi(S)=\alpha+1$ and a map
$0\ne g\colon S\to C_f$. Since $\Hom(S,B)=0$, the composition $S\to C_f\to A[1]$ is nonzero, hence
an isomorphism. Then $C_f\to A[1]$ has a section and $f=0$. The case $\phi(F_i)=\beta$ is dual.

(b) We have $\sum_iZ(F_i)=Z(B)-Z(A)$ and $\Im(\overline{Z(A)}Z(A))=0$, and
$\Delta(A,F_i)>0$ by \textup{(a)}.

(c) Let $\ell\colon\CC\to\RR$ be the $\RR$-linear form with $\ell(Z(B))=|Z(B)|$ and
$\ell(-Z(A))=|Z(A)|$. Then $\ell(z)\ge|z|$ for $z\in\RR_{\ge0}Z(B)+\RR_{\ge0}(-Z(A))$ by the
triangle inequality, and $Z(F_i)$ lies in this cone by \textup{(a)}. Hence
$\sum_i|Z(F_i)|\le\ell(Z(B)-Z(A))$.

(d) This follows from the exact sequence $\Hom(A,A)\to\Hom(A,B)\to\Hom(A,C_f)$.
\end{proof}

\begin{lemma}\label{lem:stablecone}
Let $A,B$ be as in Lemma~\ref{lem:cone}. If $C_f$ is $\sigma$-stable for every
$0\ne f\in\Hom(A,B)$, then $\hom^0(A,B)\le1+\ext^1(C_f,C_f)$ for every such $f$.
\end{lemma}
\begin{proof}
Put $h\coloneqq\hom^0(A,B)$, $P\coloneqq\PP(\Hom(A,B))$ and
$\cF\coloneqq\cone(A\boxtimes\cO_P(-1)\to B\boxtimes\cO_P)\in\cC\otimes\Perf(P)$, so that
$\cF_{[f]}\cong C_f$. The objects $C_f$ are stable of the same phase. Fix $p_0=[f_0]\in P$, put
$C_0\coloneqq C_{f_0}$ and $e\coloneqq\ext^1(C_0,C_0)$, and let
$T_0\coloneqq\{p\in P\mid\Hom(C_0,\cF_p)\ne0\}=\{p\in P\mid\cF_p\cong C_0\}$, which is closed.

We claim that $T_0$ is finite. Otherwise, there are a smooth projective curve $Y$ and a
nonconstant morphism $\nu\colon Y\to P$ with $\nu(Y)\subset T_0$. Since $\Ext^i(C_0,\cF_{\nu(y)})$
vanishes for $i<0$ and is one-dimensional for $i=0$, the sheaf
$L\coloneqq\cH^0(\cHom_Y(C_0\boxtimes\cO_Y,\nu^*\cF))$ is a line bundle which commutes with base
change, and the evaluation $C_0\boxtimes L\to\nu^*\cF$ is an isomorphism. Put
$d_Y\coloneqq\deg\nu^*\cO_P(1)>0$. Computing $[\RGamma(Y,\nu^*\cF)]\in K_0(\cC)$ in two ways gives
$\chi(\cO_Y)([B]-[A])+d_Y[A]=(\chi(\cO_Y)+\deg L)([B]-[A])$. Applying $Z$, we get
$d_YZ(A)=\deg(L)(Z(B)-Z(A))$, so $\Delta(A,B)=0$, a contradiction.

In a neighborhood $U$ of $p_0$, the complex $\cHom_P(C_0\boxtimes\cO_P,\cF)$ is isomorphic to a
complex $\cO_U\xrightarrow{g}\cO_U^{e}\to\cO_U$ in degrees $0,1,2$ with $g(p_0)=0$, by
\eqref{eq:tangent}. Then $T_0\cap U=\{g_1=\dots=g_e=0\}$, and Krull's height theorem gives
$0=\dim_{p_0}T_0\ge h-1-e$.
\end{proof}

\begin{proposition}\label{prop:hombound}
Assume \textup{(F)} and \textup{(D)}. For every $r>0$ there is $c(r)>0$ such that
$\hom^0(A,B)\le c(r)$ for all $\sigma$-stable objects $A,B$ with $|Z(A)|,|Z(B)|\le r$ and
$0<\phi(B)-\phi(A)<1$.
\end{proposition}
\begin{proof}
For $\rho>0$, let $\mathfrak z_\rho$ be the finite set in \textup{(F)}, and let
$\mu\coloneqq\min\{|Z(S)|\mid S\ \text{stable}\}>0$. Let $\delta>0$ be the minimum of the positive
elements of $\{\Im(\bar zz')\mid z,z'\in\mathfrak z_r\}$; if there is no such element, the statement
is empty. Put $r'\coloneqq r+r^3/\delta$,
$\mathfrak d\coloneqq\{\Im(\bar zz')\mid z\in\mathfrak z_r,\ z'\in\mathfrak z_{r'}\}\cap\RR_{>0}$,
$e\coloneqq1+d(r+r')$ and $\kappa\coloneqq(r+r')/\mu$. For stable objects $A,B'$ with $|Z(A)|\le r$
and $0<\phi(B')-\phi(A)<1$, put $\Psi(A,B')\coloneqq|Z(B')|+r\delta^{-1}\Delta(A,B')$ and
$j(A,B')\coloneqq\#\{x\in\mathfrak d\mid x\le\Delta(A,B')\}$. We define $c_1\coloneqq e$ and
$c_j\coloneqq\max(e,1+\kappa c_{j-1})$ for $j\ge2$, and we prove by induction on $j(A,B')$ that
\begin{equation}\label{eq:induction}
\Psi(A,B')\le r'\ \Longrightarrow\ \hom^0(A,B')\le c_{j(A,B')} .
\end{equation}
Since $\Psi(A,B)\le r'$ for $A,B$ as in the statement, this proves the proposition with
$c(r)\coloneqq c_{\#\mathfrak d}$.

Let $A,B'$ satisfy $\Psi(A,B')\le r'$, so that $|Z(B')|\le r'$ and $\Delta(A,B')\in\mathfrak d$. If
$C_f$ is stable for all $0\ne f\in\Hom(A,B')$, then $\hom^0(A,B')\le e$ by
Lemma~\ref{lem:stablecone}, since $|Z(C_f)|\le r+r'$. Otherwise, choose $f\ne0$ such that $C_f$ has
stable factors $F_1,\dots,F_k$ with $k\ge2$. By Lemma~\ref{lem:cone}, we have
$0<\phi(F_i)-\phi(A)<1$, $0<\Delta(A,F_i)<\Delta(A,B')$ and $k\le\kappa$. We claim that
$\Psi(A,F_i)\le\Psi(A,B')$. This is clear if $|Z(F_i)|\le|Z(B')|$. If $|Z(F_i)|>|Z(B')|$, then
$\sum_{l\ne i}|Z(F_l)|<|Z(A)|\le r$ by Lemma~\ref{lem:cone}\textup{(c)}, so
$\Delta(A,F_l)\ge\delta$ for $l\ne i$, and therefore $\Delta(A,F_i)\le\Delta(A,B')-\delta$ and
$|Z(F_i)|-|Z(B')|<r$, which proves the claim. Hence $\Delta(A,F_i)\in\mathfrak d$ and $1\le j(A,F_i)<j(A,B')$; in
particular, this case does not occur if $j(A,B')=1$. Since $c_j\le c_{j+1}$,
\eqref{eq:induction} for the pairs $(A,F_i)$ and Lemma~\ref{lem:cone}\textup{(d)} give
$\hom^0(A,B')\le1+\kappa c_{j(A,B')-1}$.
\end{proof}

\begin{lemma}\label{lem:generation}
For every $\phi\in\RR$, the group $K_0(\cC)$ is generated by the classes of the $\sigma$-stable
objects $S$ with $\phi(S)\notin\phi+\ZZ$.
\end{lemma}
\begin{proof}
Let $\Sigma$ (resp.\ $\Sigma'$) be the set of stable objects $S$ with $\phi(S)\in\phi+\ZZ$
(resp.\ $\phi(S)\notin\phi+\ZZ$), and let $K'\subset K_0(\cC)$ be the subgroup generated by the
classes of the objects of $\Sigma'$. Then $\Sigma'\ne\emptyset$ by Lemma~\ref{lem:nofinite}.
Let $S\in\Sigma$ and $S'\in\Sigma'$ with $\Ext^i(S,S')\ne0$ or $\Ext^i(S',S)\ne0$ for some $i$.
By Serre duality and after replacing $S'$ by a shift, we get stable objects $A,B$ with
$0<\phi(B)-\phi(A)<1$, $\Hom(A,B)\ne0$ and $\{A,B\}=\{S[l],S'\}$ for some $l$. For
$0\ne f\in\Hom(A,B)$, Lemma~\ref{lem:cone}\textup{(a)} shows that the stable factors of $C_f$ lie
in $\Sigma'$. Hence $[S]\in K'$, and $S$ lies in the thick subcategory $\cC'$ generated by $\Sigma'$.

Let $\Sigma''\subset\Sigma$ be the set of all $S$ with $\Ext^i(S,S')=0=\Ext^i(S',S)$ for all
$S'\in\Sigma'$ and all $i$, and let $\cC''$ be the thick subcategory generated by $\Sigma''$. Then
$\Sigma\smallsetminus\Sigma''\subset\cC'$, the subcategories $\cC'$ and $\cC''$ are orthogonal to each other, and
every object of $\cC$ is an iterated extension of stable objects. Hence $\cC=\cC'\oplus\cC''$ and
$\HH^0(\cC)=\HH^0(\cC')\oplus\HH^0(\cC'')$. Since $\HH^0(\cC)=\CC$ and $\cC'\ne0$, we get
$\Sigma''=\emptyset$, and therefore $K'=K_0(\cC)$.
\end{proof}

\begin{theorem}\label{thm:properness}
Assume \textup{(F)}. The following are equivalent.
\begin{enumerate}
\item Condition \textup{(D)} holds.
\item For every $r>0$ there is $c>0$ such that $\sum_i\hom^i(E,F)\le c$ for all $E,F\in\cC$ with
$m_\sigma(E)\le r$ and $m_\sigma(F)\le r$.
\item For every $r>0$, the set $N_r\coloneqq\{[S]\in N(\cC)\mid S\ \text{is $\sigma$-stable and}\ |Z(S)|\le r\}$ is finite.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(c)}$\Rightarrow$\textup{(a)} follows from \eqref{eq:tangent}, and
\textup{(b)}$\Rightarrow$\textup{(a)} follows by taking $E=F=S$.

\textup{(a)}$\Rightarrow$\textup{(c)}. Let $A,B$ be stable with $|Z(A)|,|Z(B)|\le\rho$ and
$0<\phi(B)-\phi(A)<1$. Then $\Ext^i(A,B)=0$ for $i\notin\{0,1\}$ and
$\ext^1(A,B)=\hom^0(B,A[1])$, so $\sum_i\hom^i(A,B)\le2c(\rho)$ by
Proposition~\ref{prop:hombound}. By \textup{(F)}, the set
$\{\phi(S)+\ZZ\mid S\ \text{stable},\ |Z(S)|\le r\}$ is finite. Fix $\phi$ in this set. By
Lemmas~\ref{lem:numeric} and~\ref{lem:generation}, there are stable objects $S_1,\dots,S_k$ with
$\phi(S_j)\notin\phi+\ZZ$ such that $N(\cC)\to\ZZ^k$, $x\mapsto(\chi(x,[S_j]))_j$, is injective. For
every stable $S$ with $|Z(S)|\le r$ and $\phi(S)\in\phi+\ZZ$, we have
$|\chi(S,S_j)|\le2c(\max(r,|Z(S_j)|))$. Hence $N_r$ is finite.

\textup{(a)}$\Rightarrow$\textup{(b)}. Let $S,S'$ be stable with $|Z(S)|,|Z(S')|\le r$. If
$\phi(S')-\phi(S)\notin\ZZ$, then $\sum_i\hom^i(S,S')\le2c(r)$. If $\phi(S')=\phi(S)+l$, then
$\hom^i(S,S'[-l])\le1$ for $i\in\{0,2\}$, $\hom^i(S,S'[-l])=0$ for $i\notin\{0,1,2\}$, and
$\ext^1(S,S'[-l])\le2+\max\{|\chi(x,y)|\mid x,y\in N_r\}$. Since an object of mass at most $r$ has
at most $r/\mu$ stable factors, each with central charge of absolute value at most $r$, this
proves \textup{(b)}.
\end{proof}

Condition \textup{(b)}, applied to a classical generator $E$, is the Hom bound of
\cite[Theorem~2.35(1)]{HR25}.

\section{Discrete central charges and sectors}\label{sec:sector}

In this section, we study stability conditions with discrete central charge on a
connected $2$-Calabi--Yau category $\cC$. The goal is to prove Propositions~\ref{prop:sector},
\ref{prop:minimal} and~\ref{prop:fourindex}: if the classes of the stable objects with a fixed central
charge are unbounded, then there is a sector of central charges whose stable objects are governed
by a subspace $F$, and the kernel of a minimal support homomorphism is compatible with $F$.

\subsection{Notation}
\begin{notation}\label{not:Gamma}
We fix a free abelian group $\Gamma$ of finite rank and surjections
$K_0(\cC)\to\Gamma\to N(\cC)$ whose composition is the quotient map. We write $[E]\in\Gamma$ for the
class of $E\in\cC$, and $\pair xy=-\chi(x,y)$ for the induced symmetric form on $\Gamma_\RR$. Its
radical is $\rad\coloneqq\ker(\Gamma_\RR\to N(\cC)_\RR)$. For a subspace $V\subset\Gamma_\RR$, we
denote by $i(V)$ the maximal dimension of a subspace of $V$ on which $\pair\cdot\cdot$ is positive
semidefinite; thus $i(V')\le i(V)$ if $V'\subset V$, and $i(V_1\oplus V_2)=i(V_1)+i(V_2)$ if
$V_1\perp V_2$. For $z,z'\in\CC$ we put $\det(z,z')\coloneqq\Im(\bar zz')$.

Let $\mathfrak S(\Gamma)$ be the set of pairs $(\sigma,v)$, where $\sigma=(Z,\cP)$ is a locally
finite stability condition on $\cC$ such that $Z$ factors through $\Gamma$, the subgroup
$Z(\Gamma)\subset\CC$ is discrete and $Z_\RR|_{\rad}$ is injective, and where $v\colon\Gamma\to\Lambda$
is a homomorphism to a free abelian group of finite rank such that $\sigma$ satisfies the support
property with respect to $K_0(\cC)\to\Gamma\xrightarrow{v}\Lambda$. For $(\sigma,v)\in\mathfrak S(\Gamma)$
we put $K_Z\coloneqq\ker Z_\RR$ and $K_v\coloneqq\ker v_\RR\subset K_Z$. We say that $(\sigma,v)$ is
\emph{minimal} if the pair $(i(K_v),\dim K_v)$ is minimal for the lexicographic order among all
elements of $\mathfrak S(\Gamma)$.
\end{notation}

By Lemma~\ref{lem:nofinite}, $Z(\Gamma)$ is a lattice in $\CC$ for $(\sigma,v)\in\mathfrak S(\Gamma)$.
The group $\widetilde{\mathrm{GL}}{}_2^+(\RR)$ acts on $\mathfrak S(\Gamma)$ by
$(\sigma,v)\mapsto(\sigma\cdot g,v)$ \cite[Lemma~8.2]{Bri07}, and this action preserves $K_Z$, $K_v$
and the set of stable objects.

\begin{lemma}\label{lem:pairings}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$ and let $S,S'$ be $\sigma$-stable objects.
\begin{enumerate}
\item $\pair SS\ge-2$.
\item If $\phi(S)=\phi(S')$ and $S\not\cong S'$, then $\pair S{S'}=\ext^1(S,S')\ge0$.
\item If $0<\phi(S')-\phi(S)<1$, then $\ext^1(S',S)\ge\pair S{S'}$, and
$X\in\cP((\phi(S),\phi(S')))$ for every non-split triangle $S\to X\to S'\to S[1]$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} and \textup{(b)} follow from \eqref{eq:tangent} and Serre duality. In \textup{(c)}, we
have $\Ext^i(S,S')=0$ for $i\notin\{0,1\}$, so $\ext^1(S',S)=\ext^1(S,S')\ge\pair S{S'}$. Let $X$
be as in \textup{(c)}. Then $X\in\cP([\phi(S),\phi(S')])$. If $X$ has a stable factor of phase
$\phi(S')$, there is a stable object $T$ with $\phi(T)=\phi(S')$ and $0\ne g\in\Hom(T,X)$; since
$\Hom(T,S)=0$, the composition $T\to X\to S'$ is an isomorphism and the triangle splits. The case
of a stable factor of phase $\phi(S)$ is dual.
\end{proof}

\subsection{Changing the real part of the central charge}
\begin{lemma}\label{lem:chargechange}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$ with $Z(\Gamma)\subset\ZZ+i\ZZ$, let $h\in\Hom(\Gamma,\ZZ)$,
let $k\ge1$ be an integer, and put $Z_{k,h}\coloneqq k\Re Z-h+i\Im Z$ and $\cA\coloneqq\cP((0,1])$.
\begin{enumerate}
\item If $Z_{k,h}(S)\in\RR_{<0}$ for every $\sigma$-stable object $S$ with $\phi(S)=1$, then there is
a locally finite stability condition $\sigma_{k,h}=(Z_{k,h},\cP_{k,h})$ on $\cC$ with
$\cP_{k,h}((0,1])=\cA$.
\item Suppose that there are $\varepsilon\in(0,\frac13]$ and $C>0$ such that $h(S)\ge-C|Z(S)|$ for
every $\sigma$-stable object $S$ with $\phi(S)\in(1-\varepsilon,1+\varepsilon)$. Then there is $k_0$
such that, for all $k\ge k_0$, the assumption of \textup{(a)} holds,
$(\sigma_{k,h},(v,h))\in\mathfrak S(\Gamma)$, and
$m_\sigma(E)\le(2+\sin(\pi\varepsilon)^{-1})|Z_{k,h}(E)|$ for every $\sigma_{k,h}$-semistable object $E$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} For $0\ne E\in\cA$ we have $\Im Z(E)\ge0$, and $\Im Z(E)=0$ if and only if
$E\in\cP(1)$. Hence $Z_{k,h}$ is a stability function on $\cA$. The category $\cA$ is noetherian:
for a chain $E_1\subset E_2\subset\dots\subset E$ in $\cA$, the integers $\Im Z(E_j)$ are
non-decreasing and bounded by $\Im Z(E)$, so $E_j/E_{j_0}\in\cP(1)$ for $j\ge j_0\gg0$, and these
are subobjects of the maximal subobject of $E/E_{j_0}$ in $\cP(1)$, which has finite length. For a
chain $\dots\subset E_2\subset E_1$ in $\cA$, we have $E_j/E_{j+1}\in\cP(1)$ and hence
$Z_{k,h}(E_{j+1})-Z_{k,h}(E_j)\in\RR_{\ge0}$ for $j\gg0$, so the phases with respect to $Z_{k,h}$ do not
increase strictly. By \cite[Propositions~2.4 and~5.3]{Bri07}, $Z_{k,h}$ defines a stability condition
$\sigma_{k,h}$ with $\cP_{k,h}((0,1])=\cA$. Let $\psi\in\RR$ and $\eta\in(0,\frac14)$. For
$0\ne E\in\cP_{k,h}((\psi-\eta,\psi+\eta))$ we have
$\Re(e^{-i\pi\psi}Z_{k,h}(E))\ge\cos(\pi\eta)|Z_{k,h}(E)|>0$. Since $Z_{k,h}(\Gamma)\subset\ZZ+i\ZZ$,
this bounds the length of chains of strict subobjects of $E$, so $\sigma_{k,h}$ is locally finite.

\textup{(b)} Put $x\coloneqq\Re Z_{k,h}$ and $y\coloneqq\Im Z$. Choose $k_0$ with
$k_0\cos(\pi\varepsilon)\ge C+1$ and such that $Z_{k,h}$ is injective on $\rad$ for $k\ge k_0$; the
latter is possible since $k^{-1}x\to\Re Z$. Let $k\ge k_0$. For a $\sigma$-stable object $S$ we have
$x(S)\le-|Z(S)|$ if $\phi(S)\in(1-\varepsilon,1]$, and $x(S)\ge|Z(S)|$ if
$\phi(S)\in(0,\varepsilon)$, by the assumption applied to $S$ and to $S[1]$. In particular, the
assumption of \textup{(a)} holds. Let $E\in\cA$ be $\sigma_{k,h}$-semistable, let $I\subset E$ be
its maximal subobject in $\cP((1-\varepsilon,1])$ and $E\to T$ its maximal quotient in
$\cP((0,\varepsilon))$. If $y(E)>0$, semistability gives $x(I)y(E)\ge x(E)y(I)$ and
$x(T)y(E)\le x(E)y(T)$, and $0\le y(I),y(T)\le y(E)$. Hence
\[
m_\sigma(I)\le-x(I)\le|x(E)|,\qquad m_\sigma(T)\le x(T)\le|x(E)| .
\]
The remaining Harder--Narasimhan factors $A_i$ of $E$ with respect to $\sigma$ satisfy
$\phi(A_i)\in[\varepsilon,1-\varepsilon]$, so $\sum_i|Z(A_i)|\le\sin(\pi\varepsilon)^{-1}y(E)$. If
$y(E)=0$, then $E\in\cP(1)$ and $m_\sigma(E)\le-x(E)$. This proves the bound for $m_\sigma(E)$. If
$C_v$ is a constant for the support property of $(\sigma,v)$, then
$\|v(E)\|\le C_vm_\sigma(E)$ and $|h(E)|\le km_\sigma(E)+|Z_{k,h}(E)|$, so $\sigma_{k,h}$ satisfies
the support property with respect to $(v,h)$.
\end{proof}

The construction in \textup{(a)} is a special case of the description of stability conditions
by hearts and stability functions in \cite[Section~5]{Bri07}.

\begin{proposition}\label{prop:linearform}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$ be minimal, and let $h\in\Hom(\Gamma,\QQ)$. Suppose that there
are a nonempty open interval $I\subset\RR$ and $C>0$ such that $h(S)\ge-C|Z(S)|$ for every
$\sigma$-stable object $S$ with $\phi(S)\in I$. Then $h(K_v)=0$.
\end{proposition}
\begin{proof}
We may assume $h\in\Hom(\Gamma,\ZZ)$. Choose $z_0\in Z(\Gamma)$ whose phases meet $I$. After
replacing $\sigma$ by $\sigma\cdot g$ for a suitable $g\in\widetilde{\mathrm{GL}}{}_2^+(\RR)$, we
may assume $Z(\Gamma)\subset\ZZ+i\ZZ$, $z_0\in\RR_{<0}$ and $(1-\varepsilon,1+\varepsilon)\subset I$
for some $\varepsilon\in(0,\frac13]$. By Lemma~\ref{lem:chargechange}\textup{(b)}, we have
$(\sigma_{k,h},(v,h))\in\mathfrak S(\Gamma)$ for $k\gg0$, and $\ker(v,h)_\RR=K_v\cap\ker h_\RR$.
By minimality, $i(K_v\cap\ker h_\RR)=i(K_v)$ and then $K_v\cap\ker h_\RR=K_v$.
\end{proof}

\subsection{Sectors}
\begin{definition}\label{def:sector}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$. A \emph{sector} for $(\sigma,v)$ is a quadruple
$(p,r,\mathfrak A,\mathfrak B)$, where $p,r\in Z(\Gamma)$ with $\det(p,r)\ne0$, and
$\mathfrak A\subset Z^{-1}(p)$, $\mathfrak B\subset Z^{-1}(r)$ are nonempty subsets of $\Gamma$, such that the
following hold for $J\coloneqq\RR_{>0}p+\RR_{>0}r$ and
$F\coloneqq\Span_\RR(\mathfrak A\cup\mathfrak B)\subset\Gamma_\RR$.
\begin{enumerate}
\item $\pair xy>0$ for all $x,y\in\mathfrak A\cup\mathfrak B$.
\item For all $A\in\mathfrak A$, $B\in\mathfrak B$ and all coprime integers $h,k\ge0$, the class
$hA+kB$ is the class of a $\sigma$-stable object. Moreover,
$\sup_{A\in\mathfrak A}\pair AA=\infty$.
\item For every $\sigma$-stable object $S$ with $Z(S)\in J$, we have $[S]\in F\cup F^\perp$.
\end{enumerate}
For $(A,B)\in\mathfrak A\times\mathfrak B$, we denote by $w_{A,B}\colon\CC\to F$ the $\RR$-linear map
with $w_{A,B}(p)=A$ and $w_{A,B}(r)=B$. We put $F_Z\coloneqq F\cap K_Z$ and $F_v\coloneqq F\cap K_v$.
\end{definition}

\begin{lemma}\label{lem:labels}
Let $(p,r,\mathfrak A,\mathfrak B)$ be a sector for $(\sigma,v)\in\mathfrak S(\Gamma)$, and put
$\Xi\coloneqq\ZZ p+\ZZ r$.
\begin{enumerate}
\item $Z\circ w_{A,B}=\id_\CC$, and $w_{A,B}(z)-w_{A',B'}(z)\in F_Z$ for all $z\in\CC$.
\item For $z\in J$, the vectors $w_{A,B}(z)-w_{A',B'}(z)$ span $F_Z$, and $Z|_F$ induces an
isomorphism $F/F_Z\cong\CC$.
\item If $z\in J$ and $\RR_{>0}z\cap Z(\Gamma)\ne\emptyset$, then $w_{A,B}(z)\in\RR_{>0}[Y]$ for a
$\sigma$-stable object $Y$ with $Z(Y)\in\RR_{>0}z$ and $\pair YY>0$, and $\pair{w_{A,B}(z)}S\ge0$ for
every $\sigma$-stable object $S$ with $Z(S)\in\RR_{>0}z$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} is clear. For \textup{(b)}, an element $\sum_ia_iA_i+\sum_jb_jB_j$ of $F$ lies in
$K_Z$ if and only if $\sum_ia_i=0=\sum_jb_j$, so $F_Z$ is spanned by the differences $A-A'$ and
$B-B'$; for $z=hp+kr$ with $h,k>0$ we have
$w_{A,B}(z)-w_{A',B'}(z)=h(A-A')+k(B-B')$. For \textup{(c)}, the subgroup $\Xi\subset Z(\Gamma)$ has
finite index, so $z\in\RR_{>0}(hp+kr)$ for coprime integers $h,k\ge1$, and $hA+kB=[Y]$ for a stable
object $Y$ by Definition~\ref{def:sector}\textup{(b)}, with $\pair YY>0$ by
Definition~\ref{def:sector}\textup{(a)}. After an even shift of $S$ we have $\phi(S)=\phi(Y)$, and
$\pair YS\ge0$ by Lemma~\ref{lem:pairings}\textup{(b)} if $S\not\cong Y$.
\end{proof}

\begin{proposition}\label{prop:sector}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$. If the set $\{[S]\in\Gamma\mid S\ \text{is $\sigma$-stable and}\ Z(S)=z\}$
is infinite for some $z\in\CC$, then there is a sector for $(\sigma,v)$.
\end{proposition}
\begin{proof}
Fix a norm on $\Gamma_\RR$. Let $\mathfrak Y$ be the set of pairs $(u,x)\in Z(\Gamma)\times\Gamma_\RR$
for which there are stable objects $S_n$ with $Z(S_n)=u$, $\|[S_n]\|\to\infty$ and
$[S_n]/\|[S_n]\|\to x$. By assumption, $\mathfrak Y\ne\emptyset$.

\emph{Step 1.} Let $(u,x)\in\mathfrak Y$. Then $x\in K_Z\smallsetminus\rad$, $\pair xx\ge0$, and
$\pair xS\ge0$ for every stable object $S$ with $Z(S)\in\RR_{>0}u$. We have $Z(x)=\lim u/\|[S_n]\|=0$
and $\pair xx=\lim\pair{S_n}{S_n}/\|[S_n]\|^2\ge0$ by Lemma~\ref{lem:pairings}\textup{(a)}; since
$x\ne0$ and $Z_\RR|_{\rad}$ is injective, $x\notin\rad$; finally, $\pair{S_n}S\ge0$ for $n\gg0$ by
Lemma~\ref{lem:pairings}\textup{(b)}.

\emph{Step 2.} Let $\mathfrak T$ be the set of triples $(u,x,B)$ with $(u,x)\in\mathfrak Y$ and $B$ a
stable object such that $\det(u,Z(B))\ne0$ and $\pair xB>0$. Then $\mathfrak T\ne\emptyset$: for
$(u,x)\in\mathfrak Y$ there is a stable object $B$ with $Z(B)\notin\RR u$ and $\pair xB\ne0$ by
Step~1 and Lemma~\ref{lem:generation}, and we may replace $B$ by $B[1]$. Since $Z(\Gamma)$ is a
lattice, $\mathfrak d\coloneqq\min\{|\det(u,Z(B))|\mid(u,x,B)\in\mathfrak T\}$ exists.

\emph{Step 3.} Let $(q,x)\in\mathfrak Y$, and let $S_1,S_2$ be stable objects with
$0<\phi(S_2)-\phi(S_1)<1$ such that $Z(S_1)\in\RR_{>0}q$ or $Z(S_2)\in\RR_{>0}q$. If
$\pair{S_1}{S_2}>0$, $|\det(q,Z(S_1)+Z(S_2))|=\mathfrak d$ and $\pair x{[S_1]+[S_2]}>0$, then there is a
stable object $X$ with $[X]=[S_1]+[S_2]$. By Lemma~\ref{lem:pairings}\textup{(c)}, there is a
non-split triangle $S_1\to X\to S_2\to S_1[1]$, and the stable factors $F_1,\dots,F_l$ of $X$ satisfy
$\phi(S_1)<\phi(F_i)<\phi(S_2)$. Then the numbers $\det(q,Z(F_i))$ are nonzero of the same sign,
and $\pair x{F_i}>0$ for some $i$. Hence $(q,x,F_i)\in\mathfrak T$ and
$\mathfrak d\le|\det(q,Z(F_i))|\le|\sum_j\det(q,Z(F_j))|=\mathfrak d$, so $l=1$.

\emph{Step 4.} Choose $(u,x,B)\in\mathfrak T$ with $|\det(u,Z(B))|=\mathfrak d$, put
$w\coloneqq Z(B)$, $\Xi\coloneqq\ZZ u+\ZZ w$, $p_1\coloneqq u+w$ and $r_1\coloneqq2u+w$, and let
$(S_n)$ be a sequence as in the definition of $\mathfrak Y$. After even shifts, we may assume that
$\phi(S_n)$ is independent of $n$ and $0<|\phi(B)-\phi(S_n)|<1$; in the sequel, all stable objects
with central charge in $\RR_{\ge0}u+\RR_{\ge0}w$ are shifted by even integers so that their phases lie
between $\phi(S_n)$ and $\phi(B)$. Since $\pair{S_n}B\to\infty$ and $\pair x{S_n}\ge0$, Step~3 with
$q=u$ gives stable objects $P_n$ with $[P_n]=[S_n]+[B]$ for $n\gg0$. Since
$\pair{S_n}{P_n}\ge-2+\pair{S_n}B$, Step~3 with $q=u$ gives stable objects $R_n$ with
$[R_n]=2[S_n]+[B]$ for $n\gg0$. We have $Z(P_n)=p_1$, $Z(R_n)=r_1$, $\Xi=\ZZ p_1+\ZZ r_1$,
$(p_1,x),(r_1,x)\in\mathfrak Y$, and $\pair x{P_n}>0$, $\pair x{R_n}>0$.

\emph{Step 5.} We call a quadruple $(p,r,\mathfrak A,\mathfrak B)$ \emph{admissible} if $\{p,r\}$ is a
basis of $\Xi$ contained in $\RR_{\ge0}p_1+\RR_{\ge0}r_1$, and $\mathfrak A\subset Z^{-1}(p)$,
$\mathfrak B\subset Z^{-1}(r)$ are sets of classes of stable objects such that $\pair y{y'}>0$ and
$\pair xy>0$ for all $y,y'\in\mathfrak A\cup\mathfrak B$, and such that each of $\mathfrak A$ and
$\mathfrak B$ contains a sequence $(y_n)$ with $\|y_n\|\to\infty$, $y_n/\|y_n\|\to x$ and
$\pair{y_n}{y_n}\to\infty$. For a subsequence $(n_i)$, the quadruple
$(p_1,r_1,\{[P_{n_i}]\},\{[R_{n_i}]\})$ is admissible: we have $\pair{P_n}{P_n}\to\infty$,
$\pair{R_n}{R_n}\to\infty$ and $\pair{P_n}{R_n}\to\infty$, and for fixed $n$ the numbers
$\pair{P_n}{P_m}$, $\pair{P_n}{R_m}$, $\pair{R_n}{P_m}$, $\pair{R_n}{R_m}$ are positive for $m\gg n$,
since $\pair{P_n}x>0$ and $\pair{R_n}x>0$.

Let $(p,r,\mathfrak A,\mathfrak B)$ be admissible. For $A\in\mathfrak A$ and $B'\in\mathfrak B$,
Step~3 with $q=p$ shows that $A+B'$ is the class of a stable object of central charge $p+r$. Hence
$(p,p+r,\mathfrak A,\mathfrak A+\mathfrak B)$ and $(p+r,r,\mathfrak A+\mathfrak B,\mathfrak B)$ are
admissible. By induction on $h+k$, we conclude that for all coprime integers $h,k\ge0$ the set
$h\mathfrak A+k\mathfrak B\coloneqq\{hA+kB'\mid A\in\mathfrak A,\ B'\in\mathfrak B\}$ consists of classes
of stable objects, that $(hp+kr,x)\in\mathfrak Y$, and that
\begin{equation}\label{eq:newbasis}
(hp+kr,\ h'p+k'r,\ h\mathfrak A+k\mathfrak B,\ h'\mathfrak A+k'\mathfrak B)\ \text{is admissible if}\ hk'-h'k=\pm1,\ h,k,h',k'\ge0 .
\end{equation}
The quadruple in \eqref{eq:newbasis} has the same span
$\Span_\RR(\mathfrak A\cup\mathfrak B)$ as $(p,r,\mathfrak A,\mathfrak B)$.

\emph{Step 6.} Choose an admissible quadruple $(p,r,\mathfrak A,\mathfrak B)$ for which
$\dim F$ is maximal, where $F\coloneqq\Span_\RR(\mathfrak A\cup\mathfrak B)$, and put
$J\coloneqq\RR_{>0}p+\RR_{>0}r$. By Step~5, it satisfies \textup{(a)} and \textup{(b)} of
Definition~\ref{def:sector}. We prove \textup{(c)}. Let $S$ be a stable object with $Z(S)\in J$.
Then $Z(S)=gp_0$, where $p_0=h_0p+k_0r\in\Xi$ with coprime integers $h_0,k_0\ge1$ and
$g\in\QQ_{>0}$, and $\pair xS\ge0$ by Steps~1 and~5.

Suppose first $\pair xS>0$. Choose $r_0=h'p+k'r\in J$ such that $\{p_0,r_0\}$ is a basis of $\Xi$, and
a sequence $(y_n)$ in $h'\mathfrak A+k'\mathfrak B$ with $y_n/\|y_n\|\to x$. Since
$\pair S{y_n}\to\infty$ and $|\det(p_0,gp_0+r_0)|=\mathfrak d$, Step~3 with $q=p_0$ gives stable
objects $X_n$ with $[X_n]=[S]+y_n$ for $n\gg0$. Write $g=a/b$ with coprime integers $a,b\ge1$, and
choose $w_1\in\Xi\cap J$ with $|\det(ap_0+br_0,w_1)|=\mathfrak d$. Then $(w_1,x)\in\mathfrak Y$ and
$(w_1,x,X_n)\in\mathfrak T$, so $\mathfrak d\le|\det(w_1,Z(X_n))|=\mathfrak d/b$ and $b=1$. Thus
$\{p_0,gp_0+r_0\}$ is a basis of $\Xi$, and by \eqref{eq:newbasis} there is an admissible quadruple
$(p_0,gp_0+r_0,\mathfrak A',\mathfrak B')$ with span $F$; in particular $y_n\in F$.
Choose finite subsets $\mathfrak A'_0\subset\mathfrak A'$ and $\mathfrak B'_0\subset\mathfrak B'$ with
$\Span_\RR(\mathfrak A'_0\cup\mathfrak B'_0)=F$, and sequences $(a_m)$ in $\mathfrak A'$ and $(b_m)$ in
$\mathfrak B'$ as in the definition of admissibility. For $n\gg0$ we have $\pair{X_n}{X_n}>0$ and
$\pair{X_n}y>0$ for all $y\in\mathfrak A'_0\cup\mathfrak B'_0$, and for such an $n$ we have
$\pair{X_n}{a_m}>0$ and $\pair{X_n}{b_m}>0$ for $m\ge m_0$. Hence
$(p_0,gp_0+r_0,\mathfrak A'_0\cup\{a_m\}_{m\ge m_0},\mathfrak B'_0\cup\{[X_n]\}\cup\{b_m\}_{m\ge m_0})$
is admissible with span $F+\RR[X_n]$. By maximality, $[X_n]\in F$, so $[S]\in F$.

Suppose now $\pair xS=0$. For $(A,B')\in\mathfrak A\times\mathfrak B$ consider the $\RR$-linear form
$\lambda_{A,B'}\coloneqq\pair{w_{A,B'}(\cdot)}S$ on $\CC$. The class $h_0A+k_0B'$ is the class of a
stable object $Y$ with $\pair xY>0$, so $Y\not\cong S$ and $\lambda_{A,B'}(p_0)=\pair YS\ge0$ by
Lemma~\ref{lem:pairings}\textup{(b)}. If $\lambda_{A,B'}\ne0$, there is $r_0=h'p+k'r\in J$ such that
$\{p_0,r_0\}$ is a basis of $\Xi$ and $\lambda_{A,B'}(r_0)>0$. Then $h'A+k'B'=[Y']$ for a stable object
$Y'$ with $\pair{Y'}S>0$, and Step~3 with $q=p_0$ gives a stable object $X$ with $[X]=[S]+[Y']$,
$Z(X)\in J$ and $\pair xX>0$. By the first case, $[X]\in F$, so $[S]\in F$. If $\lambda_{A,B'}=0$ for
all $(A,B')$, then $[S]\in F^\perp$.
\end{proof}

\subsection{The kernel of a minimal support homomorphism}
\begin{proposition}\label{prop:minimal}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$ be minimal, let $(p,r,\mathfrak A,\mathfrak B)$ be a sector for
$(\sigma,v)$, and put $F_0\coloneqq F_v\cap F_Z^\perp$. Then:
\begin{enumerate}
\item $K_v=F_v+(K_v\cap F^\perp)$.
\item $F_0\subset\rad(\pair\cdot\cdot|_{K_v})$.
\item The map $\vartheta\colon F_0\to(F/F_Z)^\vee$, $y\mapsto\pair y\cdot$, is surjective.
\item $F\cap F^\perp\subset K_Z$.
\end{enumerate}
\end{proposition}
\begin{proof}
The subspaces $K_Z$, $K_v$, $F$ and $F^\perp$ of $\Gamma_\RR$ are defined over $\QQ$.

\textup{(a)} Let $h\in\Hom(\Gamma,\QQ)$ with $h(F_v)=0=h(K_v\cap F^\perp)$. Then $h|_F$ and
$h|_{F^\perp}$ factor through $v_\RR$, so there is $C>0$ with $|h(S)|\le C\|v(S)\|$ for every stable
object $S$ with $Z(S)\in J$, by Definition~\ref{def:sector}\textup{(c)}. By the support property and
Proposition~\ref{prop:linearform}, $h(K_v)=0$. This proves \textup{(a)}.

\textup{(b)} Let $y\in F_0$. Then $y\perp F_v$ since $F_v\subset F_Z$, and $y\perp K_v\cap F^\perp$
since $y\in F$. Hence $y\perp K_v$ by \textup{(a)}.

\textup{(c)} By Lemma~\ref{lem:labels}, $F/F_Z\cong\CC$ and
$\vartheta(y)(z)=\pair y{w_{A,B}(z)}$ for $z\in\CC$ and all $(A,B)$. Suppose that $\vartheta$ is not
surjective. Then there are $\xi\in\Hom_\RR(\CC,\RR)$ and $\ell\in F_0^\vee$ with
$\vartheta(y)=\ell(y)\xi$ for all $y\in F_0$. Choose a primitive element
$z_0=h_0p+k_0r\in\Xi\cap J$, with $\xi(z_0)\ne0$ if $\xi\ne0$. The classes $h_0A+k_0B$ with
$(A,B)\in\mathfrak A\times\mathfrak B$ are classes of stable objects of central charge $z_0$. By the
support property, their images under $v$ form a finite set, and their squares are unbounded by
Definition~\ref{def:sector}. Hence there are $W_1=w_{A_1,B_1}(z_0)$ and $W_2=w_{A_2,B_2}(z_0)$ with
$W_1-W_2\in K_v$ and $\pair{W_1+W_2}{W_1-W_2}\ne0$. Choose a finite subset
$\Pi\subset\mathfrak A\times\mathfrak B$ containing $(A_1,B_1)$ and $(A_2,B_2)$ such that the vectors
$w_\pi(z_0)-w_{\pi'}(z_0)$ with $\pi,\pi'\in\Pi$ span $F_Z$, and rational numbers $c_\pi>0$ with
$\sum_{\pi\in\Pi}c_\pi=1$ such that $W\coloneqq\sum_\pi c_\pi w_\pi(z_0)$ satisfies $\pair W{K_v}\ne0$.
Put $U\coloneqq\sum_\pi c_\pi w_\pi\colon\CC\to F$ and $c(z)\coloneqq\xi(z_0)/\xi(z)$ if $\xi\ne0$, and
$c(z)\coloneqq1$ if $\xi=0$. Then $\pair{W-c(z)U(z)}y=0$ for all $y\in F_0$ and all $z$ near $z_0$.
The map $F_Z\to F_v^\vee$, $e\mapsto\pair e\cdot$, has image the annihilator of $F_0$; composing a
linear right inverse of it with $z\mapsto\pair{W-c(z)U(z)}\cdot|_{F_v}$ gives a continuous map
$e\colon O\to F_Z$ on a neighborhood $O\subset J$ of $z_0$ with $e(z_0)=0$ and
\[
\pair{W-V(z)}{F_v}=0,\qquad\text{where }V(z)\coloneqq c(z)U(z)+e(z) .
\]
After shrinking $O$, we have $e(z)=\sum_\pi\varepsilon_\pi(z)w_\pi(z)$ with continuous functions
$\varepsilon_\pi$ such that $\sum_\pi\varepsilon_\pi=0$ and $c(z)c_\pi+\varepsilon_\pi(z)>0$ on $O$. Let
$S$ be a stable object with $Z(S)\in\RR_{>0}z$ for some $z\in O$. If $[S]\in F^\perp$, then
$\pair WS=0$. If $[S]\in F$, then $\pair{V(z)}S\ge0$ by Lemma~\ref{lem:labels}\textup{(c)}, and,
after shrinking $O$ again, $\pair{W-V(z)}\cdot|_F$ factors through $v_\RR|_F$ with a norm bounded
independently of $z\in O$, so
$\pair WS\ge-C\|v(S)\|$ for a constant $C$. By Definition~\ref{def:sector}\textup{(c)}, the support
property and Proposition~\ref{prop:linearform}, we get $\pair W{K_v}=0$, a contradiction.

\textup{(d)} If $y\in F\cap F^\perp$, then $\vartheta(y')(y)=0$ for all $y'\in F_0$, so $y\in F_Z$ by
\textup{(c)}.
\end{proof}

\begin{lemma}\label{lem:orth}
Let $(\sigma,v)$ and $(p,r,\mathfrak A,\mathfrak B)$ be as in Proposition~\ref{prop:minimal}, and let
$S,S'$ be $\sigma$-stable objects with $Z(S),Z(S')\in J$, $[S]\in F$ and $[S']\in F^\perp$. Then
$\Ext^i(S,S')=0=\Ext^i(S',S)$ for all $i\in\ZZ$.
\end{lemma}
\begin{proof}
We have $\pair S{S'}=0$, and $S\not\cong S'[l]$ for all $l$ by
Proposition~\ref{prop:minimal}\textup{(d)}. If $\phi(S)-\phi(S')\in\ZZ$, the claim follows from
Lemma~\ref{lem:pairings}\textup{(b)}. Otherwise, after even shifts and exchanging the roles of $S$
and $S'$ if necessary, let $S_1,S_2$ be the two objects, with $0<\phi(S_2)-\phi(S_1)<1$. Since
$\Ext^i(S_1,S_2)=0$ for $i\notin\{0,1\}$ and $\chi(S_1,S_2)=0$, it suffices to show
$\Ext^1(S_2,S_1)=0$. Let $S_1\to X\to S_2\to S_1[1]$ be a non-split triangle. By
Lemma~\ref{lem:pairings}\textup{(c)} and Definition~\ref{def:sector}\textup{(c)}, the stable
factors $F_1,\dots,F_l$ of $X$ satisfy $Z(F_i)\in\RR_{>0}Z(S_1)+\RR_{>0}Z(S_2)$ and
$[F_i]\in F\cup F^\perp$. Then $[S]-\sum_{[F_i]\in F}[F_i]\in F\cap F^\perp\subset K_Z$, so
$Z(S)=\sum_{[F_i]\in F}Z(F_i)$, which is impossible.
\end{proof}

\begin{proposition}\label{prop:fourindex}
Let $(\sigma,v)$ and $(p,r,\mathfrak A,\mathfrak B)$ be as in Proposition~\ref{prop:minimal}. Assume
$Z(\Gamma)\subset\ZZ+i\ZZ$, and let $Y$ be a $\sigma$-stable object with $\phi(Y)=1$, $Z(Y)\in J$,
$[Y]\in F$ and $\pair YY>0$. Put $h_Y\coloneqq\pair Y\cdot\in\Hom(\Gamma,\ZZ)$, and let
$\varpi\colon\Gamma\to\Gamma/(\Gamma\cap(F+K_v))$ be the quotient map. Then
$(\sigma_{k,h_Y},(Z_{k,h_Y},\varpi))\in\mathfrak S(\Gamma)$ for all $k\gg0$.
\end{proposition}
\begin{proof}
For a $\sigma$-stable object $S$ with $\phi(S)=1$ we have $\Re Z(S)<0$ and $\pair YS\ge0$ by
Lemma~\ref{lem:pairings}\textup{(b)}, so $Z_{k,h_Y}(S)\in\RR_{<0}$. By
Lemma~\ref{lem:chargechange}\textup{(a)}, $\sigma_{k,h_Y}$ is a locally finite stability condition
for all $k\ge1$, and $Z_{k,h_Y}$ is injective on $\rad$ for $k\gg0$. It remains to prove the support
property. Choose $\varepsilon\in(0,\frac13]$ such that every $z\in\CC^*$ with a phase in
$(1-\varepsilon,1+\varepsilon)$ lies in $J$. Since $\varpi_\RR$ factors through $v_\RR$, there is
$C>0$ with $\|\varpi(S)\|\le C|Z(S)|$ for every $\sigma$-semistable object $S$.
Let $E\in\cP((0,1])$ be $\sigma_{k,h_Y}$-semistable, and let $I\subset E$ and $E\to T$ be as in the
proof of Lemma~\ref{lem:chargechange}. By Lemma~\ref{lem:orth} and
Definition~\ref{def:sector}\textup{(c)}, applied to the stable factors of $I$ and to the shifts by
$[1]$ of the stable factors of $T$, we have $I=I'\oplus I''$ and $T=T'\oplus T''$, where the
stable factors of $I'$ and $T'$ have classes in $F$ and those of $I''$ and $T''$ have classes in
$F^\perp$. Then $\varpi(I')=0=\varpi(T')$, and $\Re Z_{k,h_Y}=k\Re Z$ on $[I'']$ and $[T'']$. As in
the proof of Lemma~\ref{lem:chargechange}, semistability of $E$ gives
$k|\Re Z(I'')|\le|\Re Z_{k,h_Y}(E)|$ and $k|\Re Z(T'')|\le|\Re Z_{k,h_Y}(E)|$, and we have
$m_\sigma(I'')\le2|\Re Z(I'')|$ and $m_\sigma(T'')\le2|\Re Z(T'')|$. The remaining
Harder--Narasimhan factors of $E$ with respect to $\sigma$ have total mass at most
$\sin(\pi\varepsilon)^{-1}\Im Z(E)$. Hence
$\|\varpi(E)\|\le C(4k^{-1}+\sin(\pi\varepsilon)^{-1})|Z_{k,h_Y}(E)|$.
\end{proof}

\section{Finiteness of stable numerical classes}\label{sec:descent}

In this section, we prove Theorem~\ref{thm:allstable}. We keep the notation of
Section~\ref{sec:sector}.

\subsection{The lattice $\Gamma$}
\begin{lemma}\label{lem:initial}
Let $\cC$ be as in Theorem~\ref{thm:main}. There are a locally finite stability condition
$\sigma_1=(Z_1,\cP_1)$ on $\cC$ such that $Z_1(K_0(\cC))\subset\CC$ is discrete, and a group $\Gamma$
as in Notation~\ref{not:Gamma}, such that $(\sigma_1,Z_1)\in\mathfrak S(\Gamma)$.
\end{lemma}
\begin{proof}
Let $\sigma=(Z,\cP)$ satisfy the support property with respect to $v\colon K_0(\cC)\to\Lambda$ with
constant $C$ and a Euclidean norm; we may assume that $v$ is surjective. The quadratic form
$Q(\lambda)\coloneqq C^2|Z(\lambda)|^2-\|\lambda\|^2$ on $\Lambda_\RR$ is negative definite on
$\ker Z_\RR$, and $Q(v(E))\ge0$ for every $\sigma$-semistable object $E$. By
\cite[Theorem~1.2]{Bay19}, there is a stability condition $\sigma_1=(Z_1,\cP_1)$ with
$Z_1\in\Hom(\Lambda,\QQ+i\QQ)$. Then $Z_1(K_0(\cC))$ is discrete, and $\sigma_1$ is locally finite by
the argument at the end of the proof of Lemma~\ref{lem:chargechange}\textup{(a)}. Put
$\Gamma\coloneqq\im\bigl((Z_1,[\,\cdot\,])\colon K_0(\cC)\to Z_1(K_0(\cC))\oplus N(\cC)\bigr)$, which
is free of finite rank by Lemma~\ref{lem:numeric}. Then $\rad=\ker(\Gamma_\RR\to N(\cC)_\RR)$, so
$Z_1$ is injective on $\rad$, and $\sigma_1$ satisfies the support property with respect to
$Z_1\colon\Gamma\to Z_1(\Gamma)$.
\end{proof}

We fix $\Gamma$ as in Lemma~\ref{lem:initial}. Then $\mathfrak S(\Gamma)\ne\emptyset$, so minimal
elements of $\mathfrak S(\Gamma)$ exist. For $(\sigma,v)\in\mathfrak S(\Gamma)$ we may and do assume
that $v\colon\Gamma\to\Lambda$ is surjective, and we write $Z$ also for the induced homomorphism
$\Lambda\to\CC$.

\subsection{Deformations of the central charge}
\begin{proposition}\label{prop:persist}
Let $(\sigma,v)\in\mathfrak S(\Gamma)$ be minimal and let $(p,r,\mathfrak A,\mathfrak B)$ be a sector
for $(\sigma,v)$ with span $F$. Assume that $\dim F\le\dim F'$ for every minimal
$(\sigma',v')\in\mathfrak S(\Gamma)$ and every sector for $(\sigma',v')$ with span $F'$. Then there
is an open neighborhood $O$ of $Z$ in $\Hom(\Lambda,\CC)$ such that, for every
$Z'\in O\cap\Hom(\Lambda,\QQ+i\QQ)$, there are a minimal element $(\sigma',v)\in\mathfrak S(\Gamma)$ with
central charge $Z'\circ v$ and a sector for $(\sigma',v)$ with span $F$.
\end{proposition}
\begin{proof}
Let $I_J\subset\RR$ be an open interval of length less than $1$ such that $J$ is the set of
$z\in\CC^*$ with a phase in $I_J$. For $\eta>0$ and $I'\subset\RR$, let $I'^\eta$ be the
$\eta$-neighborhood of $I'$. Choose disjoint closed intervals $I_1,I_2\subset I_J$ of positive
length, an open interval $I$ and $\eta>0$ such that $I_1^\eta\cap I_2^\eta=\emptyset$,
$I_1^\eta\cup I_2^\eta\subset I$, $I^\eta\subset I_J$, and such that $I_1^\eta$ has length less than
$\frac12$. By \cite[Theorem~1.2]{Bay19} and the proof of Lemma~\ref{lem:initial}, there is an open
neighborhood $O$ of $Z$ such that every $Z'\in O$ is the central charge of a stability condition
$\sigma'=(Z'\circ v,\cP')$ which satisfies the support property with respect to $v$ and
$d(\cP,\cP')<\eta$, and such that $Z'_\RR|_{\rad}$ is injective. If $Z'\in\Hom(\Lambda,\QQ+i\QQ)$,
then $(\sigma',v)\in\mathfrak S(\Gamma)$, and it is minimal. We fix such a $Z'$ and construct a
sector for $(\sigma',v)$ with span $F$.

Let $\cC_F$ (resp.\ $\cC_\perp$) be the full subcategory of $\cC$ of iterated extensions of
$\sigma$-stable objects $S$ with $Z(S)\in J$ and $[S]\in F$ (resp.\ $[S]\in F^\perp$). By
Lemma~\ref{lem:orth}, $\Ext^i(X,X')=0=\Ext^i(X',X)$ for $X\in\cC_F$, $X'\in\cC_\perp$ and all $i$.
We say that a $\sigma'$-stable object $X$ with $\phi'(X)\in I$ is of \emph{type $F$} if
$X\in\cC_F$.

\emph{Step 1.} Let $X$ be a $\sigma'$-stable object with $\phi'(X)\in I$. Then
$X\in\cP(I^\eta)$, so $X$ is an iterated extension of objects of $\cC_F$ and $\cC_\perp$. Since
these are orthogonal and $X$ is indecomposable, $X\in\cC_F$ or $X\in\cC_\perp$; in particular,
$[X]\in F\cup F^\perp$. Moreover, if $X_1,X_2$ are of type $F$ and $X_1\to X\to X_2\to X_1[1]$ is a
triangle with $X\in\cP'(I)$, then the $\sigma'$-stable factors of $X$ are of type $F$: otherwise
$X\in\cC_F$ has a nonzero direct summand in $\cC_\perp$. Similarly, if $Y$ is $\sigma$-stable with
$[Y]\in F$ and $\phi(Y)\in I_1\cup I_2$, then the $\sigma'$-stable factors of $Y$ have phases in
$I_1^\eta\cup I_2^\eta$ and are of type $F$.

\emph{Step 2.} Put $\bar F\coloneqq F/(F\cap F^\perp)$ with the induced nondegenerate form, and write
$\bar y\in\bar F$ for the image of $y\in F$. By Lemma~\ref{lem:labels} and
Definition~\ref{def:sector}, there are $\sigma$-stable objects $A_n$ with $[A_n]\in F$,
$\phi(A_n)\in I_1$, $Z(A_n)$ independent of $n$ and $\pair{A_n}{A_n}\to\infty$, and $\sigma$-stable
objects $B_1,\dots,B_l$ with $\phi(B_i)\in I_2$ such that $[B_1],\dots,[B_l]$ span $F$ and
$\pair{A_n}{B_i}>0$ for all $n,i$. By the support property of $\sigma$, the set $\{Z'(A_n)\}$ is
finite, and the $\sigma'$-stable factors $A_{n,1},\dots,A_{n,l_n}$ of $A_n$ satisfy
$\sum_j|Z'(A_{n,j})|\le2|Z'(A_n)|$ by Step~1. After passing to a subsequence, $l_n=l'$ and
$\zeta_j\coloneqq Z'(A_{n,j})$ are independent of $n$. Put $M_n\coloneqq\max_j\|\overline{[A_{n,j}]}\|$.
Then $M_n\to\infty$, and after passing to a subsequence, $M_n^{-1}\overline{[A_{n,j}]}\to y_j\in\bar F$
with $y_j\ne0$ for some $j$. Since
$\sum_j\pair{y_j}{\overline{[B_i]}}=\lim_nM_n^{-1}\pair{A_n}{B_i}\ge0$ for all $i$ and
$\overline{[B_1]},\dots,\overline{[B_l]}$ span $\bar F$, there are $j,i$ with
$\pair{y_j}{\overline{[B_i]}}>0$, and hence a $\sigma'$-stable factor $B'$ of $B_i$ with
$\pair{y_j}{\overline{[B']}}>0$. By Step~1, $B'$ is of type $F$ and $\det(\zeta_j,Z'(B'))\ne0$.

\emph{Step 3.} We repeat the proof of Proposition~\ref{prop:sector} for $\sigma'$ with the following
changes. All stable objects are replaced by $\sigma'$-stable objects of type $F$ with phases in
$I+2\ZZ$; the classes are replaced by their images in $\bar F$ in all limits and in all pairings
with the limit vector $x$; and $\mathfrak Y$ is replaced by the set $\mathfrak Y'$ of pairs
$(u,x)\in Z'(\Gamma)\times\bar F$ for which there are $\sigma'$-stable objects $S_n$ of type $F$ with
$\phi'(S_n)\in I$, $Z'(S_n)=u$, $\|\overline{[S_n]}\|\to\infty$ and
$\overline{[S_n]}/\|\overline{[S_n]}\|\to x$. Step~2 of that proof is replaced by Step~2 above, which
shows $(\zeta_j,y_j/\|y_j\|,B')\in\mathfrak T'$. In Step~3 of that proof, the stable factors of the
object $X$ are of type $F$ with phases in $I$ by Step~1 above. The remaining steps apply
verbatim, since all central charges which occur lie in the cone spanned by two central charges
with phases in $I$. We obtain a quadruple $(p',r',\mathfrak A',\mathfrak B')$ satisfying
\textup{(a)} and \textup{(b)} of Definition~\ref{def:sector} for $\sigma'$, with
$F'\coloneqq\Span_\RR(\mathfrak A'\cup\mathfrak B')\subset F$ and
$J'\coloneqq\RR_{>0}p'+\RR_{>0}r'$ contained in the cone of phases $I$, such that $[S]\in F'\cup F'^\perp$
for every $\sigma'$-stable object $S$ of type $F$ with $Z'(S)\in J'$. If $S$ is $\sigma'$-stable with
$Z'(S)\in J'$ and not of type $F$, then $[S]\in F^\perp\subset F'^\perp$ by Step~1. Hence
$(p',r',\mathfrak A',\mathfrak B')$ is a sector for $(\sigma',v)$ with span $F'\subset F$, and
$F'=F$ by the minimality of $\dim F$.
\end{proof}

\begin{lemma}\label{lem:index}
Let $(\sigma,v)$ and $(p,r,\mathfrak A,\mathfrak B)$ be as in Proposition~\ref{prop:persist}. Put
$F_{\rad}\coloneqq F\cap\rad(\pair\cdot\cdot|_{K_v})$ and $K_F\coloneqq(F+K_v)\cap K_Z$. Then:
\begin{enumerate}
\item $F\cap F_{\rad}^\perp=F_v$.
\item $K_F=F_Z+K_v$ and $i(K_F)=i(K_v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} Let $Z'\in O\cap\Hom(\Lambda,\QQ+i\QQ)$ and let $(\sigma',v)$ be as in
Proposition~\ref{prop:persist}. By Proposition~\ref{prop:minimal}\textup{(b)} and \textup{(c)} for
the sector with span $F$ for $(\sigma',v)$, the forms $\Re Z'\circ v|_F$ and $\Im Z'\circ v|_F$ lie
in $\mathfrak F\coloneqq\{\pair y\cdot|_F\mid y\in F_{\rad}\}\subset F^\vee$. Since the elements
$Z'\in O\cap\Hom(\Lambda,\QQ+i\QQ)$ span $\Hom(\Lambda,\CC)$ over $\RR$, we get
$\{\mu\circ v|_F\mid\mu\in\Lambda_\RR^\vee\}\subset\mathfrak F$. The left hand side is the annihilator
of $F_v$ in $F^\vee$, and $\mathfrak F$ annihilates $F_v$ since $F_{\rad}\perp K_v$. Hence
$\mathfrak F$ is the annihilator of $F_v$, which is \textup{(a)}.

\textup{(b)} The first statement holds since $K_v\subset K_Z$. By \textup{(a)}, the pairing
$F_Z/F_v\times F_{\rad}\to\RR$ induced by $\pair\cdot\cdot$ is nondegenerate on the left. Let
$m\coloneqq\dim F_Z/F_v=\dim K_F/K_v$. Choose a complement $C$ of $F_v$ in $F_Z$ and
$b_1,\dots,b_m\in F_{\rad}$ such that the matrix $(\pair{c_i}{b_j})$ is invertible for a basis
$(c_i)$ of $C$. Then $H\coloneqq C\oplus\Span(b_1,\dots,b_m)\subset K_F$ is nondegenerate of
signature $(m,m)$, the orthogonal complement $H'$ of $H$ in $K_F$ is contained in $K_v$, and
$K_v=\Span(b_1,\dots,b_m)\oplus H'$ with $\Span(b_1,\dots,b_m)\subset\rad(\pair\cdot\cdot|_{K_v})$.
Hence $i(K_F)=m+i(H')=i(K_v)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allstable}]
Suppose that the theorem fails. Then, for every $(\sigma,v)\in\mathfrak S(\Gamma)$, there is $z\in\CC$
such that the set $\{[S]\in N(\cC)\mid S\ \text{is $\sigma$-stable and}\ Z(S)=z\}$ is infinite, and
$(\sigma,v)$ has a sector by Proposition~\ref{prop:sector}. Choose a minimal
$(\sigma,v)\in\mathfrak S(\Gamma)$ and a sector $(p,r,\mathfrak A,\mathfrak B)$ as in
Proposition~\ref{prop:persist}. By Lemma~\ref{lem:labels}\textup{(c)}, there is a $\sigma$-stable
object $Y$ with $Z(Y)\in J$, $[Y]\in F$ and $\pair YY>0$. After replacing $\sigma$ by $\sigma\cdot g$
for a suitable $g\in\widetilde{\mathrm{GL}}{}_2^+(\RR)$, we may assume $Z(\Gamma)\subset\ZZ+i\ZZ$ and
$\phi(Y)=1$. Put $a_0\coloneqq-\Re Z(Y)>0$ and $h_Y\coloneqq\pair Y\cdot$. By
Proposition~\ref{prop:fourindex}, for $k\gg0$ we have
$(\sigma_{k,h_Y},(Z_{k,h_Y},\varpi))\in\mathfrak S(\Gamma)$, and the kernel of $(Z_{k,h_Y},\varpi)_\RR$ is
$K_F'\coloneqq(F+K_v)\cap\ker(Z_{k,h_Y})_\RR$. Put $N_k\coloneqq ka_0+\pair YY$. The map
\[
K_F\to K_F',\qquad x\mapsto x'\coloneqq x-N_k^{-1}h_Y(x)[Y],
\]
is an isomorphism, since $K_F$ and $K_F'$ are complements of $\RR[Y]$ in
$(F+K_v)\cap\ker(\Im Z)_\RR$, and
$\pair{x'}{x'}=\pair xx-N_k^{-2}(2ka_0+\pair YY)h_Y(x)^2$ for $x\in K_F$. By
Proposition~\ref{prop:minimal}, $F_0\subset\rad(\pair\cdot\cdot|_{K_F})$ and there is $\nu\in F_0$
with $h_Y(\nu)\ne0$. Since $K_F=\RR\nu\oplus(K_F\cap\ker h_Y)$, we get
$i(K_F')=i(K_F\cap\ker h_Y)=i(K_F)-1$. By Lemma~\ref{lem:index}\textup{(b)}, $i(K_F')<i(K_v)$,
which contradicts the minimality of $(\sigma,v)$.
\end{proof}

\section{Hochschild traces}\label{sec:trace}

In this section, $\cD$ denotes a smooth proper dg category. The goal is to prove that the
Hochschild trace vanishes on nilpotent endomorphisms and on endomorphisms of negative degree
(Theorem~\ref{thm:nil}), and to deduce that the Hochschild homology of a connected
$2$-Calabi--Yau category is concentrated in degrees $-2,\dots,2$ (Corollary~\ref{cor:tails}).

\subsection{The trace of an endomorphism}
For $E\in\cD$ and $f\in\Ext^j(E,E)$, we denote by $\Tr_E(f)\in\HH_{-j}(\cD)$ the class of the
Hochschild chain of length zero defined by $f$. For $\gamma\in\HH^j(\cD)$, we denote by
$\gamma_E\in\Ext^j(E,E)$ its characteristic morphism and by
$\gamma\cap(-)\colon\HH_i(\cD)\to\HH_{i-j}(\cD)$ the cap product. We use the following properties
\cite{Shk13,CW10}:
\begin{equation}\label{eq:cap}
\Tr_E(\id_E)=\ch(E),\qquad\Tr_E(\gamma_E)=\gamma\cap\ch(E),\qquad
\Tr_{E\boxtimes E'}(f\boxtimes f')=\pm\Tr_E(f)\otimes\Tr_{E'}(f'),
\end{equation}
where $E'$ is an object of a smooth proper dg category $\cD'$, $f'\in\Ext^{j'}(E',E')$, and the
last identity uses the K\"unneth isomorphism
$\HH_*(\cD\otimes\cD')\cong\HH_*(\cD)\otimes\HH_*(\cD')$. Moreover, $\Tr$ is compatible with dg
functors. If $\cC$ is a connected $2$-Calabi--Yau category and $\eta\in\HH_2(\cC)$ induces
$\cC^\vee\cong\cC[2]$, then the map $\gamma\mapsto\gamma\cap\eta$ is an isomorphism
$\HH^i(\cC)\cong\HH_{2-i}(\cC)$, and for $E\in\cC$ the map $\Tr_E\colon\Ext^2(E,E)\to\HH_{-2}(\cC)$ is
dual to the map $\HH^0(\cC)\cong\HH_2(\cC)\to\End(E)$, $\gamma\mapsto\gamma_E$, under Serre duality and
the pairing of \cite{Shk13}, see \cite{CW10}. Hence there is an isomorphism
$\varepsilon_\eta\colon\HH_{-2}(\cC)\to\CC$ such that
\begin{equation}\label{eq:serretrace}
\varepsilon_\eta(\Tr_E(f))=\tr_E(f)\quad\text{for all }E\in\cC\text{ and }f\in\Ext^2(E,E),
\end{equation}
where $\tr_E\colon\Ext^2(E,E)\to\CC$ is the Serre trace. In particular, $\Tr_E$ is injective on
$\Ext^2(E,E)$ if $E$ is simple.

\begin{lemma}\label{lem:diag}
Assume that $\cD^\vee\cong\cD[d]$ in $\Perf(\cD^\env)$ for some $d\in\ZZ$. Then the map
$\HH^j(\cD)=\Ext^j_{\cD^\env}(\cD,\cD)\to\HH_{-j}(\cD^\env)$, $\gamma\mapsto\Tr_\cD(\gamma)$, is injective
for every $j$.
\end{lemma}
\begin{proof}
The endomorphism $\gamma$ of the object $\cD\in\Perf(\cD^\env)$ is the characteristic morphism of
$1\otimes\gamma\in\HH^0(\cD^\op)\otimes\HH^j(\cD)$. By \cite{Shk13}, the class
$\ch(\cD)\in\HH_0(\cD^\env)=\bigoplus_i\HH_i(\cD^\op)\otimes\HH_{-i}(\cD)$ corresponds to the identity
of $\HH_*(\cD)$ under the perfect pairing between $\HH_*(\cD^\op)$ and $\HH_*(\cD)$. By
\eqref{eq:cap}, $\Tr_\cD(\gamma)=(1\otimes\gamma)\cap\ch(\cD)$ corresponds to the operator
$\gamma\cap(-)$ on $\HH_*(\cD)$. This operator is nonzero for $\gamma\ne0$, since
$\HH^j(\cD)\to\HH_{d-j}(\cD)$, $\gamma\mapsto\gamma\cap\eta$, is an isomorphism for a class
$\eta\in\HH_d(\cD)$ inducing $\cD^\vee\cong\cD[d]$.
\end{proof}

\subsection{Families over the affine line}
\begin{proposition}\label{prop:affine}
Let $B$ be a smooth proper dg algebra over $\CC$, let $P\in\Perf(B[t])$, and put
$P_0\coloneqq P\otimes_{\CC[t]}\CC[t]/(t)\in\Perf(B)$. Then $\ch(P)=\ch(P_0)\otimes1$ in
$\HH_0(B[t])=\HH_0(B)\otimes\CC[t]\oplus\HH_{-1}(B)\otimes\CC[t]\,dt$.
\end{proposition}
\begin{proof}
\emph{Step 1.} Put $D\coloneqq\RHom_{B[t]}(M,M)$ for $M\coloneqq P\oplus P_0[t]\oplus B[t]$, and let
$f\colon\CC^3\to D$ be the homomorphism of dg algebras given by the three projectors, with
idempotents $e_1,e_2,e_3\in\CC^3$. Since $D$ is Morita equivalent to $B[t]$, we have
$\HH_0(f)(e_1-e_2)=\ch(P)-\ch(P_0)\otimes1$. Since evaluation at $t=0$ induces an isomorphism
$\HP_0(B[t])\cong\HP_0(B)$ \cite[Proposition~3.1]{Tab12} and $P\otimes_{\CC[t]}\CC\cong P_0$, we have
$\HP_0(f)(e_1-e_2)=0$.

\emph{Step 2.} By \cite{Toe08}, there are a finitely generated $\ZZ$-subalgebra $R\subset\CC$,
smooth over $\ZZ$, a smooth proper dg algebra $B_R$ over $R$ and $P_R\in\Perf(B_R[t])$ with
$B_R\otimes_R\CC\simeq B$ and $P_R\otimes_R\CC\simeq P$. Let $f_R\colon R^3\to D_R$ be defined as in
Step~1. After localizing $R$, the $R$-modules $\HH_j(B_R/R)$ are projective of finite rank, they
vanish for $|j|>c$ for some $c$, and
$\HH_j(D_R/R)\cong\HH_j(B_R/R)[t]\oplus\HH_{j-1}(B_R/R)[t]\,dt$. For an $R$-algebra $k$, put
$D_k\coloneqq D_R\otimes_Rk$. Let $C_k$ be the Hochschild mixed complex of $D_k$, and
$F^n\coloneqq u^nC_k[[u]]\subset C_k((u))$ with $|u|=-2$. Since $\HH_j(D_k/k)=0$ for $|j|>c+1$, the
natural maps $H_0(C_k((u)))\leftarrow H_0(F^{-n})\to H_0(F^{-n}/F^n)$ are isomorphisms for
$n>c+2$. The complex $F^{-n}/F^n$ has a finite filtration whose graded pieces are shifts of
$C_k$, so it commutes with base change in $k$. Hence the class $\HP_0(f_R)(e_1-e_2)$ is annihilated
by a nonzero element of $R$, and after localizing $R$ we get $\HP_0(f_k)(e_1-e_2)=0$ for every
residue field $k$ of $R$.

\emph{Step 3.} Let $k$ be the residue field of a closed point of $\Spec R$, of characteristic
$p$. Then $k$ is finite, $R\to k$ lifts to $R\to W_2(k)$, and $D_k$ is homologically smooth and
homologically bounded. If $p$ is large enough, the reduced Hochschild cohomology of $D_k$
vanishes in degrees $\ge2p$ by \cite[(5.1)]{Kal17}. By \cite[Theorem~1.3(ii) and Theorem~5.1]{Kal17},
$\HP_*(D_k)$ is the abutment of the conjugate spectral sequence
$\HH_*(D_k^{(1)})((u^{-1}))\Rightarrow\HP_*(D_k)$, which degenerates and is natural in $D_k$; the same
holds for $k^3$. In $\HP_0(k^3)$, the conjugate filtration has one graded piece
$\HH_0((k^3)^{(1)})$, and the symbol of $e_i$ is $ae_i^{(1)}$ for some $a\in k^*$ independent of $i$.
Hence Step~2 gives $\HH_0(f_k^{(1)})(e_1^{(1)}-e_2^{(1)})=0$, and $\HH_0(f_k)(e_1-e_2)=0$ since $k$ is
perfect.

\emph{Step 4.} The class $\HH_0(f_R)(e_1-e_2)$ lies in a projective $R$-module of finite rank and
vanishes at all closed points of $\Spec R$ of sufficiently large residue characteristic, which
are dense in $\Spec R$. Hence it vanishes, and $\ch(P)=\ch(P_0)\otimes1$.
\end{proof}

The reduction to positive characteristic in this proof follows the proof of the degeneration
of the Hodge-to-de Rham spectral sequence in \cite[Theorem~5.4]{Kal17}.

\begin{lemma}\label{lem:ks}
Let $T$ be a smooth affine variety, $P\in\cD\otimes\Perf(T)$, $s\in T(\CC)$ and $v,w\in T_sT$. For
$i\ge0$, let $\ch_i(P)$ be the component of $\ch(P)$ in $\HH_{-i}(\cD)\otimes\Omega^i(T)$ under
$\HH_0(\cD\otimes\Perf(T))=\bigoplus_i\HH_{-i}(\cD)\otimes\Omega^i(T)$, and let
$\KS_s\colon T_sT\to\Ext^1(P_s,P_s)$ be the Kodaira--Spencer map of $P$. Then:
\begin{enumerate}
\item $\langle\ch_1(P)(s),v\rangle=\pm\Tr_{P_s}(\KS_s(v))$.
\item $\langle\ch_2(P)(s),v\wedge w\rangle=\pm\Tr_{P_s}(\KS_s(v)\circ\KS_s(w))$.
\end{enumerate}
\end{lemma}
\begin{proof}
Extend $v,w$ to derivations $\partial,\partial'$ of $\cO(T)$ with classes
$\gamma_\partial,\gamma_{\partial'}\in\HH^1(\Perf(T))$. By the K\"unneth formula, the components of
$(1\otimes\gamma_\partial)\cap\ch(P)$ and of
$(1\otimes\gamma_\partial\gamma_{\partial'})\cap\ch(P)$ in $\HH_*(\cD)\otimes\cO(T)$ are
$\pm\langle\ch_1(P),\partial\rangle$ and $\pm\langle\ch_2(P),\partial\wedge\partial'\rangle$. By
\eqref{eq:cap}, these classes are the traces of the characteristic morphisms
$(1\otimes\gamma_\partial)_P$ and $(1\otimes\gamma_\partial)_P\circ(1\otimes\gamma_{\partial'})_P$. The
morphism $(1\otimes\gamma_\partial)_P$ is the Atiyah class of $P$ contracted with $\partial$, and
its restriction to $s$ is $\pm\KS_s(v)$.
\end{proof}

The corresponding statement for the Atiyah class of a perfect complex on a smooth variety is
\cite[Proposition~5]{Mar09}.

\subsection{Nilpotent endomorphisms and endomorphisms of negative degree}
\begin{theorem}\label{thm:nil}
Let $\cD$ be a smooth proper dg category over $\CC$, $E\in\cD$ and $f\in\Ext^j(E,E)$. If
$j<0$, or if $j=0$ and $f$ is nilpotent, then $\Tr_E(f)=0$.
\end{theorem}
\begin{proof}
Let $j=0$ and $f^N=0$. Let $Y$ be an elliptic curve with an affine open cover $Y=U\cup V$, and
let $c\in\cO(U\cap V)$ represent a class $0\ne\alpha\in H^1(Y,\cO_Y)$. Since $1+tcf$ is an
automorphism of $E\boxtimes\cO_{(U\cap V)\times\AAA^1}$ with inverse $\sum_{i<N}(-tcf)^i$, Zariski
descent for $\cD\otimes\Perf(-)$ gives an object $G\in\cD\otimes\Perf(Y\times\AAA^1)$ with
$G|_{U\times\AAA^1}\cong E\boxtimes\cO$, $G|_{V\times\AAA^1}\cong E\boxtimes\cO$ and transition
automorphism $1+tcf$. Then $G|_{t=0}\cong E\boxtimes\cO_Y$ and
$\KS_0(\partial_t)=f\boxtimes\alpha$. By Proposition~\ref{prop:affine}, applied to a dg algebra $B$
with $\Perf(B)\simeq\cD\otimes\Perf(Y)$, and by Lemma~\ref{lem:ks} and \eqref{eq:cap}, we get
$\Tr_E(f)\otimes\Tr_{\cO_Y}(\alpha)=0$ in $\HH_0(\cD)\otimes\HH_{-1}(\Perf(Y))$. Since
$\Tr_{\cO_Y}(\alpha)=\alpha\cap\ch(\cO_Y)=\alpha\ne0$, we get $\Tr_E(f)=0$.

Let $j=-r<0$. Let $A$ be an abelian variety of dimension $r$ and
$0\ne\beta\in H^r(A,\cO_A)$. Then $f\boxtimes\beta\in\End(E\boxtimes\cO_A)$ satisfies
$(f\boxtimes\beta)^2=0$, so
$\pm\Tr_E(f)\otimes\Tr_{\cO_A}(\beta)=\Tr_{E\boxtimes\cO_A}(f\boxtimes\beta)=0$ by the first case, and
$\Tr_{\cO_A}(\beta)=\beta\ne0$.
\end{proof}

\begin{corollary}\label{cor:tails}
Let $\cD$ be a smooth proper dg category over $\CC$ with $\cD^\vee\cong\cD[d]$ in
$\Perf(\cD^\env)$.
\begin{enumerate}
\item $\HH^i(\cD)=0$ for $i<0$ and for $i>2d$, and the algebra $\HH^0(\cD)$ is reduced.
\item If $\cC$ is a connected $2$-Calabi--Yau category, $a\coloneqq\dim\HH^1(\cC)$ and
$b\coloneqq\dim\HH^2(\cC)$, then $(\dim\HH^i(\cC))_{0\le i\le4}=(1,a,b,a,1)$,
$(h_i(\cC))_{-2\le i\le2}=(1,a,b,a,1)$, and $\HH^i(\cC)=0=\HH_{i-2}(\cC)$ for $i\notin\{0,\dots,4\}$.
\end{enumerate}
\end{corollary}
\begin{proof}
\textup{(a)} Let $\gamma\in\HH^i(\cD)$ with $i<0$, or with $i=0$ and $\gamma$ nilpotent. Then
$\Tr_\cD(\gamma)=0$ by Theorem~\ref{thm:nil} applied to $\cD\in\Perf(\cD^\env)$, so $\gamma=0$ by
Lemma~\ref{lem:diag}. Since $(\cD^\env)^\vee\cong\cD^\env[2d]$, Serre duality in $\Perf(\cD^\env)$
gives $\HH^i(\cD)\cong\HH^{2d-i}(\cD)^\vee$. \textup{(b)} follows from \textup{(a)},
$\HH^0(\cC)=\CC$ and $\HH^i(\cC)\cong\HH_{2-i}(\cC)$.
\end{proof}

\section{Moduli spaces at a fixed phase}\label{sec:phase}

In this section, $\cC$ is a connected $2$-Calabi--Yau category. The goal is to construct proper
good moduli spaces of semistable objects of a fixed phase (Proposition~\ref{prop:goodspace}), to
refine them by a numerical weight (Proposition~\ref{prop:king}), and to describe the moduli
spaces of simple objects (Proposition~\ref{prop:stablefamily}).

We denote by $\fM_\cC$ the stack of objects $E$ of $\cC$ with $\Ext^i(E,E)=0$ for $i<0$. It is an
algebraic stack, locally of finite type over $\CC$, and its tangent complex at $E$ is
$\RHom(E,E)[1]$ \cite[Theorem~3.6 and Corollary~3.17]{TV07}, \cite[Theorems~7.1 and~7.5]{HP24}.

\subsection{Local constancy of classes}
\begin{lemma}\label{lem:locconst}
Let $\cD$ be a smooth proper dg category with a bounded t-structure, let
$\lambda\colon K_0(\cD)\to\Lambda$ be a homomorphism to a free abelian group of finite rank, let $T$
be a connected scheme of finite type over $\CC$ and $E\in\cD\otimes\Perf(T)$. Then
$\lambda([E_t])$ is independent of $t\in T(\CC)$.
\end{lemma}
\begin{proof}
Any two points of $T(\CC)$ are connected by a chain of images of smooth connected curves, so we
may assume that $T=U$ is a smooth connected curve with smooth projective completion $Y$. The
cokernel of $K_0(\cD\otimes\Perf(Y))\to K_0(\cD\otimes\Perf(U))$ embeds into
$\bigoplus_{y\in Y\smallsetminus U}K_{-1}(\cD\otimes\Perf_{\{0\}}(\AAA^1))$. The category
$\cD\otimes\Perf_{\{0\}}(\AAA^1)$ is the category of pairs $(M,n)$ with $M\in\cD$ and
$n\in\End(M)$ nilpotent, and the truncation functors of $\cD$ define a bounded t-structure on it.
Hence its $K_{-1}$ vanishes by \cite[Theorem~1.1]{AGH19}, and $[E]$ is the restriction of a class
$\xi\in K_0(\cD\otimes\Perf(Y))$. For $t,t'\in U(\CC)$ we have
$[E_t]-[E_{t'}]=\pi_*(\xi\cdot([\cO_t]-[\cO_{t'}]))$, where
$\pi_*\colon K_0(\cD\otimes\Perf(Y))\to K_0(\cD)$ is the pushforward. Since
$[\cO_t]-[\cO_{t'}]$ lies in the image of the divisible group $\Pic^0(Y)$ under the homomorphism
$\Pic(Y)\to K_0(Y)$, $L\mapsto[L]-[\cO_Y]$, we get $\lambda([E_t])=\lambda([E_{t'}])$.
\end{proof}

This is the condition of \cite[Example~2.29]{HR25}.

\subsection{Semistable objects}
\begin{proposition}\label{prop:goodspace}
Let $\sigma=(Z,\cP)$ be a locally finite stability condition on $\cC$ satisfying the support
property with respect to $v\colon K_0(\cC)\to\Lambda$ and conditions \textup{(F)} and \textup{(D)}
of Section~\ref{sec:mass}. For $\phi\in\RR$, $\lambda\in\Lambda$ and $\nu\in N(\cC)$, the objects
$E\in\cP(\phi)$ with $v(E)=\lambda$ and $[E]=\nu$ form an open substack
$\fM_\sigma(\phi,\lambda,\nu)\subset\fM_\cC$ of finite type with affine diagonal, which admits a
proper good moduli space.
\end{proposition}
\begin{proof}
Since $\cP((0,1])$ is the heart of a bounded t-structure on $\cC$, Lemma~\ref{lem:locconst}
shows that $v$ and the class in $N(\cC)$ are locally constant in families, so $\sigma$ defines a
locally constant stability condition in the sense of \cite[Definition~2.28 and Example~2.29]{HR25}. Let $G$ be a classical
generator of $\cC$. By Theorem~\ref{thm:properness}, there is a function
$f\colon\RR_{>0}\to\ZZ_{\ge0}$ with $\hom^0(G,E)\le f(m_\sigma(E))$ for all $0\ne E\in\cC$. The
implication $(1)\Rightarrow(3)$ of \cite[Theorem~2.35]{HR25}, whose assumption on $G$ holds by
\cite[Remark~2.36]{HR25}, shows that the objects $E\in\cP(\phi)$ with $v(E)=\lambda$ form an open
substack of $\fM_\cC$ with affine diagonal, which admits a proper good moduli space; it is of
finite type since good moduli space morphisms are quasi-compact. Fixing $\nu$ selects an open and
closed substack, which is the preimage of an open and closed subspace of the good moduli space by
\cite[Theorem~4.16]{Alp13}.
\end{proof}

\begin{proposition}\label{prop:king}
In the situation of Proposition~\ref{prop:goodspace}, put
$\cX\coloneqq\fM_\sigma(\phi,\lambda,\nu)$ with good moduli space $q\colon\cX\to X$, and let
$\theta\in\Hom(N(\cC),\ZZ)$ with $\theta(\nu)=0$. Let $\cX^\theta\subset\cX$ be the substack of the
objects $E$ such that $\theta(E')\ge0$ for every subobject $E'\subset E$ in the abelian category
$\cP(\phi)$. Then $\cX^\theta$ is open in $\cX$ and admits a good moduli space which is projective
over $X$.
\end{proposition}
\begin{proof}
Put $\Theta\coloneqq[\AAA^1/\GG_m]$. A morphism $g\colon\Theta\to\cX$ with $g(1)=E$ corresponds to a
filtration $E=E_{j_0}\supset E_{j_0+1}\supset\dots\supset E_{j_1}=0$ by subobjects in $\cP(\phi)$,
such that $g(0)=\bigoplus_jE_j/E_{j+1}$ with $\GG_m$ acting on $E_j/E_{j+1}$ with weight $j$, as in
the proof of \cite[Lemma~2.33]{HR25}. Put $\mu(g)\coloneqq\sum_jj\,\theta(E_j/E_{j+1})$. Since
$\theta(E)=0$, we have $\mu(g)=\sum_{j_0<j<j_1}\theta(E_j)$, so
\begin{equation}\label{eq:thetatest}
E\in\cX^\theta\iff\mu(g)\ge0\ \text{for every}\ g\colon\Theta\to\cX\ \text{with}\ g(1)=E .
\end{equation}
Since $\chi$ is nondegenerate on $N(\cC)$, there are $m\ge1$ and objects $W_i\in\cC$, $n_i\in\ZZ$
with $m\theta=\sum_in_i\chi(W_i,-)$. Let $L$ be the line bundle
$\bigotimes_i\det\cHom_{\cX}(W_i\boxtimes\cO_\cX,\cU)^{\otimes n_i}$ on $\cX$ or its dual, where
$\cU$ is the universal object, normalized so that $\GG_m$ acts on $g^*L|_0$ with weight
$m\mu(g)$ for every $g$.

A closed point $x$ of $\cX$ is an object $\bigoplus_iS_i^{\oplus m_i}$ with pairwise
non-isomorphic stable objects $S_i\in\cP(\phi)$, and its stabilizer is
$G_x=\prod_i\mathrm{GL}_{m_i}$. By \cite[Theorem~4.12]{AHR20}, there are an affine scheme
$\Spec A$ with an action of $G_x$ and a cartesian square with horizontal \'etale morphisms
$[\Spec A/G_x]\to\cX$ and $\Spec A^{G_x}\to X$, together with a point $o\in\Spec A$ which is
fixed by $G_x$ and maps to $x$. Let $\rho$ be the character of $G_x$ on the fibre of $L$ at $o$.
Since $G_x$ is reductive, $L\otimes\rho^{-1}$ has a $G_x$-invariant section which does not vanish
at $o$. Hence, after shrinking $\Spec A^{G_x}$, the restriction of $L$ to $[\Spec A/G_x]$ is given
by the character $\rho$. Every $g\colon\Theta\to\cX$ such that $q(g(1))$ lies in the image of
$\Spec A^{G_x}$ lifts to $[\Spec A/G_x]$, since $q\circ g$ factors through a point. By
\cite[Proposition~2.5]{Kin94}, applied to a $G_x$-equivariant closed embedding of $\Spec A$ into a
representation of $G_x$, and by \eqref{eq:thetatest}, the preimage of $\cX^\theta$ in
$[\Spec A/G_x]$ is the semistable locus $[(\Spec A)^{ss}_\rho/G_x]$ of the character $\rho$,
whose good moduli space $\Proj\bigoplus_{k\ge0}\{a\in A\mid g\cdot a=\rho(g)^ka\}$ is projective
over $\Spec A^{G_x}$. Hence $\cX^\theta$ is open, and
$\Proj_X\bigoplus_{k\ge0}q_*(L^{\otimes k})$ is a good moduli space of $\cX^\theta$ by
\cite[Proposition~4.7]{Alp13}.
\end{proof}

For the moduli of representations of a quiver, this is \cite[Proposition~3.1]{Kin94}; see also
\cite[Section~11]{Alp13} for semistable loci of line bundles on stacks with a good moduli space.

\subsection{Simple objects}
\begin{proposition}\label{prop:stablefamily}
\begin{enumerate}
\item The stack $\fM_\cC$ is smooth at every simple object $E$ of $\cC$.
\item Let $\cX\subset\fM_\cC$ be an open substack all of whose $\CC$-points are simple objects, with
a good moduli space $q\colon\cX\to X$. Then $X$ is a smooth algebraic space, $q$ is a
$\GG_m$-gerbe whose class $\alpha\in H^2(X,\GG_m)$ is torsion on every connected component of $X$,
and the universal object $\cU\in\cC\otimes\Perf(X,\alpha)$ has the property that
$\KS_x\colon T_xX\to\Ext^1(\cU_x,\cU_x)$ is an isomorphism for every $x\in X(\CC)$. In particular,
$\dim_xX=2-\chi(\cU_x,\cU_x)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} Let $\eta\in\HH_2(\cC)$ induce $\cC^\vee\cong\cC[2]$. The obstructions to lifting
$\eta$ to negative cyclic homology lie in $\HH_{2j+1}(\cC)$ for $j\ge1$, which vanish by
Corollary~\ref{cor:tails}. Hence $\cC$ has a left $2$-Calabi--Yau structure. The Serre trace
$\tr\colon\Ext^2(E,E)\to\CC$ is an isomorphism, and the form $(\xi_1,\xi_2)\mapsto\tr(\xi_1\xi_2)$
on $\Ext^1(E,E)$ is nondegenerate with $\tr(\xi_1\xi_2)=-\tr(\xi_2\xi_1)$. Hence $\ext^1(E,E)$ is
even, and the dg algebra $\RHom(E,E)$ is formal by \cite[Theorem~1.2]{Dav21}. Therefore the
deformations of $E$ over a local Artin algebra $A$ are given by the elements
$\xi\in\Ext^1(E,E)\otimes\fm_A$ with $\xi\cdot\xi=0$ in $\Ext^2(E,E)\otimes\fm_A$, and this
equation holds for all $\xi$. Hence $\fM_\cC$ is formally smooth at $E$.

\textup{(b)} By \cite[Theorem~7.1]{HP24}, $\cX$ is a $\GG_m$-gerbe over an algebraic space, which is
a good moduli space of $\cX$ and hence equal to $X$ by \cite[Theorem~6.6]{Alp13}. By
\textup{(a)} and the description of the tangent complex, $X$ is smooth with
$T_xX\cong\Ext^1(\cU_x,\cU_x)$ via $\KS_x$, and $\dim_xX=2-\chi(\cU_x,\cU_x)$ by
\eqref{eq:tangent}. For a classical generator $G$ of $\cC$ and a connected component $X'$ of $X$,
some cohomology sheaf of $\cHom_{\cX}(G\boxtimes\cO_\cX,\cU)$ has positive rank $\rho$ on
$q^{-1}(X')$; it is perfect of weight one, so its determinant is a line bundle of weight $\rho$ and
$\rho\,\alpha|_{X'}=0$.
\end{proof}

For moduli spaces of sheaves on K3 and abelian surfaces, the smoothness is due to Mukai
\cite{Muk84}; for families of $2$-Calabi--Yau categories which are admissible subcategories of
derived categories of varieties, see \cite[Theorem~1.4]{Per22}.

\section{A proper family of simple objects}\label{sec:famcons}

In this section, we construct a simple family in a category $\cC$ as in
Theorem~\ref{thm:main} (Proposition~\ref{prop:produce}). The main step is the existence of a
stable object $E$ with $\ext^1(E,E)>0$ for every stability condition (Corollary~\ref{cor:nonrigid}).

\subsection{Extensions of simple objects of a heart}
\begin{lemma}\label{lem:quiver}
Let $I=I_0\sqcup I_1$ be a finite set, let $m_{ij}\in\ZZ_{\ge0}$ for $(i,j)\in I_0\times I_1$, and let
$\mathcal Q$ be the quiver with vertex set $I$ and $m_{ij}$ arrows from $i\in I_0$ to $j\in I_1$. Put
$q(x)\coloneqq\sum_{i\in I}x_i^2-\sum_{(i,j)\in I_0\times I_1}m_{ij}x_ix_j$. Let $d\in\ZZ_{>0}^I$ be
such that $q(d)<q(b)+q(d-b)$ for all $b\in\ZZ^I$ with $0\le b\le d$ and $b\notin\{0,d\}$. Then there
is a representation $V$ of $\mathcal Q$ of dimension vector $d$ with $\End_{\mathcal Q}(V)=\CC$.
\end{lemma}
\begin{proof}
Let $\mathcal R\coloneqq\prod_{(i,j)}\Hom(\CC^{d_i},\CC^{d_j})^{m_{ij}}$ be the space of
representations. If $\End_{\mathcal Q}(V)\ne\CC$, then $\End_{\mathcal Q}(V)$ contains an idempotent
$\epsilon\notin\{0,1\}$ or an element $\epsilon\ne0$ with $\epsilon^2=0$. Let $b_i$ be the rank of
$\epsilon$ at the vertex $i$ and $c\coloneqq d-b$; then $b\notin\{0,d\}$. The idempotents (resp.\
the square-zero endomorphisms) of $\CC^{d_i}$ of rank $b_i$ form a variety of dimension
$2b_ic_i$, and for a fixed $\epsilon$ the linear maps $\CC^{d_i}\to\CC^{d_j}$ commuting with
$\epsilon$ form a space of dimension $b_ib_j+c_ic_j$. Hence the set of $V\in\mathcal R$ admitting
such an $\epsilon$ with rank vector $b$ has codimension at least
$\sum_{(i,j)}m_{ij}(b_ic_j+c_ib_j)-2\sum_ib_ic_i=q(b)+q(c)-q(d)>0$. Since there are finitely many
$b$, a general $V\in\mathcal R$ satisfies $\End_{\mathcal Q}(V)=\CC$.
\end{proof}

Similar dimension counts are used in \cite{Kac80} to describe the dimension vectors of
representations with trivial endomorphism ring.

\begin{lemma}\label{lem:extquiver}
Let $\mathcal B$ be a $\CC$-linear abelian category with finite-dimensional spaces
$\Ext^i_{\mathcal B}$ for $i\le1$, and let $(S_i)_{i\in I}$ be pairwise non-isomorphic simple objects
of $\mathcal B$ with $\End(S_i)=\CC$. Let $I=I_0\sqcup I_1$ and $\mathcal Q$ be as in
Lemma~\ref{lem:quiver}, with $m_{ij}\le\dim\Ext^1_{\mathcal B}(S_i,S_j)$. For every representation
$V=(V_i)_{i\in I}$ of $\mathcal Q$ there is an exact sequence
$0\to\bigoplus_{j\in I_1}S_j\otimes V_j\to E_V\to\bigoplus_{i\in I_0}S_i\otimes V_i\to0$ in $\mathcal B$
with $\End_{\mathcal B}(E_V)\cong\End_{\mathcal Q}(V)$.
\end{lemma}
\begin{proof}
Choose injections $\CC^{m_{ij}}\to\Ext^1_{\mathcal B}(S_i,S_j)$. They induce an injection of
$\prod_{(i,j)}\Hom(V_i,V_j)^{m_{ij}}$ into
$\Ext^1_{\mathcal B}(\bigoplus_{i\in I_0}S_i\otimes V_i,\bigoplus_{j\in I_1}S_j\otimes V_j)$, and we let
$E_V$ be the extension defined by the image $\xi_V$ of $V$. Since $\Hom(S_i,S_j)=0$ for $i\ne j$, an
endomorphism of $E_V$ is uniquely determined by a pair
$(f_0,f_1)\in\prod_{i\in I_0}\End(V_i)\times\prod_{j\in I_1}\End(V_j)$ with
$f_1\circ\xi_V=\xi_V\circ f_0$, that is, by an element of $\End_{\mathcal Q}(V)$.
\end{proof}

\begin{proposition}\label{prop:brick}
Let $\cC$ be a connected $2$-Calabi--Yau category and let $\sigma=(Z,\cP)$ be a locally finite
stability condition on $\cC$ with $Z(K_0(\cC))\subset\ZZ+i\ZZ$. Then there is a simple object
$E\in\cP(1)$ with $\chi(E,E)\le0$.
\end{proposition}
\begin{proof}
Put $\cA\coloneqq\cP((0,1])$ and $\mathcal B\coloneqq\cP(1)$. If there is a $\sigma$-stable object $S$
with $\phi(S)=1$ and $\chi(S,S)\le0$, we take $E\coloneqq S$. Suppose that every $\sigma$-stable object
$S$ with $\phi(S)=1$ satisfies $\chi(S,S)=2$. For a finite set $(S_i)_{i\in I}$ of pairwise
non-isomorphic such objects, put $m_{ij}\coloneqq\ext^1(S_i,S_j)=m_{ji}$ and
$g_I(x)\coloneqq\sum_{i,j}\chi(S_i,S_j)x_ix_j=2\sum_ix_i^2-2\sum_{i<j}m_{ij}x_ix_j$.

Suppose first that $g_I$ is positive definite for every $I$. Then the classes $[S_i]\in N(\cC)$
are linearly independent, so $\mathcal B$ has finitely many simple objects $S_1,\dots,S_k$, and
there is $c>0$ with $\chi(Q,Q)\ge c\,\ell(Q)^2$ for all $Q\in\mathcal B$, where $\ell$ is the length.
For $X\in\cA$ and a quotient $X\to Q$ in $\cA$ with $Q\in\mathcal B$, we get
$c\,\ell(Q)^2\le\chi(Q,Q)\le2\hom^0(Q,Q)\le2\hom^0(X,Q)\le2\ell(Q)\max_i\hom^0(X,S_i)$. For a chain
$\dots\subset X_2\subset X_1\subset X$ in $\cA$ we have $X_{j_0}/X_j\in\mathcal B$ for
$j\ge j_0\gg0$, so the chain is stationary. Since $\cA$ is noetherian by the proof of
Lemma~\ref{lem:chargechange}\textup{(a)}, it is of finite length, which contradicts
Lemma~\ref{lem:nofinite}.

Hence there is a set $I$, minimal for inclusion, such that $g_I$ is not positive definite. Since
$g_I(|x|)\le g_I(x)$, there is $d\in\ZZ_{\ge0}^I\smallsetminus\{0\}$ with $g_I(d)\le0$, and we choose
$d$ with $\sum_id_i$ minimal. Then $d_i>0$ for all $i$, the graph with vertex set $I$ and $m_{ij}$
edges between $i$ and $j$ is connected, and $g_I(b)\ge2$ for all $b\in\ZZ^I$ with $0\le b\le d$ and
$b\notin\{0,d\}$. If this graph is bipartite with parts $I_0,I_1$, then $q\coloneqq\frac12g_I$
satisfies the assumption of Lemma~\ref{lem:quiver}. Otherwise, let $I'\subset I$ be the vertex set
of an odd cycle of minimal length. Then $g_I(1_{I'})\le0$, so $I'=I$ and $d=1_I$ by minimality, and
the graph is a cycle of odd length with simple edges: it has no chords by the minimality of the
length, and $g_I(e_i+e_j)\le0$ if $m_{ij}\ge2$.
Removing one edge, we obtain a bipartite graph with form $q'(x)\ge\frac12g_I(x)$ and $q'(d)=1$, so
$q'$ satisfies the assumption of Lemma~\ref{lem:quiver}. In both cases,
Lemmas~\ref{lem:quiver} and~\ref{lem:extquiver} give an object $E\in\mathcal B$ with $\End(E)=\CC$
and $[E]=\sum_id_i[S_i]$. Then $E$ is simple and $\chi(E,E)=g_I(d)\le0$.
\end{proof}

\subsection{Uncountably many classes}
\begin{proposition}\label{prop:uncount}
Let $\cC$ be a connected $2$-Calabi--Yau category and let $E\in\cC$ be a simple object with
$\ext^1(E,E)>0$. Then there are a smooth connected affine variety $T$, a point $t_0\in T(\CC)$ and
$\cW\in\cC\otimes\Perf(T)$ such that $\cW_{t_0}\cong E$, such that $\cW_t$ is simple with
$\ext^1(\cW_t,\cW_t)=\ext^1(E,E)$ for all $t\in T(\CC)$, and such that the set
$\{[\cW_t]\mid t\in T(\CC)\}\subset K_0(\cC)_\QQ$ is uncountable.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:stablefamily}\textup{(a)}, there are a smooth connected affine variety
$T$, a point $t_0$ and a smooth morphism $T\to\fM_\cC$ mapping $t_0$ to $E$, with corresponding
family $\cW$, and we may assume that all $\cW_t$ are simple; then
$\ext^1(\cW_t,\cW_t)=2-\chi(\cW_t,\cW_t)$ is independent of $t$. Moreover,
$\KS_{t_0}\colon T_{t_0}T\to\Ext^1(E,E)$ is surjective. Since
$\Tr_E\colon\Ext^2(E,E)\to\HH_{-2}(\cC)$ is injective by \eqref{eq:serretrace} and the Serre pairing on $\Ext^1(E,E)$ is
nondegenerate, Lemma~\ref{lem:ks}\textup{(b)} gives $\ch_2(\cW)(t_0)\ne0$.

Suppose that $\{[\cW_t]\}$ is countable. Then there are a countable algebraically closed subfield
$k\subset\CC$ and models $\cC_k$, $T_k$, $\cW_k$ over $k$ such that $[\cW_t]$ lies in the image of
$K_0(\cC_k)_\QQ$ for all $t\in T(\CC)$. Choose an embedding $k(T_k)\to\CC$ over $k$, with
corresponding point $t_1\in T(\CC)$, and $\gamma\in K_0(\cC_k)_\QQ$ mapping to $[\cW_{t_1}]$. For a
field extension $K\subset K'$, the map $K_0(\cC_K)_\QQ\to K_0(\cC_{K'})_\QQ$ is injective: a relation
over $K'$ is defined over a finitely generated $K$-algebra and specializes to a finite extension
$K''$ of $K$, and the composition $K_0(\cC_K)\to K_0(\cC_{K''})\to K_0(\cC_K)$ is multiplication by
$[K'':K]$. Hence $[\cW_{k(T_k)}]=\gamma\otimes k(T_k)$, and there is a dense open subset
$T'\subset T_k$ with $[\cW_k|_{T'}]=\gamma\boxtimes[\cO_{T'}]$ in
$K_0(\cC_k\otimes\Perf(T'))_\QQ$. Then $\ch_2(\cW)$ vanishes on $T'_\CC$, hence on $T$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:rigid}
Let $\cD$ be a smooth proper dg category over $\CC$. The set of isomorphism classes of objects
$E\in\cD$ with $\Ext^1(E,E)=0$ is countable.
\end{lemma}
\begin{proof}
Let $k\subset\CC$ be a countable algebraically closed subfield with a model $\cD_k$ of $\cD$. Let
$E\in\cD$ with $\Ext^1(E,E)=0$. There are an integral $k$-scheme $T$ of finite type,
$E_T\in\cD_k\otimes\Perf(T)$ and an embedding $k(T)\to\CC$ over $k$ with $E_T\otimes_{k(T)}\CC\cong E$.
After shrinking $T$, we have $\Ext^1(E_t,E_t)=0$ for all $t\in T(k)$. Fix $t\in T(k)$. Since
$\Ext^1(E_t,E_t)=0$, the identity of $E_t$ extends to a morphism
$E_t\boxtimes\cO_{T'}\to E_T|_{T'}$ on a neighborhood $T'$ of $t$, which is an isomorphism after
shrinking $T'$. Hence $E\cong E_t\otimes_k\CC$, and $\cD_k$ has countably many isomorphism classes of
objects.
\end{proof}

\begin{corollary}\label{cor:nonrigid}
Let $\cC$ be as in Theorem~\ref{thm:main}. For every locally
finite stability condition $\sigma$ on $\cC$, there is a $\sigma$-stable object $S$ with
$\ext^1(S,S)>0$.
\end{corollary}
\begin{proof}
Let $\tau$ be as in Theorem~\ref{thm:allstable}. After the action of an element of
$\widetilde{\mathrm{GL}}{}_2^+(\RR)$, Proposition~\ref{prop:brick} applies to $\tau$ and gives a
simple object $E$ with $\ext^1(E,E)>0$. By Proposition~\ref{prop:uncount}, $K_0(\cC)$ is
uncountable. If $\Ext^1(S,S)=0$ for all $\sigma$-stable objects $S$, then $K_0(\cC)$ is countable by
Lemma~\ref{lem:rigid}, since it is generated by the classes of the $\sigma$-stable objects.
\end{proof}

\subsection{Construction of the family}
\begin{proposition}\label{prop:produce}
Let $\cC$ be as in Theorem~\ref{thm:main}, let $\tau=(Z_\tau,\cP_\tau)$ be as in
Theorem~\ref{thm:allstable}, and let $E$ be a $\tau$-stable object with $\ext^1(E,E)>0$. Then there
are a simple family $(M,\alpha,\cU)$ in $\cC$ and $c\in\QQ$ such that $\alpha$ is torsion and
$[\cU_x]=c[E]$ in $N(\cC)_\QQ$ for all $x\in M(\CC)$. In particular,
$\dim M=2-c^2\chi(E,E)$.
\end{proposition}
\begin{proof}
The stability condition $\tau$ satisfies the support property with respect to
$Z_\tau\colon K_0(\cC)\to Z_\tau(K_0(\cC))$ and condition \textup{(F)}, and it satisfies
\textup{(D)} by Theorem~\ref{thm:allstable} and \eqref{eq:tangent}. Let $\phi$ be the phase of $E$. By
Theorem~\ref{thm:properness}, the set $\mathfrak N$ of the classes $[X]\in N(\cC)$ of the objects
$X\in\cP_\tau(\phi)$ with $|Z_\tau(X)|\le|Z_\tau(E)|$ is finite. Choose $\theta\in\Hom(N(\cC),\ZZ)$ with
$\theta([E])=0$ and $\theta(\nu)\ne0$ for all $\nu\in\mathfrak N\smallsetminus\QQ[E]$. Let
$\mathcal B_\theta\subset\cP_\tau(\phi)$ be the full subcategory of the objects $X$ with
$\theta(X)=0$ and $\theta(X')\ge0$ for all subobjects $X'\subset X$. It is an abelian subcategory of
finite length, closed under extensions, and $E\in\mathcal B_\theta$. Choose
$0\ne S\in\mathcal B_\theta$ with $|Z_\tau(S)|$ minimal. Then $[S]\in\mathfrak N$ and $\theta(S)=0$,
so $[S]=c[E]$ in $N(\cC)_\QQ$ for some $c\in\QQ$, and every $X\in\mathcal B_\theta$ with
$Z_\tau(X)=Z_\tau(S)$ is a simple object of the abelian category $\mathcal B_\theta$.

Let $\cX^\theta\subset\cX\coloneqq\fM_\tau(\phi,Z_\tau(S),[S])$ be as in
Proposition~\ref{prop:king}. Its $\CC$-points are the objects $X\in\mathcal B_\theta$ with
$Z_\tau(X)=Z_\tau(S)$ and $[X]=[S]$. They are simple objects of $\cC$, and $\Hom(X,X')=0$ if
$X\not\cong X'$. By Propositions~\ref{prop:goodspace}, \ref{prop:king}
and~\ref{prop:stablefamily}, $\cX^\theta$ is a $\GG_m$-gerbe over a smooth proper algebraic space of
dimension $2-\chi(S,S)=2-c^2\chi(E,E)\ge2$. Let $M$ be the connected component of this space
containing $S$, with the class $\alpha$ and the universal object $\cU$ of
Proposition~\ref{prop:stablefamily}. Then $(M,\alpha,\cU)$ is a simple family.
\end{proof}

\begin{corollary}\label{cor:produce}
Let $\cC$ be as in Theorem~\ref{thm:main}. Then there is a
simple family $(M,\alpha,\cU)$ in $\cC$ with $\alpha$ torsion.
\end{corollary}
\begin{proof}
This follows from Corollary~\ref{cor:nonrigid} and Proposition~\ref{prop:produce}.
\end{proof}

\section{The relative Ext complex and the diagonal}\label{sec:moduli}

In this section, $\cC$ is a connected $2$-Calabi--Yau category and $(M,\alpha,\cU)$ is a simple
family of dimension $2n$ in $\cC$. The goal is to prove that $\cC\simeq\Perf(M,\alpha^{-1})$ if
$n=1$ (Lemma~\ref{lem:surface}), and to relate the Hochschild numbers
$a=\dim\HH^1(\cC)$ and $b=\dim\HH^2(\cC)$ to the Hodge numbers of $M$ if $n\ge2$
(Propositions~\ref{prop:irregularity}, \ref{prop:abelian} and~\ref{prop:K3case}).

\subsection{Notation and the surface case}
\begin{notation}\label{not:family}
As in the proof of Proposition~\ref{prop:stablefamily}\textup{(b)}, the class $\alpha$ is torsion,
and we represent it by a $\mu_N$-gerbe $\cM\to M$; then $H^*(\cM,\QQ)=H^*(M,\QQ)$, and Chern classes of
twisted perfect complexes are taken in these groups. We put $s\coloneqq2n-2$ and
$\cD\coloneqq\Perf(M,\alpha^{-1})$. Let $\Phi\colon\cD\to\cC$ be the functor with kernel $\cU$, so that
$\Phi(k_x)\cong\cU_x$ for the twisted skyscraper sheaf $k_x$ at $x\in M(\CC)$, and let
$\Psi\coloneqq\Phi^L$ be its left adjoint. Let $\sigma_M\in H^0(M,\Omega^2_M)$ be the two-form with
$\sigma_M(v,w)=\tr_{\cU_x}(\KS_x(v)\circ\KS_x(w))$ for $v,w\in T_xM$. It is nowhere degenerate, so
$\omega_M\cong\cO_M$, the Serre functor of $\cD$ is $[2n]$, and $\Phi^R\cong\Psi[s]$. Let
$\cE\in\Perf(M\times M,\alpha\boxtimes\alpha^{-1})$ be the complex with fibers
$\cE_{(x,y)}=\RHom(\cU_y,\cU_x)[1]$, let $\tau$ be the involution of $M\times M$ exchanging the
factors, and let $\delta\colon M\to M\times M$ be the diagonal. Then $\tau^*\cE\cong\cE^\vee$ by Serre
duality, the functor $\Psi\Phi$ has the kernel $\cK\coloneqq\cE^\vee[1]$, and the cohomology
sheaves of $\mathbf L\delta^*\cK$ in degrees $-2,-1,0$ are $\cO_M$, $T_M$, $\cO_M$. By
Definition~\ref{def:family} and $\chi(\cU_x,\cU_y)=-s$, the complex $\cE$ has rank $s$, and its
restriction to $M\times M\smallsetminus\delta(M)$ is a vector bundle.
\end{notation}

\begin{lemma}\label{lem:surface}
If $n=1$, then $\Phi\colon\Perf(M,\alpha^{-1})\to\cC$ is an equivalence, $M$ is a projective K3
surface or an abelian surface, and $\HH^\bullet(\cC)\cong\HH^\bullet(\Perf(M))$ as graded algebras.
\end{lemma}
\begin{proof}
Let $x,y\in M(\CC)$. If $x\ne y$, then $\Ext^i(\cU_x,\cU_y)=0$ for all $i$ by
Definition~\ref{def:family}, Serre duality and $\chi(\cU_x,\cU_y)=0$. The map
$\Ext^i(k_x,k_x)\to\Ext^i(\cU_x,\cU_x)$ induced by $\Phi$ is an isomorphism for $i=0$, for $i=1$,
where it is $\KS_x$, and for $i=2$, since it is compatible with products and the Serre pairing on
$\Ext^1(\cU_x,\cU_x)$ is nondegenerate. Hence the unit $\id_\cD\to\Phi^R\Phi$ is an isomorphism on
all objects $k_x$, so $\Phi$ is fully faithful. Its essential image is an admissible subcategory
whose left and right orthogonals coincide by Serre duality, so $\Phi$ is an equivalence since
$\HH^0(\cC)=\CC$.

Let $g\colon Y\to M$ be a birational morphism from a smooth projective surface $Y$, let $H$ be an
ample effective divisor on $Y$ without exceptional components, and $D\coloneqq g_*H$. Then
$g^*D=H+E$ for an effective $g$-exceptional divisor $E$, so $D^2=H\cdot(H+E)>0$ and
$D\cdot C\ge H\cdot C'>0$ for every integral curve $C\subset M$ with strict transform $C'$. Hence
$D$ is ample by the Nakai--Moishezon criterion \cite[Theorem~3.11]{Kol90}, and $M$ is a smooth
projective surface with $\omega_M\cong\cO_M$, that is, a K3 surface or an abelian surface. Finally,
the class $\alpha^{-1}\boxtimes\alpha$ is trivial on every infinitesimal neighborhood of $\delta(M)$
in $M\times M$, compatibly with the inclusions. Hence the categories of coherent sheaves on
$M\times M$ supported on $\delta(M)$ with and without the twist $\alpha^{-1}\boxtimes\alpha$ are
equivalent, by an equivalence preserving $\delta_*\cO_M$, and
$\HH^\bullet(\Perf(M,\alpha^{-1}))=\Ext^\bullet(\delta_*\cO_M,\delta_*\cO_M)\cong\HH^\bullet(\Perf(M))$ as
graded algebras; compare \cite[Lemma~5.17]{HP24}.
\end{proof}

For smooth projective varieties, the criterion for full faithfulness used in this proof is
\cite[Theorem~1.1]{Bri99}.

\subsection{Hodge theory of the moduli space}
\begin{lemma}\label{lem:hodge}
Put $H^{p,q}(M)\coloneqq H^q(M,\Omega^p_M)$ and $h^{p,q}\coloneqq\dim H^{p,q}(M)$.
\begin{enumerate}
\item $H^k(M,\CC)=\bigoplus_{p+q=k}H^{p,q}(M)$, $\overline{H^{p,q}(M)}=H^{q,p}(M)$, and the form
$\sigma_M$ is closed.
\item For $0\le k\le n$, the product with $\sigma_M^k$ induces isomorphisms
$H^{n-k,q}(M)\cong H^{n+k,q}(M)$, and the product with $\bar\sigma_M^k$ induces isomorphisms
$H^{p,n-k}(M)\cong H^{p,n+k}(M)$. Moreover, $\bar\sigma_M^j\ne0$ in $H^{0,2j}(M)$ for $0\le j\le n$.
\item If $f\colon Y\to M$ is a proper, generically finite, surjective morphism from a smooth
projective variety $Y$, then $f^*\colon H^*(M,\CC)\to H^*(Y,\CC)$ is injective and preserves the
Hodge decompositions.
\item $H^2(M,\QQ)\cap H^{1,1}(M)\ne0$ and $b_2(M)\ge3$.
\end{enumerate}
\end{lemma}
\begin{proof}
The analytification of $M$ is a compact complex manifold which is bimeromorphic to a projective
manifold, so \textup{(a)} holds by \cite[Section~5]{DGMS75}. \textup{(c)} follows from
$f_*f^*=\deg(f)\id$. In \textup{(b)}, $\sigma_M^k\colon\Omega_M^{n-k}\to\Omega_M^{n+k}$ is an
isomorphism of vector bundles, the second statement follows by complex conjugation, and
$\sigma_M^n$ is a nowhere vanishing section of $\omega_M$. For
\textup{(d)}, let $f$ be as in \textup{(c)} with $f$ birational, which exists by Chow's lemma and
resolution of singularities, and let $D\subset M$ be a nonzero effective divisor. Then $f^*[D]$ is the class of a nonzero effective divisor on $Y$, so
$0\ne[D]\in H^2(M,\QQ)\cap H^{1,1}(M)$, and $\sigma_M,\bar\sigma_M,[D]$ are linearly independent.
\end{proof}

\subsection{Chern classes of the relative Ext complex}
\begin{lemma}\label{lem:mark}
Assume $n\ge2$. Let $\ell\in H^2(M\times M,\QQ)$ with $\delta^*\ell=0$, and let
$c_j^\ell\in H^{2j}(M\times M,\QQ)$ be the classes with
$\sum_jc_j^\ell=\exp\bigl(\sum_{k\ge1}(-1)^{k-1}(k-1)!\,(\ch(\cE)e^\ell)_k\bigr)$, so that
$c_j^0=c_j(\cE)$. Then
\begin{equation}\label{eq:mark}
c_{2n}^\ell=[\delta(M)],\qquad c_{2n-1}^\ell=0,\qquad c_j^\ell=0\ \text{ for }j>2n .
\end{equation}
\end{lemma}
\begin{proof}
Let $(x,x)\in\delta(M)$. In a neighborhood of $(x,x)$, after trivializing the gerbes, $\cE$ is
isomorphic to a complex $\cO\xrightarrow{g}\cO^{2n}\xrightarrow{g'}\cO$ in degrees $-1,0,1$ with
$g(x,x)=0=g'(x,x)$. Since $\Hom(\cU_y,\cU_y)\ne0$ and $\Ext^2(\cU_y,\cU_y)\ne0$, $g$ and $g'$ vanish
on $\delta(M)$. The derivative of $g$ at $(x,x)$ in the direction $(v,w)\in T_xM\oplus T_xM$ is the
obstruction to extending $\id_{\cU_x}$, which is $\pm(\KS_x(v)-\KS_x(w))$. Hence the entries of $g$
generate the ideal of $\delta(M)$ near $(x,x)$, and so do the entries of $g'$ by Serre duality.

Let $\beta\colon B\to M\times M$ be the blow-up of $\delta(M)$ with exceptional divisor
$j\colon D\to B$, and $\varrho\colon D\to M$ the projection. By the first paragraph,
$\beta^*g=g_1t$ and $\beta^*g'=tg_1'$ for a local equation $t$ of $D$, where $g_1$ is injective on
fibers and $g_1'$ is surjective. Hence there is a vector bundle $\cW$ of rank $s$ on $B$, twisted by
the pullback of $\alpha\boxtimes\alpha^{-1}$, with
$[\beta^*\cE]=[\cW]+[j_*N_1(D)]-[j_*N_2]$ in the Grothendieck group, where $N_1$ and $N_2$ are the
line bundles on $D$ given by $\varrho^*\cHom(\cU,\cU)$ and $\varrho^*\cE xt^2(\cU,\cU)$, which
are trivial. Since $[j_*\cO_D(D)]-[j_*\cO_D]=[\cO(D)]+[\cO(-D)]-2[\cO]$ and
$D\cdot\beta^*\ell=0$, we get
\[
\beta^*\Bigl(\sum_jc_j^\ell\Bigr)=(1-D^2)\,c(\cW\otimes e^{\beta^*\ell}),
\]
where the last factor has degree at most $s$. This gives $c_j^\ell=0$ for $j>2n$. Since
$\cE|_{M\times M\smallsetminus\delta(M)}$ is a vector bundle of rank $s$, the class $c_{2n-1}^\ell$ lies
in the image of $H^{-2}(M)$ under the Gysin map of $\delta$, so $c_{2n-1}^\ell=0$. Finally, on a
fiber $\PP^{2n-1}$ of $\varrho$ with hyperplane class $\xi=-D|_{\PP^{2n-1}}$ we have
$c(\cW)(1-\xi^2)=1$, so $c_s(\cW)|_{\PP^{2n-1}}=\xi^s$ and
$c_{2n}^\ell=\beta_*(-D^2c_s(\cW\otimes e^{\beta^*\ell}))=\bigl(\int_{\PP^{2n-1}}\xi^{2n-1}\bigr)[\delta(M)]=[\delta(M)]$.
\end{proof}

For moduli spaces of sheaves on K3 and abelian surfaces, the class of the diagonal is computed
by the same blow-up argument in \cite[Theorem~1 and Lemma~4]{Mar02}.

\subsection{The splitting cover}
\begin{notation}\label{not:cover}
By \cite[Lemma~2.4]{HP24}, applied to a smooth projective modification of $M$, there is a proper,
generically finite, surjective morphism $f\colon Y\to M$ from a smooth projective variety $Y$ with
$f^*\alpha=0$. We fix an invertible $f^*\alpha^{-1}$-twisted sheaf $\cL$ on $Y$
\cite[Lemma~2.7]{HP24} and put $J\colon\Perf(Y)\to\cD$, $J(G)\coloneqq f_*(G\otimes\cL)$, and
$\Phi_Y\coloneqq\Phi\circ J\colon\Perf(Y)\to\cC$. The functor $\Phi_Y$ has the kernel
$\cV\coloneqq(\id\times f)^*\cU\otimes\cL\in\cC\otimes\Perf(Y)$, and $\Phi_Y^L\Phi_Y$ has the kernel
$\cK_Y\coloneqq(f\times f)^*\cK\otimes(\cL^{-1}\boxtimes\cL)\in\Perf(Y\times Y)$. For
$j\in\ZZ$, we denote by $t^{[j]}$ the component of a class
$t\in H^*(M,\CC)\otimes H^*(M,\CC)$ in $\bigoplus_{p-q=j}H^{p,q}(M)\otimes H^*(M,\CC)$, and by
$\rk(t)$ the rank of $t$ as a tensor.
\end{notation}

\begin{lemma}\label{lem:rank}
\begin{enumerate}
\item $\rk(\ch(\cE)^{[j]})\le h_j(\cC)$ for all $j\in\ZZ$; in particular, $\ch(\cE)^{[j]}=0$ for $|j|>2$.
\item If $\rk(\ch(\cE)^{[j]})=h_j(\cC)$, then the map $(\Phi_Y)_*$ from $\HH_{-j}(\Perf(Y))$ to
$\HH_{-j}(\cC)$ is surjective, and the map $(\Phi_Y^L)_*$ from $\HH_{-j}(\cC)$ to
$\HH_{-j}(\Perf(Y))$ is injective.
\end{enumerate}
\end{lemma}
\begin{proof}
By \cite[Theorem~1.2]{MS09}, the map $(\Phi_Y^L)_*(\Phi_Y)_*$ on
$\HH_*(\Perf(Y))=\bigoplus_{p,q}H^{p,q}(Y)$ is given by the correspondence
$\ch(\cK_Y)\sqrt{\td(Y\times Y)}$, and it factors through $\HH_*(\cC)$ in each degree. We have
$\ch(\cK_Y)=-(f\times f)^*\ch(\cE^\vee)\cdot(\ch(\cL)^{-1}\boxtimes\ch(\cL))$. Since
$(f\times f)^*$ is injective and preserves the Hodge decompositions by
Lemma~\ref{lem:hodge}\textup{(c)}, and since the classes $\ch(\cL)$, $\sqrt{\td(Y)}$ are invertible
of type $\bigoplus_pH^{p,p}(Y)$, the rank of the restriction of $(\Phi_Y^L)_*(\Phi_Y)_*$ to
$\HH_{-j}(\Perf(Y))$ is $\rk(\ch(\cE)^{[j]})$. This implies \textup{(a)} and \textup{(b)}, since
$h_j(\cC)=h_{-j}(\cC)$ and $h_j(\cC)=0$ for $|j|>2$ by Corollary~\ref{cor:tails}.
\end{proof}

\subsection{The components of holomorphic type}
\begin{lemma}\label{lem:formcomponent}
Let $Y'$ be a smooth projective variety, $\cV'\in\cC\otimes\Perf(Y')$, and let
$\Phi'\colon\Perf(Y')\to\cC$ be the functor with kernel $\cV'$. Let
$\sigma'\in H^0(Y',\Omega^2_{Y'})$ be the two-form with
$\sigma'(v,w)=\tr_{\cV'_y}(\KS_y(v)\circ\KS_y(w))$ for $v,w\in T_yY'$, and let
$\cK'\in\Perf(Y'\times Y')$ be the kernel of $\Phi'^L\Phi'$. Then the component of $\ch(\cK')$ in
$H^{0,2}(Y')\otimes H^{2,0}(Y')$ lies in $H^{0,2}(Y')\otimes\CC\sigma'$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ks}\textup{(b)}, applied to the affine open subsets of $Y'$, and
\eqref{eq:serretrace}, the component of $\ch(\cV')$ in $\HH_{-2}(\cC)\otimes H^0(Y',\Omega^2_{Y'})$ is
$\pm\varepsilon_\eta^{-1}(1)\otimes\sigma'$. Since $\Phi'_*$ is given by the class $\ch(\cV')$ and the
pairing of $\HH_*(\Perf(Y'))$, and since $h_{-2}(\cC)=1$, the restriction of
$\Phi'^L_*\Phi'_*$ to $\HH_{-2}(\Perf(Y'))$ has the form $\beta\mapsto\pair{\psi'}{\beta}\zeta'$ with
$\zeta'\in\HH_{-2}(\Perf(Y'))$ and a class $\psi'\in\HH_2(\Perf(Y'))$ whose component in
$H^{2,0}(Y')$ is $\pm\sigma'$. By \cite[Theorem~1.2]{MS09}, this map is given by the
correspondence $\ch(\cK')\sqrt{\td(Y'\times Y')}$, and the components in
$H^{0,2}(Y')\otimes H^{2,0}(Y')$ of this class and of $\ch(\cK')$ coincide.
\end{proof}

\begin{lemma}\label{lem:twoform}
Assume $n\ge2$. For $k\ge1$, let $\varpi_k\in H^{k,0}(M)\otimes H^{0,k}(M)$ be the component of
$\ch_k(\cE)$.
\begin{enumerate}
\item $\varpi_k=0$ for $k\ge3$, and the image of $\sum_jc_j(\cE)$ under the ring homomorphism
$H^*(M,\CC)^{\otimes2}\to\bigoplus_{p,q}H^{p,0}(M)\otimes H^{0,q}(M)$ is $\exp(\varpi_1-\varpi_2)$.
\item $\varpi_2=c\,\sigma_M\otimes\bar\sigma_M$ for some $c\in\CC^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} The class $\varpi_k$ is a component of $\ch(\cE)^{[k]}$, which vanishes for $k\ge3$
by Lemma~\ref{lem:rank}, and $\sum_jc_j(\cE)=\exp(\sum_{k\ge1}(-1)^{k-1}(k-1)!\ch_k(\cE))$.

\textup{(b)} We apply Lemma~\ref{lem:formcomponent} to $\cV$ on $Y$; the corresponding two-form is
$f^*\sigma_M$, because $\KS_y=\KS_{f(y)}\circ df_y$ for $y\in Y(\CC)$. Since
$\ch(\cK_Y)=-(f\times f)^*\tau^*\ch(\cE)\cdot(\ch(\cL)^{-1}\boxtimes\ch(\cL))$, the component of
$\ch(\cK_Y)$ in $H^{0,2}(Y)\otimes H^{2,0}(Y)$ is $-(f\times f)^*\tau^*\varpi_2$. By
Lemma~\ref{lem:hodge}\textup{(c)}, we get
$\varpi_2\in\CC\sigma_M\otimes H^{0,2}(M)$. Since $\ch_2(\cE)$ is real and $\tau^*\ch_2(\cE)=\ch_2(\cE)$,
we have $\tau^*\varpi_2=\overline{\varpi_2}$, so $\varpi_2=c\,\sigma_M\otimes\bar\sigma_M$ for some
$c\in\CC$. If $c=0$, then \textup{(a)} and \eqref{eq:mark} give $\varpi_1^{2n-1}=0$, and the
component of $[\delta(M)]$ in $H^{2n,0}(M)\otimes H^{0,2n}(M)$ vanishes. This component is a
nonzero multiple of $\sigma_M^n\otimes\bar\sigma_M^n$ by Lemma~\ref{lem:hodge}\textup{(b)}, a
contradiction.
\end{proof}

\begin{lemma}\label{lem:scalar}
Assume $n\ge2$, and let $\eta$ be a generator of $\HH_2(\cC)$. There is $\kappa_0\in\CC^*$ such that
$(\Phi_Y)_*(f^*(\sigma_M^n\xi))=\kappa_0\bigl(\int_M\sigma_M^n\bar\sigma_M\xi\bigr)\eta$ for all
$\xi\in H^s(M,\cO_M)$, where $f^*(\sigma_M^n\xi)\in H^s(Y,\Omega_Y^{2n})\subset\HH_2(\Perf(Y))$.
\end{lemma}
\begin{proof}
By \cite[Theorem~1.2]{MS09} and $h_2(\cC)=1$, the restriction of $(\Phi_Y^L)_*(\Phi_Y)_*$ to
$\HH_2(\Perf(Y))$ is $\beta\mapsto(\int_Y\beta\psi)\zeta$, where $\zeta\otimes\psi$ is the component of
$\ch(\cK_Y)\sqrt{\td(Y\times Y)}$ in $\HH_2(\Perf(Y))\otimes\HH_{-2}(\Perf(Y))$. As in the proof of
Lemma~\ref{lem:twoform}\textup{(b)}, the component of $\zeta\otimes\psi$ in
$H^{2,0}(Y)\otimes H^{0,2}(Y)$ is $-(f\times f)^*\varpi_2=-c\,f^*\sigma_M\otimes f^*\bar\sigma_M$. Hence
$\zeta\ne0$, and we may assume that the component of $\psi$ in $H^{0,2}(Y)$ is $f^*\bar\sigma_M$.
For $\beta=f^*(\sigma_M^n\xi)$, only this
component of $\psi$ contributes, so
$(\Phi_Y^L)_*(\Phi_Y)_*(\beta)=\deg(f)(\int_M\sigma_M^n\bar\sigma_M\xi)\zeta$. This is nonzero for
$\xi=\bar\sigma_M^{n-1}$, so $(\Phi_Y^L)_*(\eta)\ne0$, and the claim follows.
\end{proof}

\subsection{The splitting of the unit}
For $\xi\in H^j(M,\cO_M)$, let $z_\xi\in\HH^j(\cD)$ be the class of the multiplication by $\xi$, and
put $m_\xi\coloneqq\Phi z_\xi\Psi\colon\Phi\Psi\to\Phi\Psi[j]$. Let $i\colon\id_\cC\to\Phi\Psi$ be the
unit of the adjunction $\Psi\dashv\Phi$, and let $p\colon\Phi\Psi\to\id_\cC[-s]$ be the shift of the
counit of the adjunction $\Phi\dashv\Psi[s]$. For $0\le j\le s$, let $r_j$ be the rank of the
map $H^j(M,\cO_M)\to H^{j+2}(M,\cO_M)$, $\xi\mapsto\bar\sigma_M\xi$.

\begin{lemma}\label{lem:split}
Assume $n\ge2$.
\begin{enumerate}
\item There is $\kappa_1\in\CC^*$ such that
$p[s]\circ m_\xi\circ i=\kappa_1\bigl(\int_M\sigma_M^n\bar\sigma_M\xi\bigr)\id_{\id_\cC}$ for all
$\xi\in H^s(M,\cO_M)$.
\item There is a split monomorphism $\bigoplus_{j=0}^s\id_\cC[-j]^{\oplus r_j}\to\Phi\Psi$ in
$\Perf(\cC^\env)$ whose component for $j=0$ is $i$.
\item For all $l\in\ZZ$ we have
$\sum_{j=0}^sr_jh_{j-l}(\cC)\le\dim H^l(M,\mathbf L\delta^*\cK)\le h^{0,l+2}+h^{1,l+1}+h^{0,l}$.
\item $r_0=1$, $r_1=h^{1,0}$, and $r_{2j}\ge1$ for $0\le j\le n-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} By \cite[Lemma~3.7]{Per22}, $\HH_j(\cD)\cong\Ext^{-j}(\id_\cD,S_\cD)$ and
$\HH_j(\cC)\cong\Ext^{-j}(\id_\cC,S_\cC)$, and in these terms the map $\Phi_*$ sends a class
$\gamma\colon\id_\cD\to\id_\cD[2n-j]$ to the composition
$\id_\cC\xrightarrow{i}\Phi\Psi\xrightarrow{\Phi\gamma\Psi}\Phi\Psi[2n-j]\xrightarrow{p[2n-j]}\id_\cC[2-j]$
\cite[Section~4.3]{CW10}. Let $\omega_\cD\in\HH_{2n}(\cD)$ correspond to
$\id_{\id_\cD}$; it spans $\HH_{2n}(\cD)\cong\HH^0(\cD)=\CC$. Since $J$ is $\Perf(M)$-linear, we have
$J_*(f^*(\sigma_M^n\xi))=z_\xi\cap J_*(f^*\sigma_M^n)$, and
$J_*(f^*\sigma_M^n)\in\CC^*\omega_\cD$ by Lemma~\ref{lem:scalar}. Hence
$p[s]\circ m_\xi\circ i$ is a nonzero multiple of the coefficient of $\eta$ in
$(\Phi_Y)_*(f^*(\sigma_M^n\xi))$, and \textup{(a)} follows from Lemma~\ref{lem:scalar}.

\textup{(b)} Put $\lambda(\xi)\coloneqq\kappa_1\int_M\sigma_M^n\bar\sigma_M\xi$. By Serre duality, the
pairing $H^j(M,\cO_M)\times H^{s-j}(M,\cO_M)\to\CC$, $(\xi,\zeta)\mapsto\lambda(\zeta\xi)$, has rank
$r_j$. Choose $\xi_{j,1},\dots,\xi_{j,r_j}\in H^j(M,\cO_M)$ and
$\zeta_{j,1},\dots,\zeta_{j,r_j}\in H^{s-j}(M,\cO_M)$ with
$\lambda(\zeta_{j,c}\xi_{j,d})=\delta_{cd}$, and consider the morphisms
$(m_{\xi_{j,d}}\circ i)[-j]\colon\id_\cC[-j]\to\Phi\Psi$ and
$p[s-j]\circ m_{\zeta_{j,c}}\colon\Phi\Psi\to\id_\cC[-j]$. The composition of the first morphism for
$(j,d)$ with the second for $(k,c)$ lies in $\HH^{j-k}(\cC)$; it is $\delta_{cd}$ if $j=k$ by
\textup{(a)}, and it vanishes if $j<k$ by Corollary~\ref{cor:tails}. Hence the resulting
endomorphism of $\bigoplus_j\id_\cC[-j]^{\oplus r_j}$ is invertible.

\textup{(c)} Let $\Tr\colon\Perf(\cC^\env)\to\Perf(\CC)$ be the functor
$\cF\mapsto\cC\otimes_{\cC^\env}\cF$, so that $H^l(\Tr(\id_\cC))=\HH_{-l}(\cC)$. We have
$\Tr(\Phi\Psi)\cong\RGamma(M,\mathbf L\delta^*\cK)$ by the cyclic invariance of the trace and
\cite[Example~4.31]{HP24}. By \textup{(b)} and Notation~\ref{not:family}, we get
$\sum_jr_jh_{j-l}(\cC)\le\dim H^l(M,\mathbf L\delta^*\cK)\le h^{l+2}(\cO_M)+h^{l+1}(T_M)+h^l(\cO_M)$,
and $T_M\cong\Omega^1_M$.

\textup{(d)} We have $r_0=1$ and $r_{2j}\ge1$ since $\bar\sigma_M^{j+1}\ne0$ for $j+1\le n$. The map
$H^{1,0}(M)\to H^{3,0}(M)$, $\beta\mapsto\sigma_M\beta$, is injective, since
$\sigma_M\colon\Omega^1_M\to\Omega^3_M$ is injective for $n\ge2$; hence $r_1=h^{1,0}$ by complex
conjugation.
\end{proof}

For the Hilbert scheme of $n$ points on a projective K3 surface and its universal ideal sheaf,
a decomposition of this form, with $r_{2j}=1$ and $r_{2j+1}=0$, is \cite[Theorem~2]{Add16}.

\begin{proposition}\label{prop:irregularity}
Assume $n\ge2$, and put $h\coloneqq h^{1,0}(M)$. Then:
\begin{enumerate}
\item $a=h$, and $h$ is even.
\item $\rk(\ch(\cE)^{[j]})=h_j(\cC)$ for $j\in\{\pm1,\pm2\}$. In particular, $(\Phi_Y)_*$ is
surjective onto $\HH_j(\cC)$ and $(\Phi_Y^L)_*$ is injective on $\HH_j(\cC)$ for $j\in\{\pm1,\pm2\}$.
\item $\rk(\varpi_1)=h$.
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{eq:mark}, $[\delta(M)]$ is a polynomial in the classes $\ch_k(\cE)$. Its component in
$H^1(M,\CC)\otimes H^{4n-1}(M,\CC)$ has rank $2h$, and it is a sum of products in which exactly one
factor has a component in $H^1(M,\CC)\otimes H^*(M,\CC)$ and the others lie in
$H^0(M,\CC)\otimes H^*(M,\CC)$. Hence the projections
$\Theta^{[1]}\to H^{1,0}(M)$ and $\Theta^{[-1]}\to H^{0,1}(M)$ are surjective, where
$\Theta^{[j]}\subset\bigoplus_{p-q=j}H^{p,q}(M)$ is the space of the contractions of
$\ch(\cE)^{[j]}$ with linear forms on the second factor. By Lemma~\ref{lem:rank}, $h\le a$. By
Lemma~\ref{lem:split}\textup{(c)} for $l=-1$ and Lemma~\ref{lem:split}\textup{(d)}, $a+h\le2h$.
Hence $a=h$ and $\dim\Theta^{[\pm1]}=a$, and $\rk(\ch(\cE)^{[\pm2]})=1$ by
Lemma~\ref{lem:twoform}\textup{(b)}. This proves \textup{(b)} by Lemma~\ref{lem:rank}. The same
argument for the component of $[\delta(M)]$ in $H^{4n-1}(M,\CC)\otimes H^1(M,\CC)$ shows that the
contractions of $\ch(\cE)^{[1]}$ with linear forms on the first factor span a space of dimension
$h$ whose projection to $H^{0,1}(M)$ is bijective. Since the projection
$\Theta^{[1]}\to H^{1,0}(M)$ is bijective as well, the component $\varpi_1$ of $\ch(\cE)^{[1]}$ in
$H^{1,0}(M)\otimes H^{0,1}(M)$ has rank $h$, which is \textup{(c)}. Finally, the map
$H^{1,0}(M)\to H^{2n-1,2n}(M)$, $\beta\mapsto\beta\sigma_M^{n-1}\bar\sigma_M^n$, is an isomorphism by
Lemma~\ref{lem:hodge}\textup{(b)}, so the alternating form
$(\beta,\beta')\mapsto\int_M\beta\beta'\sigma_M^{n-1}\bar\sigma_M^n$ on $H^{1,0}(M)$ is nondegenerate by
Serre duality, and $h$ is even.
\end{proof}

\subsection{The case of positive irregularity}
\begin{lemma}\label{lem:autab}
Assume $n\ge2$. The stack of autoequivalences of $\cC$ is a $\GG_m$-gerbe over a group
algebraic space, locally of finite type over $\CC$, whose identity component $G$ is an abelian
variety of dimension $a$ with $T_eG\cong\HH^1(\cC)$.
\end{lemma}
\begin{proof}
We have $\HH^i(\cC)=0$ for $i<0$ by Corollary~\ref{cor:tails} and $\HH^0(\cC)=\CC$. By
\cite[Proposition~8.2, Corollary~8.5 and Lemma~8.10]{HP24}, the first statement holds, and $G$ is a
smooth connected algebraic group of dimension $a$ with $T_eG\cong\HH^1(\cC)=\Ext^1_{\cC^\env}(\cC,\cC)$,
the isomorphism being the Kodaira--Spencer map of the universal kernel. Assume that $G$ is not an
abelian variety. By Chevalley's theorem \cite[Theorem~1.1]{Con02}, $G$ contains a closed subgroup
$H$ isomorphic to $\GG_a$ or $\GG_m$. Since $\Br(H)=0$, there is $\cN_H\in\cC^\env\otimes\Perf(H)$ whose
fiber at $t\in H(\CC)$ is the kernel of an autoequivalence in the class $t$; then
$\cN_{H,e}\cong\cC$ and $v\coloneqq\KS_e(\partial)\ne0$ for $0\ne\partial\in T_eH$. Let
$F\colon\Perf(\cC^\env)\to\Perf(Y\times Y)$ be the functor sending a kernel $\cN$ to the kernel
of $\Phi_Y^L\circ\cN\circ\Phi_Y$, and put $\cQ\coloneqq(F\otimes\id)(\cN_H)\in\Perf(Y\times Y\times H)$. Since
$Y\times Y\times\PP^1$ is regular, the class $[\cQ]$ is the restriction of a class in
$K_0(Y\times Y\times\PP^1)$, and $\HH_1(\Perf(\PP^1))=H^0(\PP^1,\Omega^1_{\PP^1})=0$. Hence the
component of $\ch(\cQ)$ in $\HH_{-1}(\Perf(Y\times Y))\otimes\Omega^1(H)$ vanishes. By
Lemma~\ref{lem:ks}\textup{(a)}, the value of this component at $(e,\partial)$ is
$\pm\Tr_{\cQ_e}(F(v))$, which corresponds to the operator $(\Phi_Y^L)_*\circ(v\cap-)\circ(\Phi_Y)_*$
on $\HH_*(\Perf(Y))$, by the compatibility of $\Tr$ with $F$ and the proof of
Lemma~\ref{lem:diag}. By Proposition~\ref{prop:irregularity}\textup{(b)}, $(\Phi_Y)_*$ maps
$\HH_2(\Perf(Y))$ onto $\HH_2(\cC)=\CC\eta$ and $(\Phi_Y^L)_*$ is injective on $\HH_1(\cC)$, and
$v\cap\eta\ne0$. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:clifford}
Assume $n\ge2$ and $a>0$, let $G$ be as in Lemma~\ref{lem:autab}, and put
$W\coloneqq H^1(G,\cO_G)^\vee$. For $v\in\HH^1(\cC)$, put $m_v\coloneqq v\cap(-)$. There are a
nondegenerate bilinear pairing $q\colon\HH^1(\cC)\times W\to\CC$ and operators
$D_w\colon\HH_i(\cC)\to\HH_{i+1}(\cC)$, depending linearly on $w\in W$, such that for all
$v,v'\in\HH^1(\cC)$ and $w,w'\in W$
\begin{equation}\label{eq:clifford}
m_vm_{v'}+m_{v'}m_v=0,\qquad D_wD_{w'}+D_{w'}D_w=0,\qquad m_vD_w+D_wm_v=q(v,w)\id .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1.} Let $\mu,\pr_1,\pr_2\colon G\times G\to G$ be the addition and the projections,
and let $\tau_G$ be the involution of $G\times G$ exchanging the factors. The class in
$H^2(G,\GG_m)$ of the gerbe of Lemma~\ref{lem:autab} is torsion, of order $N$ say, and it lifts to
$H^2(G,\mu_N)$, on which the multiplication $[N]\colon G\to G$ induces $N^2=0$. Hence there is
$\cN\in\cC^\env\otimes\Perf(G)$ whose fiber at $t\in G(\CC)$ is the kernel of an autoequivalence in
the class $[N](t)$, and $\cN_0\cong\cC$. The objects $\pr_1^*\cN\circ\pr_2^*\cN$ and $\mu^*\cN$ of
$\cC^\env\otimes\Perf(G\times G)$ define the same morphism $G\times G\to G$, so there is a line
bundle $\cL_G$ on $G\times G$, trivial on $G\times\{0\}$ and on $\{0\}\times G$, with
\begin{equation}\label{eq:mult}
\pr_1^*\cN\circ\pr_2^*\cN\cong\mu^*\cN\otimes\cL_G,\qquad
\pr_2^*\cN\circ\pr_1^*\cN\cong\mu^*\cN\otimes\tau_G^*\cL_G .
\end{equation}

\emph{Step 2.} Let $\cB$ be the graded algebra of endomorphisms of $\HH_*(\cC)$. As in the proof of
Lemma~\ref{lem:diag}, $\HH_*(\cC^\env)\cong\cB$ compatibly with compositions, and
$\ch(\cC)=\id$. For an abelian variety $T$, we have $\td(T)=1$ and $\HH_*(\Perf(T))=H^*(T,\CC)$ with
$H^{p,q}(T)$ in degree $p-q$, compatibly with homomorphisms and exterior products, and the class
of a line bundle $\cL$ is $\exp(c_1(\cL))$. Hence $\ch$ defines a map from the objects of
$\cC^\env\otimes\Perf(T)$ to the graded tensor product algebra $\cB\otimes H^*(T,\CC)$ which is
compatible with pullbacks, sends compositions over $T$ to products, and sends
$\cN'\otimes\cL$ to $\ch(\cN')(1\otimes\exp(c_1(\cL)))$. Put $\mathbb T\coloneqq\ch(\cN)$. Its
component in $\cB\otimes H^0(G,\CC)$ is $\ch(\cN_0)=\id$. For $z\in H_1(G,\CC)$, let $T_z\in\cB$ be
the contraction with $z$ of the component of $\mathbb T$ in $\cB\otimes H^1(G,\CC)$. By
\eqref{eq:mult},
$(\pr_1^*\mathbb T)(\pr_2^*\mathbb T)=(\pr_2^*\mathbb T)(\pr_1^*\mathbb T)(1\otimes\exp(c))$ with
$c\coloneqq c_1(\cL_G)-c_1(\tau_G^*\cL_G)\in H^1(G,\CC)\otimes H^1(G,\CC)$. Since the operators $T_z$
and the classes in $H^1(G,\CC)$ are odd, the components in $\cB\otimes H^1(G,\CC)\otimes H^1(G,\CC)$
of this identity give
\[
T_zT_{z'}+T_{z'}T_z=-\pair{c}{z\otimes z'}\id\quad\text{for all }z,z'\in H_1(G,\CC).
\]
The class $c$ lies in $H^{1,0}(G)\otimes H^{0,1}(G)\oplus H^{0,1}(G)\otimes H^{1,0}(G)$, so
$\pair{c}{z\otimes z'}=0$ if $z,z'\in H^{1,0}(G)^\vee$ or $z,z'\in W=H^{0,1}(G)^\vee$.

\emph{Step 3.} The forms in $H^{1,0}(G)$ are invariant under translations, so evaluation at $0$
gives $H^{1,0}(G)^\vee\cong T_0G$. By Lemma~\ref{lem:ks}\textup{(a)} and the proof of
Lemma~\ref{lem:diag}, for $z\in T_0G$ we have $T_z=\pm m_{v}$ with
$v=\KS_0(z)\in\HH^1(\cC)$, and $\KS_0\colon T_0G\to\HH^1(\cC)$ is $N$ times the isomorphism of
Lemma~\ref{lem:autab}. For $w\in W$, put $D_w\coloneqq T_w$; it has degree $1$, since
$H^{0,1}(G)$ has degree $-1$. By Step~2, we get \eqref{eq:clifford} for a bilinear pairing $q$.

\emph{Step 4.} Let $F$ be as in the proof of Lemma~\ref{lem:autab} and
$\cQ\coloneqq(F\otimes\id)(\cN)\in\Perf(Y\times Y\times G)$. Then $\ch(\cQ)$ is the image of
$\mathbb T$ under $X\mapsto(\Phi_Y^L)_*X(\Phi_Y)_*$. By \cite[Theorem~1.2]{MS09}, applied to the
functor $\Perf(Y)\to\Perf(Y\times G)$ with kernel $\cQ$, the class $\ch(\cQ)$ corresponds to the
correspondence $\ch(\cQ)\sqrt{\td(Y\times Y)}\in H^*(Y\times Y\times G,\QQ)$ of topological
classes. Since this class is real, the operators $(\Phi_Y^L)_*T_{\bar z}(\Phi_Y)_*$ and
$(\Phi_Y^L)_*T_z(\Phi_Y)_*$ on $H^*(Y,\CC)$ are complex conjugate for $z\in H_1(G,\CC)$. By
Proposition~\ref{prop:irregularity}\textup{(b)} and $m_v\eta=v\cap\eta\ne0$, we have
$(\Phi_Y^L)_*m_v(\Phi_Y)_*\ne0$ on $\HH_2(\Perf(Y))$ for $0\ne v\in\HH^1(\cC)$. Hence
$(\Phi_Y^L)_*D_w(\Phi_Y)_*\ne0$ on $\HH_{-2}(\Perf(Y))$ for $0\ne w\in W$, so that
$D_w\eta'\ne0$ for a generator $\eta'$ of $\HH_{-2}(\cC)$. Since $\dim W=a=h_{-1}(\cC)$, the map
$W\to\HH_{-1}(\cC)$, $w\mapsto D_w\eta'$, is an isomorphism. By \eqref{eq:clifford} and
$m_v\eta'\in\HH_{-3}(\cC)=0$, we have $m_vD_w\eta'=q(v,w)\eta'$. The pairing
$\HH^1(\cC)\times\HH_{-1}(\cC)\to\HH_{-2}(\cC)$, $(v,\theta)\mapsto m_v\theta$, corresponds to the
product $\HH^1(\cC)\times\HH^3(\cC)\to\HH^4(\cC)$, which is perfect by Serre duality in
$\Perf(\cC^\env)$. Hence $q$ is nondegenerate.
\end{proof}

\begin{proposition}\label{prop:abelian}
Assume $n\ge2$ and $a>0$. Then $(a,b)=(4,6)$, and the product induces an isomorphism of graded
algebras $\bigwedge^\bullet\HH^1(\cC)\cong\HH^\bullet(\cC)$.
\end{proposition}
\begin{proof}
Let $v_1,\dots,v_a$ be a basis of $\HH^1(\cC)$ and $w_1,\dots,w_a$ the basis of $W$ with
$q(v_i,w_j)=\delta_{ij}$, and let $m_i$, $D_j$ be the operators on
$A\coloneqq\HH^\bullet(\cC)$ corresponding to $m_{v_i}$, $D_{w_j}$ under the isomorphism
$A^k\cong\HH_{2-k}(\cC)$, $\gamma\mapsto\gamma\cap\eta$. Then $m_i$ is the multiplication by $v_i$,
$D_j$ has degree $-1$, and $m_iD_j+D_jm_i=\delta_{ij}$, $m_im_j+m_jm_i=0$, $D_iD_j+D_jD_i=0$ by
\eqref{eq:clifford}. Since $m_1D_1$ and $D_1m_1$ are complementary idempotents, we have
$A=\ker D_1\oplus m_1\ker D_1$ and $m_1$ is injective on $\ker D_1$; the operators $m_i,D_i$ with
$i\ge2$ preserve $\ker D_1$. By induction, the map
$\bigwedge^\bullet\HH^1(\cC)\otimes A_0\to A$, $\omega\otimes x\mapsto\omega x$, is an isomorphism for
$A_0\coloneqq\bigcap_j\ker D_j$. Since $A_0$ is a graded
subspace with $A_0^0=A^0$, we get $1+at+bt^2+at^3+t^4=(1+t)^a\sum_{k\ge0}\dim(A_0^k)t^k$. Hence
$a\le4$, and if $a=4$, then $A_0=A^0$, $b=6$ and $\bigwedge^\bullet\HH^1(\cC)\cong A$.

By Proposition~\ref{prop:irregularity}\textup{(a)}, it remains to exclude $a=2$. In this case,
$\varpi_1=\beta_1\otimes\gamma_1+\beta_2\otimes\gamma_2$ with $\beta_i\in H^{1,0}(M)$ and
$\gamma_i\in H^{0,1}(M)$ by Proposition~\ref{prop:irregularity}\textup{(c)}, so
$\varpi_1^3=0$ because $(\beta_i\otimes\gamma_i)^2=0$. By Lemma~\ref{lem:twoform}\textup{(a)} and
\eqref{eq:mark}, the component of degree $2n-1$ of $\exp(\varpi_1-\varpi_2)$ vanishes, that is,
$\varpi_1\varpi_2^{n-1}=0$. By Lemma~\ref{lem:twoform}\textup{(b)}, this means
$\sum_i\beta_i\sigma_M^{n-1}\otimes\gamma_i\bar\sigma_M^{n-1}=0$. Since the products with
$\sigma_M^{n-1}$ on $H^{1,0}(M)$ and with $\bar\sigma_M^{n-1}$ on $H^{0,1}(M)$ are injective by
Lemma~\ref{lem:hodge}\textup{(b)}, we get $\varpi_1=0$, which contradicts $\rk(\varpi_1)=2$.
\end{proof}

The relations \eqref{eq:clifford} are modelled on the case $\cC=\Perf(X)$ for an abelian surface
$X$, where $G\cong X\times\Pic^0(X)$ and $H^*(X,\CC)$ is the spinor representation of the Clifford
algebra of $H_1(X\times\Pic^0(X),\CC)$; see \cite{GLO01}.

\subsection{The case of zero irregularity}
\begin{notation}\label{not:normalized}
Assume $n\ge2$ and $a=0$. Then $H^1(M,\CC)=0$ by Proposition~\ref{prop:irregularity}\textup{(a)}, so
$c_1(\cE)=\pr_1^*\ell_1+\pr_2^*\ell_2$ with $\ell_1,\ell_2\in H^2(M,\QQ)\cap H^{1,1}(M)$, and
$\ell_2=-\ell_1$ since $\tau^*\cE\cong\cE^\vee$. We put
\[
u\coloneqq\ch(\cE)\exp(-c_1(\cE)/s)\in H^*(M\times M,\QQ),
\]
and we denote by $u_{(k)}\in H^{2k}(M\times M,\QQ)$ and
$u_{i,j}\in H^i(M,\QQ)\otimes H^j(M,\QQ)$ the components of $u$, by
$\Theta\subset H^*(M,\CC)$ the space of the contractions of $u$ with linear forms on the second
factor. Then
\begin{equation}\label{eq:unorm}
u_{(0)}=s,\qquad u_{(1)}=0,\qquad\tau^*u_{(k)}=(-1)^ku_{(k)},\qquad
\delta^*u=\ch(T_M)-2 ,
\end{equation}
and by Lemma~\ref{lem:mark} for $\ell=-c_1(\cE)/s$, the classes
$c_j(u)\in H^{2j}(M\times M,\QQ)$ with
$\sum_jc_j(u)=\exp\bigl(\sum_{k\ge1}(-1)^{k-1}(k-1)!\,u_{(k)}\bigr)$ satisfy
\begin{equation}\label{eq:marku}
c_{2n}(u)=[\delta(M)],\qquad c_{2n-1}(u)=0,\qquad c_j(u)=0\ \text{ for }j>2n .
\end{equation}
\end{notation}

\begin{proposition}\label{prop:K3case}
Assume $n\ge2$ and $a=0$. Then:
\begin{enumerate}
\item $H^{2k+1}(M,\QQ)=0$ for all $k$, and $h^{2,0}(M)=1$.
\item $b=b_2(M)-1$, and $\dim H^0(M,\mathbf L\delta^*\cK)=b+1$.
\item The projection $\Theta\to H^0(M,\CC)\oplus H^2(M,\CC)$ is an isomorphism.
\item The $\CC$-algebra $H^*(M,\CC)$ is generated by the homogeneous components of the elements
of $\Theta$, and $H^{0,2j}(M)=\CC\bar\sigma_M^j$ for $0\le j\le n$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $j\in\ZZ$, let $\Theta^{[j]}\subset\bigoplus_{p-q=j}H^{p,q}(M)$ be the space of the contractions
of $u^{[j]}$ with linear forms on the second factor. Since $\exp(-c_1(\cE)/s)$ is a product of
invertible classes of type $\bigoplus_pH^{p,p}(M)$ on the two factors, Lemma~\ref{lem:rank} gives
$\dim\Theta^{[j]}=\rk(\ch(\cE)^{[j]})\le h_j(\cC)$. Hence
$\Theta=\Theta^{[-2]}\oplus\Theta^{[0]}\oplus\Theta^{[2]}$, $\dim\Theta\le b+2$, and
$u\in H^{\mathrm{ev}}(M,\CC)\otimes H^{\mathrm{ev}}(M,\CC)$. By \eqref{eq:marku}, $[\delta(M)]$ is a
polynomial in the classes $u_{i,j}$, so $[\delta(M)]$ lies in $R_\Theta\otimes H^*(M,\CC)$, where
$R_\Theta\subset H^{\mathrm{ev}}(M,\CC)$ is the subalgebra generated by the homogeneous components
of the elements of $\Theta$. Since the contractions of $[\delta(M)]$ with linear forms on the
second factor span $H^*(M,\CC)$, we get $R_\Theta=H^*(M,\CC)$. This proves the first statements
of \textup{(a)} and \textup{(d)}.

The homogeneous components of the elements of $\Theta^{[j]}$ have types $(p,q)$ with $p-q=j$. Hence $H^{2,0}(M)$ is spanned by the components of the elements of $\Theta^{[2]}$, so
$h^{2,0}(M)\le1$, and $h^{2,0}(M)=1$ since $\sigma_M\ne0$. A product of such components has the type
$(0,2j)$ only if all factors have the types $(0,0)$ or $(0,2)$, so
$H^{0,2j}(M)=\CC\bar\sigma_M^j$.

We have $b_2(M)=h^{1,1}(M)+2$. Since $H^2(M,\CC)\subset R_\Theta$ and
$\Theta\subset H^{\mathrm{ev}}(M,\CC)$, the projection $\Theta\to H^2(M,\CC)$ is surjective. The contraction of $u$ with the linear form
$H^*(M,\CC)\to H^0(M,\CC)=\CC$ is $\sum_iu_{i,0}=s+u_{4,0}+\cdots$ by \eqref{eq:unorm}. Hence the
projection $\Theta\to H^0(M,\CC)\oplus H^2(M,\CC)$ is surjective and $b_2(M)+1\le\dim\Theta\le b+2$. By
Lemma~\ref{lem:split}\textup{(c)} for $l=0$ and Lemma~\ref{lem:split}\textup{(d)}, we have
$b+1\le r_0h_0(\cC)+r_2h_2(\cC)\le\dim H^0(M,\mathbf L\delta^*\cK)\le h^{0,2}+h^{1,1}+h^{0,0}=b_2(M)$. Hence
$b=b_2(M)-1$, and \textup{(b)} and \textup{(c)} follow.
\end{proof}

\section{Orthogonal invariance of the normalized character}\label{sec:orth}

In this section, $(M,\alpha,\cU)$ is a simple family of dimension $2n\ge4$ in a connected
$2$-Calabi--Yau category $\cC$ with $a=0$, and we use Notations~\ref{not:family}
and~\ref{not:normalized}. The goal is to construct a nondegenerate quadratic form $q_M$ on
$H^2(M,\QQ)$ which satisfies the Fujiki relation (Proposition~\ref{prop:fujiki}), and to prove
that the normalized character $u$ is invariant under a Lie algebra of derivations of
$H^*(M,\CC)$ which acts on $H^2(M,\CC)$ through $\fso(q_M)$ (Proposition~\ref{prop:invariance}).

\subsection{The contracted Atiyah class}
For $\kappa\in H^1(M,T_M)$, we denote by
$\iota_\kappa\colon H^q(M,\Omega^p_M)\to H^{q+1}(M,\Omega^{p-1}_M)$ the contraction with $\kappa$, by
$\bar\iota_\kappa$ the complex conjugate operator on $H^*(M,\CC)$, and by
$\At_M(\cU)\in\Ext^1(\cU,\cU\otimes\Omega^1_M)$ the Atiyah class of $\cU$ relative to $\cC$, that
is, the extension class of the first jets of $\cU$ along $M$. The operators $\iota_\kappa$ and
$\bar\iota_\kappa$ are derivations of the algebra $H^*(M,\CC)$ which preserve the degree, and
$\int_M\iota_\kappa(\beta)=0=\int_M\bar\iota_\kappa(\beta)$ for $\beta\in H^{4n}(M,\CC)$, because
$H^{2n-1,2n+1}(M)=0$.

\begin{lemma}\label{lem:ext2}
The map $\HH^2(\cC)\oplus\CC\to\Ext^2(\cU,\cU)$,
$(\gamma,c)\mapsto\gamma_\cU+c\,\bar\sigma_M\id_\cU$, is an isomorphism.
\end{lemma}
\begin{proof}
We have $\Ext^2(\cU,\cU)=\Hom(\Phi,\Phi[2])$, and $\nu\mapsto\nu\Psi\circ i$ is an isomorphism
$\Hom(\Phi,\Phi[2])\cong\Hom(\id_\cC,\Phi\Psi[2])$ by the adjunction $\Psi\dashv\Phi$. It sends
$\gamma_\cU=\gamma\Phi$ to $i[2]\circ\gamma$ and $\bar\sigma_M\id_\cU=\Phi z_{\bar\sigma_M}$ to
$m_{\bar\sigma_M}\circ i$. Hence the map of the lemma is injective by
Lemma~\ref{lem:split}\textup{(b)}, where $r_2\ge1$. On the other hand,
$\Ext^2(\cU,\cU)=H^2(M,\mathbf L\delta^*\cE[-1])$, and the cohomology sheaves of
$\mathbf L\delta^*\cE[-1]$ in degrees $0,1,2$ are $\cO_M$, $T_M$, $\cO_M$, so
$\dim\Ext^2(\cU,\cU)\le h^{0,2}+h^{1,1}+h^{0,0}=b+1$ by
Proposition~\ref{prop:K3case}.
\end{proof}

\begin{lemma}\label{lem:atiyah}
For every $\kappa\in H^1(M,T_M)$ we have
$(\iota_\kappa\otimes1+1\otimes\iota_\kappa)(u)=0=(\bar\iota_\kappa\otimes1+1\otimes\bar\iota_\kappa)(u)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ext2}, the contraction $\iota_\kappa\At_M(\cU)\in\Ext^2(\cU,\cU)$ equals
$\gamma_\cU+c\,\bar\sigma_M\id_\cU$ for some $\gamma\in\HH^2(\cC)$ and $c\in\CC$. Put
$\kappa'\coloneqq\pr_1^*\kappa+\pr_2^*\kappa\in H^1(M\times M,T_{M\times M})$. The complex
$\cE[-1]$ is the relative $\cHom$ complex from $\pr_2^*\cU$ to $\pr_1^*\cU$ over $\cC$, so by
the compatibility of first jets with tensor products and duals, $\iota_{\kappa'}\At(\cE)$ is
induced by $f\mapsto\pr_1^*(\iota_\kappa\At_M(\cU))\circ f-f\circ\pr_2^*(\iota_\kappa\At_M(\cU))$.
Since $\gamma$ is a natural transformation $\id_\cC\to\id_\cC[2]$, we have
$\gamma_{\pr_1^*\cU}\circ f=f\circ\gamma_{\pr_2^*\cU}$, and therefore
$\iota_{\kappa'}\At(\cE)=\lambda\id_\cE$ with
$\lambda\coloneqq c(\pr_1^*\bar\sigma_M-\pr_2^*\bar\sigma_M)\in H^2(M\times M,\cO_{M\times M})$.

The perfect complex $\cF\coloneqq\cE^{\otimes s}\otimes\det(\cE)^{-1}$ is untwisted, and
$\At(\cF)=\sum_{k=1}^s1^{\otimes(k-1)}\otimes\At(\cE)\otimes1^{\otimes(s-k)}-\tr(\At(\cE))$. Hence
$\iota_{\kappa'}\At(\cF)=(s\lambda-\rk(\cE)\lambda)\id_\cF=0$. Since
$\ch(\cF)=\tr(\exp(\At(\cF)))$ in $\bigoplus_pH^p(M\times M,\Omega^p_{M\times M})$
\cite[Section~10.1]{HL10}, and since $\iota_{\kappa'}$ is a derivation, we get
$\iota_{\kappa'}(\ch(\cF))=0$. Now $\ch(\cF)=\ch(\cE)^s\exp(-c_1(\cE))=u^s$, so
$su^{s-1}\iota_{\kappa'}(u)=0$, and $\iota_{\kappa'}(u)=0$ because $u_{(0)}=s\ne0$. This is the
first identity, and the second one follows by complex conjugation, since $u$ is a rational
class.
\end{proof}

\subsection{The quadratic form}
\begin{proposition}\label{prop:form}
\begin{enumerate}
\item The tensor $u_{2,2}\in H^2(M,\QQ)\otimes H^2(M,\QQ)$ is symmetric and nondegenerate. In
particular, there is a unique nondegenerate symmetric bilinear form $q_M$ on $H^2(M,\QQ)$ whose
dual tensor $q_M^\vee\in H^2(M,\QQ)\otimes H^2(M,\QQ)$ equals $-u_{2,2}$.
\item $q_M(H^{2,0}(M),H^{2,0}(M)\oplus H^{1,1}(M))=0$, $q_M(\sigma_M,\bar\sigma_M)\ne0$, and the
restriction of $q_M$ to $H^{1,1}(M)$ is nondegenerate.
\item $q_M(\iota_\kappa\xi,\xi')+q_M(\xi,\iota_\kappa\xi')=0$ for all $\kappa\in H^1(M,T_M)$ and
$\xi,\xi'\in H^2(M,\CC)$, and the same holds for $\bar\iota_\kappa$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} By \eqref{eq:unorm}, $u_{2,2}$ is symmetric, the right coefficient space of $u$ is
the image $\Theta'$ of $\Theta$ under the involution which is $(-1)^k$ on $H^{2k}(M,\CC)$, and
$u_{0,0}=s$, $u_{2,0}=0=u_{0,2}$. By Proposition~\ref{prop:K3case}\textup{(c)}, the projections of
$\Theta$ and of $\Theta'$ to $H^0(M,\CC)\oplus H^2(M,\CC)$ are isomorphisms. Hence the image
$s+u_{2,2}$ of $u\in\Theta\otimes\Theta'$ in $(H^0(M,\CC)\oplus H^2(M,\CC))^{\otimes2}$ has rank
$\dim\Theta=b_2(M)+1$, so $u_{2,2}$ has rank $b_2(M)$.

\textup{(b)} The class $u_{2,2}$ has type $(2,2)$ on $M\times M$, so
$q_M^\vee\in H^{2,0}(M)\otimes H^{0,2}(M)\oplus H^{0,2}(M)\otimes H^{2,0}(M)\oplus H^{1,1}(M)^{\otimes2}$.

\textup{(c)} follows from Lemma~\ref{lem:atiyah}, since $\iota_\kappa$ and $\bar\iota_\kappa$
preserve the degree.
\end{proof}

\begin{definition}\label{def:gM}
Let $\fg_M$ be the Lie algebra of endomorphisms of $H^*(M,\CC)$ generated by the operators
$\iota_\kappa$ and $\bar\iota_\kappa$ for $\kappa\in H^1(M,T_M)$. Let
$\theta\colon H^0(M,\CC)\oplus H^2(M,\CC)\to\Theta$ be the inverse of the projection of
Proposition~\ref{prop:K3case}\textup{(c)}, and let $\theta_j$ be the component of $\theta$ in
$H^{2j}(M,\CC)$, so that $\theta_0(1)=1$, $\theta_1(\xi)=\xi$ for $\xi\in H^2(M,\CC)$, and
$\theta_0(\xi)=0$, $\theta_1(1)=0$.
\end{definition}

\begin{proposition}\label{prop:invariance}
\begin{enumerate}
\item Every $D\in\fg_M$ is a derivation of the algebra $H^*(M,\CC)$ which preserves the degree,
and $\int_MD(\beta)=0$ for $\beta\in H^{4n}(M,\CC)$.
\item $(D\otimes1+1\otimes D)(u)=0$ and $D\circ\theta_j=\theta_j\circ D$ for all $D\in\fg_M$ and
$j\ge0$.
\item The restriction to $H^2(M,\CC)$ defines a surjective homomorphism of Lie algebras
$\fg_M\to\fso(q_M)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} and the first statement of \textup{(b)} hold for the generators by
Lemma~\ref{lem:atiyah}, and these properties are preserved by brackets. By \textup{(b)} for $u$,
the space $\Theta$ is stable under $D$; since $D$ preserves the degree, the projection
$\Theta\to H^0(M,\CC)\oplus H^2(M,\CC)$ and the maps $\theta_j$ commute with $D$.

\textup{(c)} By Proposition~\ref{prop:form}\textup{(c)}, the image of $\fg_M$ in
$\End(H^2(M,\CC))$ lies in $\fso(q_M)$. Put $V^1\coloneqq H^{2,0}(M)$, $V^0\coloneqq H^{1,1}(M)$,
$V^{-1}\coloneqq H^{0,2}(M)$, and let $\fso(q_M)^k$ be the space of the elements of
$\fso(q_M)$ which map $V^j$ to $V^{j+k}$ for all $j$. By
Proposition~\ref{prop:form}\textup{(b)}, the map $\fso(q_M)^{-1}\to V^0$, $A\mapsto A\sigma_M$, is an
isomorphism, and similarly for $\fso(q_M)^{1}\to V^0$, $A\mapsto A\bar\sigma_M$. Since the
contraction with $\sigma_M$ is an isomorphism $T_M\cong\Omega^1_M$, the map
$H^1(M,T_M)\to V^0$, $\kappa\mapsto\iota_\kappa\sigma_M$, is an isomorphism. Hence the operators
$\iota_\kappa$ span $\fso(q_M)^{-1}$ and the operators $\bar\iota_\kappa$ span $\fso(q_M)^{1}$. Since
$V^0\ne0$ by Lemma~\ref{lem:hodge}\textup{(d)}, we have
$[\fso(q_M)^1,\fso(q_M)^{-1}]=\fso(q_M)^0$, and
$\fso(q_M)=\fso(q_M)^{-1}\oplus\fso(q_M)^0\oplus\fso(q_M)^1$.
\end{proof}

For a compact hyperk\"ahler manifold $M$ with its Beauville--Bogomolov form $q_M$, an action of
$\fso(H^2(M,\CC),q_M)$ on $H^*(M,\CC)$ by derivations is constructed in \cite{Ver96} and
\cite{LL97}.

\begin{corollary}\label{cor:invariant}
Let $k\ge0$, $j_1,\dots,j_k\ge1$, and let $\beta$ be a product of classes $\theta_j(1)$ with
$j\ge0$. Then the multilinear form
$(\xi_1,\dots,\xi_k)\mapsto\int_M\beta\,\theta_{j_1}(\xi_1)\cdots\theta_{j_k}(\xi_k)$ on $H^2(M,\CC)$ is
invariant under the group $\mathrm{SO}(q_M)(\CC)$.
\end{corollary}
\begin{proof}
For $D\in\fg_M$ we have $D(1)=0$, hence $D(\theta_j(1))=0$ and $D(\beta)=0$. By
Proposition~\ref{prop:invariance}\textup{(a)} and \textup{(b)},
$0=\int_MD(\beta\prod_i\theta_{j_i}(\xi_i))=\sum_i\int_M\beta\,\theta_{j_i}(D\xi_i)\prod_{l\ne i}\theta_{j_l}(\xi_l)$.
By Proposition~\ref{prop:invariance}\textup{(c)}, the form is invariant under $\fso(q_M)$, hence
under the connected group $\mathrm{SO}(q_M)(\CC)$.
\end{proof}

\begin{proposition}\label{prop:fujiki}
For all $\xi_1,\dots,\xi_{2n}\in H^2(M,\CC)$ we have
\begin{equation}\label{eq:fujiki}
\int_M\xi_1\cdots\xi_{2n}=\sum_{\pi}\prod_{\{i,j\}\in\pi}q_M(\xi_i,\xi_j),
\end{equation}
where $\pi$ runs through the partitions of $\{1,\dots,2n\}$ into $n$ subsets of two elements. In
particular, $\int_M\xi^{2n}=\frac{(2n)!}{2^nn!}\,q_M(\xi,\xi)^n$ for $\xi\in H^2(M,\CC)$.
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:invariant}, the polynomial $\xi\mapsto\int_M\xi^{2n}$ on $H^2(M,\CC)$ is
invariant under $\mathrm{SO}(q_M)(\CC)$, so it equals $C\,q_M(\xi,\xi)^n$ for some $C\in\CC$, because
$b_2(M)\ge3$. Put $\varsigma\coloneqq q_M(\sigma_M,\bar\sigma_M)$. For
$\xi=\lambda\sigma_M+\mu\bar\sigma_M$, the coefficients of $\lambda^n\mu^n$ give
$\binom{2n}{n}\int_M\sigma_M^n\bar\sigma_M^n=2^nC\varsigma^n$.

By Lemma~\ref{lem:rank}, the components of $u_{(k)}$ in $H^{k,0}(M)\otimes H^{0,k}(M)$ vanish for
$k\ge3$, and $u_{(1)}=0$. By Proposition~\ref{prop:form}\textup{(b)}, the component of
$u_{(2)}$ in $H^{2,0}(M)\otimes H^{0,2}(M)$ is $-\varsigma^{-1}\sigma_M\otimes\bar\sigma_M$. Hence the
image of $\sum_jc_j(u)$ in $\bigoplus_{p,q}H^{p,0}(M)\otimes H^{0,q}(M)$ is
$\exp(\varsigma^{-1}\sigma_M\otimes\bar\sigma_M)$, as in Lemma~\ref{lem:twoform}\textup{(a)}. The
component of $[\delta(M)]$ in $H^{2n,0}(M)\otimes H^{0,2n}(M)$ is
$(\int_M\sigma_M^n\bar\sigma_M^n)^{-1}\sigma_M^n\otimes\bar\sigma_M^n$. By \eqref{eq:marku}, we get
$\int_M\sigma_M^n\bar\sigma_M^n=n!\,\varsigma^n$, so $C=\frac{(2n)!}{2^nn!}$, and \eqref{eq:fujiki}
follows by polarization.
\end{proof}

The relation of Proposition~\ref{prop:fujiki} is the Fujiki relation \cite{Fuj87} with the
constant of the Hilbert schemes of points on K3 surfaces.

\section{The second Betti number}\label{sec:moments}

In this section, we keep the assumptions and the notation of Section~\ref{sec:orth}: $(M,\alpha,\cU)$
is a simple family of dimension $2n\ge4$ in a connected $2$-Calabi--Yau category $\cC$ with
$a=0$. The goal is to prove the following theorem.

\begin{theorem}\label{thm:b2}
We have $b_2(M)=23$ and $b=\dim\HH^2(\cC)=22$.
\end{theorem}

The proof is given in Section~\ref{subsec:b2}. It compares the identities
$c_{2n}(u)=[\delta(M)]$ and $c_{2n+2}(u)=0$ of \eqref{eq:marku} with the description of $u$ in terms
of $q_M$ which follows from Section~\ref{sec:orth}.

\subsection{A lower bound}
\begin{lemma}\label{lem:monomial}
Let $R=\bigoplus_{k\ge0}R_k$ be a commutative graded $\CC$-algebra with $R_0=\CC$ and
$\dim R<\infty$, which is generated by homogeneous elements, $r_d$ of them of degree $d$ for
$d\ge1$. Then $k\dim R_k\le\sum_{j=1}^k\bigl(\sum_{d\mid j}d\,r_d\bigr)\dim R_{k-j}$ for all $k\ge0$.
\end{lemma}
\begin{proof}
Write $R=\CC[z_1,\dots,z_N]/I$ with $z_v$ of degree $d_v$, and fix a monomial order. The
monomials which are not initial monomials of elements of $I$ form a basis of $R$, and the set
$\mathfrak B$ of these monomials is closed under divisors. Let $\mathfrak B_k$ be the set of the
elements of $\mathfrak B$ of degree $k$, and let $e_v(\mu)$ be the exponent of $z_v$ in a monomial
$\mu$. Since $\mu\mapsto\mu z_v^{-l}$ is an injective map from
$\{\mu\in\mathfrak B_k:e_v(\mu)\ge l\}$ to $\mathfrak B_{k-ld_v}$, we get
\[
k\,|\mathfrak B_k|=\sum_{\mu\in\mathfrak B_k}\sum_vd_ve_v(\mu)
=\sum_vd_v\sum_{l\ge1}|\{\mu\in\mathfrak B_k:e_v(\mu)\ge l\}|
\le\sum_vd_v\sum_{l\ge1}|\mathfrak B_{k-ld_v}| ,
\]
and the right-hand side equals $\sum_{j=1}^k(\sum_{d\mid j}d\,r_d)|\mathfrak B_{k-j}|$.
\end{proof}

\begin{proposition}\label{prop:bound}
\begin{enumerate}
\item $n\sum_{k=0}^nb_{2k}(M)=12\sum_{k=0}^{n-1}(n-k)^2b_{2k}(M)+\frac n2b_{2n}(M)$.
\item $b_2(M)\ge12$.
\item If $n\ge3$, then $h^{3,1}(M)\ge b_2(M)-1$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} Put $\chi^p\coloneqq\sum_q(-1)^qh^{p,q}$. By the Riemann--Roch theorem and
$c_1(M)=0$, we have $\sum_p(-1)^p\chi^p(p-n)^2=\frac n6\int_Mc_{2n}(M)$
\cite[Proposition~2.3]{LW90}. By Lemma~\ref{lem:hodge}, we have $h^{p,q}=h^{q,p}=h^{2n-p,q}$ and $b_k(M)=\sum_{p+q=k}h^{p,q}$. Hence
$\sum_{p,q}(-1)^{p+q}h^{p,q}(p-n)(q-n)=0$, and therefore
$\sum_k(-1)^kb_k(M)(k-2n)^2=2\sum_p(-1)^p\chi^p(p-n)^2=\frac n3\sum_k(-1)^kb_k(M)$. Since
$b_k(M)=0$ for odd $k$ by Proposition~\ref{prop:K3case}\textup{(a)} and $b_k(M)=b_{4n-k}(M)$,
this is \textup{(a)}.

\textup{(b)} By Proposition~\ref{prop:K3case}\textup{(c)} and \textup{(d)}, the algebra
$R\coloneqq H^*(M,\CC)$ with $R_k\coloneqq H^{2k}(M,\CC)$ is generated by $b_2(M)$ elements of degree
$1$ and by at most $b_2(M)+1$ elements of each degree $d\ge2$. Put $r\coloneqq b_2(M)+1$,
$\sigma_1(j)\coloneqq\sum_{d\mid j}d$ and $B_l\coloneqq\sum_{j=1}^l\sigma_1(j)$. Then
$B_l=\sum_{d\le l}d\lfloor l/d\rfloor\le l^2$, and Lemma~\ref{lem:monomial} gives
$k\,b_{2k}(M)\le\sum_{j=1}^k(r\sigma_1(j)-1)b_{2k-2j}(M)$. Taking the sum over $0\le k\le n$, we get
$\sum_kk\,b_{2k}(M)\le\sum_{k=0}^n(rB_{n-k}-(n-k))b_{2k}(M)$, that is,
$n\sum_{k=0}^nb_{2k}(M)\le r\sum_{k=0}^{n-1}(n-k)^2b_{2k}(M)$. Since $b_{2n}(M)>0$, comparison with
\textup{(a)} gives $r>12$.

\textup{(c)} By Proposition~\ref{prop:K3case}\textup{(b)} and its proof, $r_0=r_2=1$, and
$r_4\ge1$ by Lemma~\ref{lem:split}\textup{(d)}. Hence Lemma~\ref{lem:split}\textup{(c)} for $l=2$
gives $b+2\le r_0h_{-2}(\cC)+r_2h_0(\cC)+r_4h_2(\cC)\le h^{0,4}+h^{1,3}+h^{0,2}=h^{3,1}+2$, by
Proposition~\ref{prop:K3case}\textup{(d)}.
\end{proof}

For compact hyperk\"ahler manifolds, \textup{(a)} is Salamon's relation
\cite[Theorem~4.1]{Sal96}, and bounds for $b_2$ in terms of it are obtained in \cite{Gua01}.

\subsection{Notation and consequences of the invariance}
\begin{notation}\label{not:moments}
We put $m\coloneqq n-1$, so that $s=2m$, and we write $b_2$ for $b_2(M)$ and $q$ for the bilinear
extension of $q_M$ to $H^2(M,\CC)$. We fix $\sfs\in H^{2,0}(M)$ and $\sft\in H^{0,2}(M)$ with
$q(\sfs,\sft)=1$ and a basis $y_1,\dots,y_{b_2-2}$ of $H^{1,1}(M)$ with
$q(y_\ell,y_{\ell'})=\delta_{\ell\ell'}$, so that
$q_M^\vee=\sfs\otimes\sft+\sft\otimes\sfs+\sum_\ell y_\ell\otimes y_\ell$ by
Proposition~\ref{prop:form}\textup{(b)}. For $j\ge0$, we put
$P_j\coloneqq\theta_j(1)\in H^{2j}(M,\CC)$ and
$L_j\coloneqq\theta_j|_{H^2(M,\CC)}\colon H^2(M,\CC)\to H^{2j}(M,\CC)$, so that $P_0=1$, $P_1=0$,
$L_0=0$ and $L_1=\id$, and we put $p\coloneqq sP_2$.
\end{notation}

\begin{lemma}\label{lem:uformula}
\begin{enumerate}
\item $P_j\in H^{j,j}(M)$, $L_j(\sfs)\in H^{j+1,j-1}(M)$, $L_j(\sft)\in H^{j-1,j+1}(M)$ and
$L_j(H^{1,1}(M))\subset H^{j,j}(M)$ for all $j$.
\item $u_{2i,2j}=(-1)^j\bigl(sP_i\otimes P_j+(L_i\otimes L_j)(q_M^\vee)\bigr)$ for all $i,j\ge0$.
\item $2p=2\sfs\sft+\sum_\ell y_\ell^2-c_2(M)$ in $H^4(M,\CC)$.
\item For all $\xi_1,\dots,\xi_{2n}\in\{\sfs,\sft,y_1,\dots,y_{b_2-2}\}$, the number
$\int_M\xi_1\cdots\xi_{2n}$ is the number of partitions of $\{1,\dots,2n\}$ into subsets $\{i,j\}$
such that $\{\xi_i,\xi_j\}=\{\sfs,\sft\}$ or $\xi_i=\xi_j=y_\ell$ for some $\ell$. In particular,
$\int_M\sfs^{m+1}\sft^{m+1}=(m+1)!$ and $\int_M\sfs^m\sft^my_\ell y_{\ell'}=m!\,\delta_{\ell\ell'}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} The projection $\Theta\to H^0(M,\CC)\oplus H^2(M,\CC)$ maps $\Theta^{[k]}$ to the
classes of types $(p',q')$ with $p'-q'=k$, so $\theta$ maps $\sfs$, $\sft$, $H^{1,1}(M)$ and $1$ to
$\Theta^{[2]}$, $\Theta^{[-2]}$, $\Theta^{[0]}$ and $\Theta^{[0]}$.

\textup{(b)} Let $\epsilon$ be the involution of $H^*(M,\CC)$ which is $(-1)^k$ on
$H^{2k}(M,\CC)$. By \eqref{eq:unorm}, the right coefficient space of $u$ is $\epsilon(\Theta)$,
and the inverse of its projection to $H^0(M,\CC)\oplus H^2(M,\CC)$ is $\epsilon\theta\epsilon$.
Hence $u=(\theta\otimes\epsilon\theta\epsilon)(u_{0,0}+u_{2,0}+u_{0,2}+u_{2,2})
=(\theta\otimes\epsilon\theta\epsilon)(s-q_M^\vee)$, and \textup{(b)} follows from
$\epsilon\theta\epsilon(1)=\epsilon\theta(1)$ and
$\epsilon\theta\epsilon(\xi)=-\epsilon\theta(\xi)$ for $\xi\in H^2(M,\CC)$.

\textup{(c)} By \textup{(b)}, $u_{4,0}=p\otimes1$, $u_{0,4}=1\otimes p$ and $u_{2,2}=-q_M^\vee$. By
\eqref{eq:unorm}, $\delta^*u_{(2)}=\ch_2(T_M)=-c_2(M)$, and
$\delta^*u_{(2)}=2p-2\sfs\sft-\sum_\ell y_\ell^2$.

\textup{(d)} is \eqref{eq:fujiki}.
\end{proof}

\begin{lemma}\label{lem:so}
Let $j,j_1,\dots,j_k\ge1$ and $0\le k'\le k$, let $\beta$ be a product of classes $P_i$, and for
$\xi,\xi',\xi''\in H^2(M,\CC)$ put
\[
\Xi_0(\xi,\xi')\coloneqq\int_M\beta\prod_{i\le k'}L_{j_i}(\xi)\prod_{i>k'}L_{j_i}(\xi'),\qquad
\Xi(\xi,\xi',\xi'')\coloneqq\int_M\beta\,L_j(\xi'')\prod_{i\le k'}L_{j_i}(\xi)\prod_{i>k'}L_{j_i}(\xi').
\]
\begin{enumerate}
\item $\Xi(\sfs,\sft,y)=0$ for all $y\in H^{1,1}(M)$.
\item $\Xi_0(\sfs,\sft)=\Xi_0(\sft,\sfs)$.
\item $\int_ML_2(\xi)\,\xi_1\cdots\xi_{2n-2}=0$ for all $\xi,\xi_1,\dots,\xi_{2n-2}\in H^2(M,\CC)$.
\item If $n\ge3$, there are $a_0,d_0\in\CC$ such that for all $\xi,\xi',z\in H^2(M,\CC)$
\[
\frac1{(2m-2)!}\int_ML_2(\xi)L_2(\xi')z^{2m-2}
=\frac{a_0\,q(\xi,\xi')\,q(z,z)^{m-1}}{2^{m-1}(m-1)!}+\frac{d_0\,q(\xi,z)\,q(\xi',z)\,q(z,z)^{m-2}}{2^{m-2}(m-2)!} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By Corollary~\ref{cor:invariant}, the functions $\Xi$, $\Xi_0$ and the integrals in
\textup{(c)}, for $\xi_1=\dots=\xi_{2n-2}=z$, and in \textup{(d)} are polynomial functions of at
most three vectors of $H^2(M,\CC)$ which are invariant under $\mathrm{SO}(q_M)(\CC)$. Since
$b_2\ge12$ by Proposition~\ref{prop:bound}, they are polynomials in the scalar products of
these vectors by the first fundamental theorem of invariant theory for the orthogonal group
\cite[Theorem~2.9.A]{Wey39}. The function $\Xi$ is linear in $\xi''$, so each of its monomials
contains exactly one of the factors $q(\xi,\xi'')$, $q(\xi',\xi'')$; this gives \textup{(a)},
since $q(\sfs,y)=0=q(\sft,y)$. The function $\Xi_0$ is a polynomial in $q(\xi,\xi)$,
$q(\xi,\xi')$, $q(\xi',\xi')$, which take the same values at $(\sfs,\sft)$ and at
$(\sft,\sfs)$; this gives \textup{(b)}. The integral in \textup{(c)} is linear in $\xi$ and
homogeneous of even degree in $z$, while the monomials $q(\xi,z)q(z,z)^e$ have odd degree in
$z$; hence it vanishes, and \textup{(c)} follows by polarization. The integral in
\textup{(d)} is bilinear in $(\xi,\xi')$ and homogeneous of degree $2m-2$ in $z$, so it is a
linear combination of $q(\xi,\xi')q(z,z)^{m-1}$ and $q(\xi,z)q(\xi',z)q(z,z)^{m-2}$.
\end{proof}

\subsection{The moment identities}
\begin{notation}\label{not:scalars}
We put
\[
\sfA\coloneqq\frac1{m!}\int_Mp\,\sfs^m\sft^m,\qquad
\sfE\coloneqq\frac1{m!}\int_ML_3(\sfs)\,\sfs^{m-1}\sft^m,\qquad
\sfD\coloneqq\frac1{m!}\int_ML_2(\sfs)^2\,\sfs^{m-2}\sft^m ,
\]
where $\sfD\coloneqq\frac12$ if $m=1$. For $k\ge0$, let $\EE$ be the linear form on
$\CC[X_1,\dots,X_k]$ with $\EE(X_1^{a_1}\cdots X_k^{a_k})=\prod_i(a_i+1)!$, and put
\[
F_k\coloneqq-\sfA+\sfE\sum_{i=1}^kX_i^2+\sfD\sum_{1\le i<j\le k}X_iX_j\in\CC[X_1,\dots,X_k].
\]
For $i,j\ge0$ with $(i,j)\ne(0,0)$, we put $\epsilon_{i,j}\coloneqq(-1)^{i-1}(i+j-1)!$ and
\[
f_{i,j}\coloneqq\epsilon_{i,j}L_i(\sfs)\otimes L_j(\sft),\quad
r_{i,j}\coloneqq\epsilon_{i,j}L_i(\sft)\otimes L_j(\sfs),\quad
g_{i,j}\coloneqq\epsilon_{i,j}\sum_\ell L_i(y_\ell)\otimes L_j(y_\ell),\quad
e_{i,j}\coloneqq\epsilon_{i,j}sP_i\otimes P_j .
\]
\end{notation}

By Lemma~\ref{lem:uformula}\textup{(b)} and \eqref{eq:marku}, we have
\begin{equation}\label{eq:logc}
\sum_{k\ge0}c_k(u)=\exp\Bigl(\sum_{(i,j)\ne(0,0)}(f_{i,j}+r_{i,j}+g_{i,j}+e_{i,j})\Bigr),
\end{equation}
where $f_{i,j}=r_{i,j}=g_{i,j}=0$ if $i=0$ or $j=0$, $e_{i,j}=0$ if $i=1$ or $j=1$,
\begin{equation}\label{eq:lowterms}
f_{1,1}=\sfs\otimes\sft,\quad r_{1,1}=\sft\otimes\sfs,\quad
g_{1,1}=\sum_\ell y_\ell\otimes y_\ell,\quad e_{2,0}=-p\otimes1,\quad e_{0,2}=-1\otimes p,\quad
e_{2,2}=-\tfrac3m\,p\otimes p ,
\end{equation}
and by Lemma~\ref{lem:uformula}\textup{(a)} the two tensor factors have the following types:
\begin{equation}\label{eq:types}
\begin{array}{c|cccc}
&f_{i,j}&r_{i,j}&g_{i,j}&e_{i,j}\\\hline
\text{first factor}&(i+1,i-1)&(i-1,i+1)&(i,i)&(i,i)\\
\text{second factor}&(j-1,j+1)&(j+1,j-1)&(j,j)&(j,j)
\end{array}
\end{equation}

\begin{proposition}\label{prop:moments}
We have $\EE(F_m)=1$ and
$\EE(F_m^2)=\EE(F_{m-1}^2)=\frac3m\sfA^2-m-\frac{b_2}2$.
\end{proposition}
\begin{proof}
For a sequence $a=(a_1,\dots,a_k)$ of nonnegative integers, put $|a|\coloneqq\sum_ia_i$,
$X^a\coloneqq\prod_iX_i^{a_i}$, $f_a\coloneqq\prod_iL_{a_i+1}(\sfs)$ and
$f'_a\coloneqq\prod_iL_{a_i+1}(\sft)$. Then, for sequences $a,a'$ of length $k$,
\begin{equation}\label{eq:fprod}
\prod_{i=1}^kf_{a_i+1,a'_i+1}=(-1)^{|a|}\,\EE(X^aX^{a'})\,f_a\otimes f'_{a'} ,
\end{equation}
and if $|a|=2$ and $0\le k\le m$, then
$\frac1{m!}\int_Mf_a\,\sfs^{m-k}\sft^m=\frac1{m!}\int_Mf'_a\,\sft^{m-k}\sfs^m$ equals $\sfE$ if $a$ has an
entry $2$ and $\sfD$ otherwise, by Lemma~\ref{lem:so}\textup{(b)}. Hence
\begin{equation}\label{eq:Fk}
\sum_{|a|=2}\frac{X^a}{m!}\int_Mf_a\,\sfs^{m-k}\sft^m=F_k+\sfA .
\end{equation}

\emph{Step 1.} For $0\le k\le m$, let $\Lambda_k$ be the linear form on
$H^*(M,\CC)\otimes H^*(M,\CC)$ with
$\Lambda_k(\beta\otimes\beta')=\frac{k!}{(m!)^2}\int_M\beta\,\sfs^{m-k}\sft^m\int_M\beta'\,\sft^{m-k}\sfs^m$. We
claim that
\begin{equation}\label{eq:Lambdak}
\Lambda_k(c_{2k+4}(u))=\frac{(m+1)^2}{k+1}+\frac{b_2-2}2+\EE(F_k^2)-\frac3m\sfA^2 .
\end{equation}
The form $\Lambda_k$ vanishes on $\beta\otimes\beta'$ unless $\beta$ has a component of type
$(2k+2,2)$ and $\beta'$ has a component of type $(2,2k+2)$. Consider a product $\Pi$ of
factors $f_{i,j}$, $r_{i,j}$, $g_{i,j}$, $e_{i,j}$ occurring in \eqref{eq:logc}, with $N_f$,
$N_r$, $N_g$, $N_e$ factors of the four kinds. By \eqref{eq:types}, its two tensor factors have
these types if and only if $N_f-N_r=k$ and
\[
\sum_f(i-1)+\sum_r(i+1)+\sum_gi+\sum_ei=2=\sum_f(j-1)+\sum_r(j+1)+\sum_gj+\sum_ej ,
\]
where the sums run over the factors of the indicated kinds. Since $i,j\ge1$ for the factors
$f_{i,j},r_{i,j},g_{i,j}$ and $i,j\notin\{1\}$, $(i,j)\ne(0,0)$ for the factors $e_{i,j}$, the
solutions are the following.
\begin{enumerate}
\item $\Pi=f_{1,1}^{k+1}r_{1,1}$. Its coefficient in \eqref{eq:logc} is $\frac1{(k+1)!}$, and
by \eqref{eq:lowterms} and Lemma~\ref{lem:uformula}\textup{(d)} the contribution to
$\Lambda_k(c_{2k+4}(u))$ is $\frac{k!}{(k+1)!(m!)^2}\bigl(\int_M\sfs^{m+1}\sft^{m+1}\bigr)^2=\frac{(m+1)^2}{k+1}$.
\item $\Pi=f_{1,1}^kg_{1,1}^2$. Its coefficient is $\frac1{2\,k!}$, and the contribution is
$\frac1{2(m!)^2}\sum_{\ell,\ell'}\bigl(\int_M\sfs^m\sft^my_\ell y_{\ell'}\bigr)^2=\frac{b_2-2}2$.
\item $N_r=0$ and $N_g=1$. Then the first tensor factor of each term of $\Pi$ is a product of
one class $L_i(y_\ell)$, of classes $L_{i'}(\sfs)$ and of classes $P_{i''}$, so the contribution
vanishes by Lemma~\ref{lem:so}\textup{(a)}.
\item $N_r=N_g=0$, $N_f=k$, and
$\Pi=\Pi_e\prod_{i=1}^kf_{a_i+1,a'_i+1}$, where either $\Pi_e=1$ and $|a|=|a'|=2$, or
$\Pi_e=e_{2,0}$ and $(|a|,|a'|)=(0,2)$, or $\Pi_e=e_{0,2}$ and $(|a|,|a'|)=(2,0)$, or
$\Pi_e\in\{e_{2,0}e_{0,2},e_{2,2}\}$ and $|a|=|a'|=0$. The sum of these terms of
\eqref{eq:logc} is $\frac1{k!}$ times the sum over all such $(\Pi_e,a,a')$. By
\eqref{eq:fprod}, \eqref{eq:Fk}, \eqref{eq:lowterms} and the definition of $\sfA$, the
contribution is
$\EE\bigl((F_k+\sfA)^2\bigr)-2\sfA\,\EE(F_k+\sfA)+\sfA^2-\frac3m\sfA^2=\EE(F_k^2)-\frac3m\sfA^2$.
\end{enumerate}
This proves \eqref{eq:Lambdak}.

\emph{Step 2.} By \eqref{eq:marku}, we have $c_{2m+4}(u)=0$ and $c_{2m+2}(u)=[\delta(M)]$, and
$\Lambda_{m-1}([\delta(M)])=\frac{(m-1)!}{(m!)^2}\int_M\sfs^{m+1}\sft^{m+1}=\frac{m+1}m$. Hence
\eqref{eq:Lambdak} for $k=m$ and for $k=m-1$ gives
$\EE(F_m^2)=\frac3m\sfA^2-m-\frac{b_2}2=\EE(F_{m-1}^2)$.

\emph{Step 3.} Let $\Lambda'$ be the linear form on $H^*(M,\CC)\otimes H^*(M,\CC)$ with
\[
\Lambda'(\beta\otimes\beta')=\frac1{(m+1)!}\int_M\beta\,\sft^m\int_M\beta'\,\sfs^{m+1}\sft .
\]
It vanishes unless $\beta$ has a component of type $(2m+2,2)$ and $\beta'$ has a component of type
$(0,2m)$, and $\Lambda'([\delta(M)])=1$. For a product $\Pi$ as in Step~1, the two tensor
factors have these types if and only if $N_f-N_r=m$ and
\[
\sum_f(i-1)+\sum_r(i+1)+\sum_gi+\sum_ei=2,\qquad\sum_f(j-1)+\sum_r(j+1)+\sum_gj+\sum_ej=0 .
\]
Hence
$\Pi=\Pi_e\prod_{i=1}^mf_{a_i+1,1}$ with $\Pi_e=1$ and $|a|=2$, or with $\Pi_e=e_{2,0}$ and
$|a|=0$. By \eqref{eq:fprod} and \eqref{eq:Fk} for $k=m$, we get
$1=\Lambda'(c_{2m+2}(u))=\EE(F_m+\sfA)-\sfA=\EE(F_m)$.
\end{proof}

\subsection{The coefficient \texorpdfstring{$\sfD$}{D}}
\begin{proposition}\label{prop:D}
If $n\ge3$, then $\sfD=\frac1{2m}$.
\end{proposition}
\begin{proof}
\emph{Step 1.} Let $a_0,d_0$ be as in Lemma~\ref{lem:so}\textup{(d)}. For
$z=\lambda\sfs+\mu\sft+\nu y_\ell$ we have $q(z,z)=2\lambda\mu+\nu^2$, $q(\sfs,z)=\mu$,
$q(\sft,z)=\lambda$ and $q(y_1,z)=\nu\delta_{1\ell}$. Comparing the coefficients of
$\lambda^{m-2}\mu^m$, of $\lambda^{m-1}\mu^{m-1}$ and of $\lambda^{m-1}\mu^{m-2}\nu$ in
Lemma~\ref{lem:so}\textup{(d)}, we get $d_0=\sfD$ and
\begin{equation}\label{eq:JJ}
\begin{gathered}
\int_ML_2(\sfs)L_2(\sft)\,\sfs^{m-1}\sft^{m-1}=(m-1)!\,(a_0+(m-1)\sfD),\qquad
\int_ML_2(y_1)^2\,\sfs^{m-1}\sft^{m-1}=(m-1)!\,a_0,\\
\int_ML_2(y_1)L_2(\sft)\,\sfs^{m-1}\sft^{m-2}y_\ell=(m-1)!\,\sfD\,\delta_{1\ell}
=\int_ML_2(y_1)L_2(\sfs)\,\sft^{m-1}\sfs^{m-2}y_\ell .
\end{gathered}
\end{equation}

\emph{Step 2.} We claim that $a_0=-(m-1)\sfD$ and $\sfD\ne0$. By
Proposition~\ref{prop:K3case}\textup{(d)} and Lemma~\ref{lem:uformula}\textup{(a)},
$H^{3,1}(M)=\sfs H^{1,1}(M)+\CC L_2(\sfs)$. By Proposition~\ref{prop:bound}\textup{(c)}, this sum is
direct and $L_2(\sfs)\ne0$. By Lemma~\ref{lem:hodge}\textup{(b)}, the products with $\sft^{m}$ and
with $\sfs^{m-2}\sft^m$ are isomorphisms $H^{1,1}(M)\cong H^{1,2n-1}(M)$ and
$H^{3,1}(M)\cong H^{2n-3,2n-1}(M)$. By Lemma~\ref{lem:so}\textup{(c)},
$\int_ML_2(\sfs)\sfs^{m-1}\cdot\sft^my=0$ for all $y\in H^{1,1}(M)$, so
$L_2(\sfs)\sfs^{m-1}=0$ in $H^{2n-1,1}(M)$ by Serre duality, and the first identity of \eqref{eq:JJ}
gives $a_0+(m-1)\sfD=0$. The pairing
$(\beta,\beta')\mapsto\int_M\beta\beta'\sfs^{m-2}\sft^m$ on $H^{3,1}(M)$ is perfect by Serre duality,
and $L_2(\sfs)$ is orthogonal to $\sfs H^{1,1}(M)$ by Lemma~\ref{lem:so}\textup{(c)}. Hence
$m!\,\sfD=\int_ML_2(\sfs)^2\sfs^{m-2}\sft^m\ne0$.

\emph{Step 3.} Let $\Lambda''$ be the linear form on $H^*(M,\CC)\otimes H^*(M,\CC)$ with
\[
\Lambda''(\beta\otimes\beta')=\int_M\beta\,L_2(y_1)\sfs^{m-1}\int_M\beta'\,L_2(y_1)\sft^{m-1} .
\]
It vanishes unless $\beta$ has a component of type $(2,2m)$ and $\beta'$ has a component of type
$(2m,2)$. By \eqref{eq:JJ}, we have
$\Lambda''([\delta(M)])=\int_ML_2(y_1)^2\sfs^{m-1}\sft^{m-1}=(m-1)!\,a_0$. For a product $\Pi$ as in the proof of Proposition~\ref{prop:moments}, the
tensor factors have these types if and only if $N_r-N_f=m-1$ and
\[
\sum_f(i+1)+\sum_r(i-1)+\sum_gi+\sum_ei=2=\sum_f(j+1)+\sum_r(j-1)+\sum_gj+\sum_ej .
\]
If $N_f\ge1$ or $N_g=2$, then all factors of $\Pi$ have $i=j=1$, and
$\Lambda''(\Pi)=0$ by Lemma~\ref{lem:so}\textup{(c)}. If $N_f=N_g=0$, then
$\Lambda''(\Pi)=0$ by Lemma~\ref{lem:so}\textup{(a)}. In the remaining case, $N_f=0$, $N_g=1$,
$N_r=m-1$, $N_e=0$, and exactly one factor of $\Pi$ has $i=2$, exactly one factor has $j=2$, and
all other indices are $1$. By \eqref{eq:JJ}, we get the following contributions to
$\Lambda''(c_{2m+2}(u))$, where $\epsilon_{2,2}=-6$, $\epsilon_{2,1}=-2$, $\epsilon_{1,2}=2$, and
where the coefficient of $\Pi$ in \eqref{eq:logc} is $\frac1{(m-1)!}$ times the number of
orderings of its factors $r_{i,j}$:
\[
\begin{array}{l|l}
\Pi&\text{contribution}\\\hline
r_{1,1}^{m-1}g_{2,2}&-6\,(m-1)!\,a_0^2\\
r_{1,1}^{m-2}r_{2,2}\,g_{1,1}&-6\,(m-1)\,(m-1)!\,\sfD^2\\
r_{1,1}^{m-2}r_{1,2}\,g_{2,1},\ \ r_{1,1}^{m-2}r_{2,1}\,g_{1,2}&-4\,(m-1)\,(m-1)!\,a_0\sfD\ \text{ each}\\
r_{1,1}^{m-3}r_{2,1}r_{1,2}\,g_{1,1}&-4\,(m-1)(m-2)\,(m-1)!\,\sfD^2
\end{array}
\]
Since $c_{2m+2}(u)=[\delta(M)]$, we obtain
$a_0=-6(a_0^2+(m-1)\sfD^2)-8(m-1)a_0\sfD-4(m-1)(m-2)\sfD^2$. With $a_0=-(m-1)\sfD$, this reads
$-(m-1)\sfD=-2m(m-1)\sfD^2$, so $\sfD=\frac1{2m}$ by Step~2.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:b2}}\label{subsec:b2}
By Proposition~\ref{prop:D} and Notation~\ref{not:scalars}, $\sfD=\frac1{2m}$ if $m\ge2$, and the
terms containing $\sfD$ in the following formulas vanish if $m=1$. Since
$\EE(X_1)=2$, $\EE(X_1^2)=6$, $\EE(X_1^3)=24$ and $\EE(X_1^4)=120$, we have for $k\ge0$
\begin{align*}
\EE(F_k)&=-\sfA+6k\,\sfE+2k(k-1)\sfD,\\
\EE(F_k^2)-\EE(F_k)^2&=84k\,\sfE^2+48k(k-1)\sfE\sfD+k(k-1)(8k-6)\sfD^2 .
\end{align*}
By Proposition~\ref{prop:moments}, $\EE(F_m)=1$, that is, $6m\sfE=\sfA+2-m$. Then
$\EE(F_{m-1})=-\frac{\sfA}m$, and a direct computation gives
\begin{align*}
\EE(F_m^2)-\EE(F_{m-1}^2)&=\frac{(2\sfA+m+1)(2\sfA+4m+1)}{3m^2},\\
6m\Bigl(\EE(F_m^2)-\frac3m\sfA^2+m+\frac{b_2}2\Bigr)&=-4\sfA^2+(32-4m)\sfA+8m^2+m+17+3mb_2 .
\end{align*}
By Proposition~\ref{prop:moments}, both expressions vanish. If $2\sfA=-m-1$, the second one equals
$3m(3m-5+b_2)$, so $b_2=5-3m\le2$, which contradicts Lemma~\ref{lem:hodge}\textup{(d)}. Hence
$2\sfA=-4m-1$, the second expression equals $3m(b_2-23)$, and $b_2=23$. By
Proposition~\ref{prop:K3case}\textup{(b)}, $b=22$. \qed

\medskip
For a compact hyperk\"ahler manifold of dimension four, the bound $b_2\le23$ is due to Beauville
and Guan \cite{Gua01}.

\begin{corollary}\label{cor:c2}
For all $\xi\in H^2(M,\CC)$ we have
$\int_Mc_2(M)\,\xi^{2n-2}=6(n+3)\,\frac{(2n-2)!}{2^{n-1}(n-1)!}\,q_M(\xi,\xi)^{n-1}$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:invariant} and Lemma~\ref{lem:uformula}\textup{(c)}, \textup{(d)}, the
left-hand side is a polynomial function of $\xi$ which is invariant under
$\mathrm{SO}(q_M)(\CC)$, hence equal to $C'q_M(\xi,\xi)^{m}$ for some $C'\in\CC$. For
$\xi=\lambda\sfs+\mu\sft$, the coefficients of $\lambda^m\mu^m$ give
$\binom{2m}m\int_Mc_2(M)\sfs^m\sft^m=2^mC'$, and
$\frac1{m!}\int_Mc_2(M)\sfs^m\sft^m=2(m+1)+(b_2-2)-2\sfA=6(m+4)$ by
Lemma~\ref{lem:uformula}\textup{(c)}, \textup{(d)} and by $b_2=23$, $2\sfA=-4m-1$.
\end{proof}

\section{Hochschild numbers and formal deformations}\label{sec:proofs}

In this section, we prove Theorem~\ref{thm:main} and parts \textup{(a)} and \textup{(b)} of
Theorem~\ref{thm:formal}, and we show that the derived categories of projective K3 surfaces and
of abelian surfaces satisfy the assumptions of these theorems (Proposition~\ref{prop:occur}).

\subsection{Surfaces}
\begin{proposition}\label{prop:occur}
Let $X$ be a projective K3 surface or an abelian surface. Then $\Perf(X)$ is a connected
$2$-Calabi--Yau category which admits a locally finite stability condition satisfying the
support property with respect to the Mukai vector
$v\colon K_0(\Perf(X))\to N(X)\coloneqq H^0(X,\ZZ)\oplus\NS(X)\oplus H^4(X,\ZZ)$. It is of K3 type if
$X$ is a K3 surface and of abelian type if $X$ is an abelian surface.
\end{proposition}
\begin{proof}
We have $\HH^0(\Perf(X))=H^0(X,\cO_X)=\CC$, and the Serre functor of $\Perf(X)$ is $[2]$ because
$\omega_X\cong\cO_X$. By the Hochschild--Kostant--Rosenberg isomorphism, $h_1(\Perf(X))=h^{1,0}(X)+h^{2,1}(X)$ equals
$0$ for a K3 surface and $4$ for an abelian surface, so the last statement follows from the
first one and Theorem~\ref{thm:main}.

By \cite[Theorems~1.1 and~15.2]{Bri08}, there is a locally finite stability condition
$\sigma=(Z,\cP)$ on $\Perf(X)$ with $Z(E)=(\Omega,v(E))$, where $(\ ,\,)$ is the Mukai pairing on
$N(X)$, of signature $(2,\rk\NS(X))$, and where the real and imaginary parts of
$\Omega\in N(X)\otimes\CC$ span a positive definite plane in $N(X)_\RR$. Hence the Mukai pairing is
negative definite on $\ker Z_\RR$. Suppose that there are $\sigma$-stable objects $E_k$ with
$\|v(E_k)\|/|Z(E_k)|\to\infty$. Since $N(X)$ is discrete, we may assume $\|v(E_k)\|\to\infty$ and
$v(E_k)/\|v(E_k)\|\to w$. Then $\|w\|=1$, $Z(w)=0$, and
$(w,w)=\lim_k(\ext^1(E_k,E_k)-2)\|v(E_k)\|^{-2}\ge0$ by \eqref{eq:tangent}, because
$(v(E),v(E))=-\chi(E,E)$; this is a contradiction. Hence
there is $C>0$ with $\|v(E)\|\le C|Z(E)|$ for all $\sigma$-stable objects $E$, and then for all
$\sigma$-semistable objects, since the central charges of the stable factors of a semistable
object lie on one ray.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
By Corollary~\ref{cor:tails}, $h_i(\cC)=0$ for $|i|>2$ and
$(h_{-2}(\cC),\dots,h_2(\cC))=(1,a,b,a,1)$. By Corollary~\ref{cor:produce}, there is a simple family
$(M,\alpha,\cU)$ in $\cC$ of dimension $2n\ge2$.

Assume $n=1$. By Lemma~\ref{lem:surface}, $M$ is a projective K3 surface or an abelian surface,
and $\HH^\bullet(\cC)\cong\HH^\bullet(\Perf(M))=\Ext^\bullet_{M\times M}(\delta_*\cO_M,\delta_*\cO_M)$ as
graded algebras. If $M$ is a K3 surface, then $(a,b)=(0,22)$ by the
Hochschild--Kostant--Rosenberg isomorphism. If $M$ is an abelian surface, the automorphism
$(x,y)\mapsto(x,y-x)$ of $M\times M$ maps $\delta(M)$ to $M\times\{0\}$, so
\[
\HH^\bullet(\Perf(M))\cong H^\bullet(M,\cO_M)\otimes\Ext^\bullet_M(\cO_0,\cO_0)
\cong\bigwedge\nolimits^\bullet\bigl(H^1(M,\cO_M)\oplus T_0M\bigr)
\]
as graded algebras, which gives \textup{(b)}.

Assume $n\ge2$. If $a>0$, then \textup{(b)} holds by Proposition~\ref{prop:abelian}. If $a=0$,
then $b=22$ by Theorem~\ref{thm:b2}. \qed

\subsection{Proof of Theorem~\ref{thm:formal}\textup{(a)} and \textup{(b)}}
Let $\cC$ be a connected $2$-Calabi--Yau category, and let $\eta\in\HH_2(\cC)$ induce
$\cC^\vee\cong\cC[2]$. As in the proof of Proposition~\ref{prop:stablefamily}\textup{(a)}, $\eta$
lifts to a class in negative cyclic homology by Corollary~\ref{cor:tails}, so $\cC$ has a left
$2$-Calabi--Yau structure. By \cite[Theorem~1.1]{Iwa22}, the dg Lie algebra $\fg_\cC$ is
quasi-isomorphic to the graded vector space $\fh_\cC\coloneqq\bigoplus_j\HH^{j+1}(\cC)[-j]$ with zero
differential and zero bracket. By \cite[Proposition~4.9]{Get09}, we get weak equivalences
$\fD_\cC(A)\simeq\MC_\bullet(\fh_\cC\otimes\fm_A)$, natural in $A$, and
$\MC_\bullet(\fh_\cC\otimes\fm_A)$ is the simplicial vector space associated with the truncation
of the complex $\fh_\cC\otimes\fm_A[1]$ in degrees $\le0$ by the Dold--Kan correspondence
\cite{Get09}. Hence $\pi_i\fD_\cC(A)\cong\HH^{2-i}(\cC)\otimes\fm_A$ for $i\ge0$, which
gives \textup{(b)}. If $\cC$ is as in Theorem~\ref{thm:main} and $X$ is a surface as in
\textup{(a)}, then $\fh_\cC\cong\fh_{\Perf(X)}$ by Theorem~\ref{thm:main} and
Proposition~\ref{prop:occur}, which gives \textup{(a)}. Part \textup{(c)} is proved in
Section~\ref{sec:marked}. \qed

\medskip
For a smooth projective variety $X$ with trivial canonical bundle, the homotopy abelianity of
the dg Lie algebra governing the deformations of $X$ is the Bogomolov--Tian--Todorov theorem;
see \cite{Iwa22} for references.

\section{Deformations with marked objects}\label{sec:marked}

In this section, $\cC$ is a connected $2$-Calabi--Yau category, and $b=\dim\HH^2(\cC)$. The goal
is to construct deformations of $\cC$ over the infinitesimal neighborhoods of the origin of a
formal disc, together with deformations of finitely many given objects
(Theorem~\ref{thm:marked}); for the empty set of objects, this is
Theorem~\ref{thm:formal}\textup{(c)}.

\begin{theorem}\label{thm:marked}
Let $E_1,\dots,E_r$ be simple objects of $\cC$ whose classes in $N(\cC)_\QQ$ are linearly
independent, and let $V$ be the kernel of the map
$e\colon\HH^2(\cC)\to\bigoplus_{j=1}^r\Ext^2(E_j,E_j)$, $\gamma\mapsto(\gamma_{E_j})_j$. Then
$\dim V=b-r$. Moreover, for $R\coloneqq\CC[[t_1,\dots,t_{b-r}]]$ with maximal ideal $\fm$ and
$R_k\coloneqq R/\fm^{k+1}$, there are a compatible system $(\cC_k)_{k\ge0}$ of $2$-Calabi--Yau
categories over $R_k$ with $\cC_0=\cC$ and compatible objects $E_{j,k}\in\cC_k$ with
$E_{j,0}=E_j$, such that the Kodaira--Spencer map $(\fm/\fm^2)^\vee\to\HH^2(\cC)$ of $\cC_1$ is
injective with image $V$.
\end{theorem}

The proof is given at the end of this section. Here and below, a \emph{compatible system}
consists of $R_k$-linear categories $\cC_k$ with equivalences
$\cC_{k+1}\otimes_{R_{k+1}}R_k\simeq\cC_k$, and the Kodaira--Spencer map of $\cC_1$ is defined by the
class of \cite[Lemma~4.6]{Per22}.

\begin{lemma}\label{lem:evaluation}
In the situation of Theorem~\ref{thm:marked}, the map $e$ is surjective.
\end{lemma}
\begin{proof}
For $F\in\cC$ we have $\chi(F,E_j)=\pair{\ch(F)}{\ch(E_j)}$ for the pairing of \cite{Shk13}. Since
the classes $[E_j]\in N(\cC)_\QQ$ are linearly independent, there are $F_1,\dots,F_r\in\cC$ with
$\det(\chi(F_i,E_j))\ne0$, so the classes $\ch(E_j)\in\HH_0(\cC)$ are linearly independent. Write
$\ch(E_j)=a_j\cap\eta$ with $a_j\in\HH^2(\cC)$. By \eqref{eq:cap},
$\Tr_{E_j}(\gamma_{E_j})=\gamma\cap\ch(E_j)=(\gamma a_j)\cap\eta$ for $\gamma\in\HH^2(\cC)$. The maps
$\Tr_{E_j}\colon\Ext^2(E_j,E_j)\to\HH_{-2}(\cC)$ are isomorphisms by \eqref{eq:serretrace}, and the
product $\HH^2(\cC)\times\HH^2(\cC)\to\HH^4(\cC)\cong\CC$ is a perfect pairing by Serre duality in
$\Perf(\cC^\env)$. Hence the linear forms $\gamma\mapsto\gamma a_j$ on $\HH^2(\cC)$ are linearly
independent, and $e$ is surjective.
\end{proof}

\begin{notation}\label{not:model}
Let $G$ be a classical generator of $\cC$, and let $\cA$ be a strictly unital minimal
$A_\infty$-category with objects $G,E_1,\dots,E_r$ which is quasi-equivalent to the full dg
subcategory of $\cC$ on these objects. Let $\fg\coloneqq C^\bullet(\cA)[1]$ be the dg Lie algebra
of normalized Hochschild cochains of $\cA$, including the cochains of arity zero, with the
Gerstenhaber bracket, and let $\fh\subset\fg$ be the subspace of the cochains whose component of
arity zero at each object $E_j$ vanishes.
\end{notation}

\begin{lemma}\label{lem:subalgebra}
\begin{enumerate}
\item $\fh$ is a dg Lie subalgebra of $\fg$, and $\fg/\fh=\bigoplus_j\Ext^\bullet(E_j,E_j)[1]$ with
zero differential.
\item The map $H^1(\fg)\to H^1(\fg/\fh)$ is the map $e$. In particular, the image of
$H^1(\fh)\to H^1(\fg)=\HH^2(\cC)$ is $V$, and $H^2(\fh)\to H^2(\fg)$ is injective.
\item There is a Maurer--Cartan element $\vartheta$ of the pro-nilpotent dg Lie algebra
$\varprojlim_k\fh\otimes\fm/\fm^{k+1}$ whose class in $H^1(\fh)\otimes\fm/\fm^2$ maps to an
isomorphism $(\fm/\fm^2)^\vee\to V$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} The component of arity zero of the bracket $[\varphi,\psi]$ at an object $X$ is
$\varphi_1(\psi_{0,X})\pm\psi_1(\varphi_{0,X})$, where the indices denote the arity, and the
differential of $\fg$ is the bracket with the $A_\infty$-structure of $\cA$, which has no
components of arity $0$ and $1$.

\textup{(b)} The characteristic morphism $\HH^\bullet(\cC)\to\Ext^\bullet(E_j,E_j)$ is induced by the
projection of a cochain to its component of arity zero at $E_j$. The other statements follow
from the long exact cohomology sequence and Lemma~\ref{lem:evaluation}.

\textup{(c)} Choose cocycles $\vartheta_1,\dots,\vartheta_{b-r}\in\fh^1$ whose classes map to a
basis of $V$, and put $\vartheta^{(1)}\coloneqq\sum_it_i\vartheta_i$. Suppose that
$\vartheta^{(k)}$ is a Maurer--Cartan element of $\fh\otimes\fm/\fm^{k+1}$ lifting
$\vartheta^{(k-1)}$. The obstruction to lifting $\vartheta^{(k)}$ to a Maurer--Cartan element of
$\fh\otimes\fm/\fm^{k+2}$ is a class in $H^2(\fh)\otimes\fm^{k+1}/\fm^{k+2}$, whose image in
$H^2(\fg)\otimes\fm^{k+1}/\fm^{k+2}$ is the obstruction for $\fg$. The latter vanishes, because
$\fg$ is homotopy abelian by the proof of Theorem~\ref{thm:formal}\textup{(a)} and the
obstruction depends only on the gauge equivalence class. By \textup{(b)}, $\vartheta^{(k)}$
lifts to $\vartheta^{(k+1)}$.
\end{proof}

By Lemma~\ref{lem:subalgebra}\textup{(c)}, $\vartheta$ defines a strictly unital curved
$A_\infty$-structure $\mu^\vartheta$ on $\cA_R\coloneqq\cA\,\widehat\otimes\,R$ which reduces to the
structure of $\cA$ modulo $\fm$ and whose curvature vanishes at the objects $E_j$.

\begin{lemma}\label{lem:curvature}
There is a twisted object $H=(G^{\oplus N},\delta_H)$ over $(\cA_R,\mu^\vartheta)$, where
$G^{\oplus N}$ denotes a finite direct sum of shifts of $G$, with the following properties.
\begin{enumerate}
\item The curvature of $H$ vanishes, so that the objects $H,E_1,\dots,E_r$ form an
$A_\infty$-category $\cA'_R$ over $R$ whose morphism spaces are free graded $R$-modules of
finite rank.
\item The object $H\otimes_R\CC$ of $\cC$ is a classical generator of $\cC$.
\item The class of the first-order deformation $\cA'_R\otimes_RR_1$ of $\cA'_R\otimes_R\CC$ in
direction $\partial\in(\fm/\fm^2)^\vee$ is the image of $\pair{[\vartheta^{(1)}]}{\partial}\in V$
under the isomorphism $\HH^2(\cA)\cong\HH^2(\cA'_R\otimes_R\CC)$ of Morita invariance.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $d\coloneqq b-r$, $H_0\coloneqq G$ and $I_i\coloneqq(t_{i+1},\dots,t_d)\subset R$ for
$0\le i\le d$. We construct twisted objects $H_i$ over $(\cA_R,\mu^\vartheta)$ whose curvature
vanishes modulo $I_i$. Suppose that $H_{i-1}$ is constructed. Its curvature modulo $I_i$ is
$t_ic_i$ for an endomorphism $c_i$ of degree $2$ of $H_{i-1}\otimes_RR/I_i$, and
$\mu_1(c_i)=0$ modulo $I_i$ by the $A_\infty$-relation $\mu_1(\mu_0)=0$, since $t_i$ is a
nonzerodivisor on $R/I_i$. Let $\tilde c_i$ be a lift of $c_i$ to $R$, and let $H_i$ be the
twisted object $H_{i-1}\oplus H_{i-1}[-1]$ with the connection
$\delta_i\coloneqq\bigl(\begin{smallmatrix}0&\tilde c_i\\-t_i&0\end{smallmatrix}\bigr)$, as in
\cite[Proposition~2.20]{LVdB15}. The curvature of $H_i$ is
$\mu_0+\mu_1(\delta_i)+\mu_2(\delta_i,\delta_i)$, because the terms $\mu_k(\delta_i,\dots,\delta_i)$ with
$k\ge3$ contain an entry which is a multiple of an identity morphism and vanish by strict
unitality. Modulo $I_i$, we have $\mu_1(\delta_i)=0$, and $\mu_2(\delta_i,\delta_i)$ is the diagonal
matrix with entries $-t_ic_i$, which cancels the curvature $t_ic_i$ of the two summands. The
sums defining the twisted structure converge $\fm$-adically, because $\delta_i$ is strictly upper
triangular modulo $\fm$. This gives \textup{(a)} for $H\coloneqq H_d$.

\textup{(b)} The object $H_i\otimes_R\CC$ is a shift of the cone of the morphism
$c_i(0)\colon H_{i-1}\otimes_R\CC\to H_{i-1}\otimes_R\CC[2]$. Since $\cC$ is proper, $c_i(0)^N=0$ for
$N\gg0$, so $H_{i-1}\otimes_R\CC$ is a direct summand of the cone of $c_i(0)^N$, which lies in the
thick subcategory generated by the cone of $c_i(0)$.

\textup{(c)} The derivative in direction $\partial$ of the twisted structure maps of $\cA'_R$ is
the sum of the extension of the cocycle $\pair{\vartheta^{(1)}}{\partial}$ to the twisted objects
and of the Hochschild coboundary of the cochain of arity zero given by the derivative of
$\delta_H$.
\end{proof}

The removal of curvature by twisted objects of this form is due to Lowen and Van den Bergh
\cite{LVdB15}, who treat deformations over $\CC[[t]]$.

\begin{proof}[Proof of Theorem~\ref{thm:marked}]
We have $\dim V=b-r$ by Lemma~\ref{lem:evaluation}. Let $\cA'_R$ be as in
Lemma~\ref{lem:curvature}, put $B_k\coloneqq\cA'_R\otimes_RR_k$ and $\cC_k\coloneqq\Perf(B_k)$, and let
$E_{j,k}\in\cC_k$ be the object $E_j$ of $B_k$. Then $\cC_0\simeq\cC$ by
Lemma~\ref{lem:curvature}\textup{(b)}, the system $(\cC_k)$ is compatible, and the statement on
the Kodaira--Spencer map follows from Lemma~\ref{lem:curvature}\textup{(c)} and
Lemma~\ref{lem:subalgebra}\textup{(c)}.

The category $\cC_k$ is proper over $R_k$ by Lemma~\ref{lem:curvature}\textup{(a)}. Let
$B_k^\env$ be the enveloping category of $B_k$ over $R_k$. For a $B_k^\env$-module $Y$ which is
annihilated by $\fm$, we have
$\RHom_{B_k^\env}(B_k,Y)\cong\RHom_{B_0^\env}(B_0,Y)$, because $B_k$ is flat over $R_k$. Since
$B_0$ is smooth, this functor commutes with direct sums. Every $B_k^\env$-module $Y$ has a
finite filtration with subquotients $Y\otimes^{\mathbf L}_{R_k}\fm^l/\fm^{l+1}$, so
$\RHom_{B_k^\env}(B_k,-)$ commutes with direct sums, and $B_k$ is smooth over $R_k$. By
\cite[Theorem~3.5]{Per22}, the $R_k$-modules $\HH_2(\cC_k/R_k)$ are free of rank one and compatible
with base change, so $\eta$ lifts to compatible generators $\eta_k$ of $\HH_2(\cC_k/R_k)$. The
morphism from the inverse dualizing bimodule of $B_k$ to $B_k[-2]$ defined by $\eta_k$ is an
isomorphism modulo $\fm$, hence an isomorphism by the same filtration. Therefore $\cC_k$ is
$2$-Calabi--Yau over $R_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formal}\textup{(c)}]
This is Theorem~\ref{thm:marked} for $r=0$.
\end{proof}

\section{Recognition of surfaces}\label{sec:recogn}

In this section, we prove Theorems~\ref{thm:classes} and~\ref{thm:global}. The main steps are a
characterization of the categories $\Perf(X,\alpha)$ of twisted K3 and abelian surfaces among
the categories of Theorem~\ref{thm:main} (Proposition~\ref{prop:min}), the construction of a
simple object $E$ with $\chi(E,E)=0$ from a semistable object
(Lemma~\ref{lem:phasegraph}), and the deformation of a twisted surface to an untwisted one
(Proposition~\ref{prop:untwist}).

\subsection{Simple objects with two-dimensional deformation space}
\begin{lemma}\label{lem:mukai}
Let $\cC$ be a connected $2$-Calabi--Yau category with a locally finite stability condition
$\sigma=(Z,\cP)$, let $E\in\cC$, and let $S$ be a $\sigma$-stable factor of a Harder--Narasimhan
factor of $E$. Then $\ext^1(S,S)\le\ext^1(E,E)$.
\end{lemma}
\begin{proof}
By \cite[Lemma~2.7]{HMS08}, we have $\ext^1(B,B)\ge\ext^1(A,A)+\ext^1(D,D)$ for every exact
triangle $A\to B\to D$ with $\Ext^i(A,D)=0$ for $i\le0$ and $\Ext^i(D,D)=0$ for $i<0$. Applying
this to the Harder--Narasimhan filtration of $E$, we may assume $E\in\cP(\phi)$. Let $T\subset E$
be a $\sigma$-stable subobject and $A\subset E$ the maximal subobject all of whose stable
factors are isomorphic to $T$, of length $k$ say. Then $\Hom(A,E/A)=0$, so
$\ext^1(E,E)\ge\ext^1(A,A)+\ext^1(E/A,E/A)$. Moreover,
$\ext^1(A,A)=2\hom^0(A,A)-k^2\chi(T,T)\ge\ext^1(T,T)$: this is clear if
$\chi(T,T)\le0$, and otherwise $\ext^1(T,T)=0$ by \eqref{eq:tangent}. The lemma follows by
induction on the length of $E$.
\end{proof}

\begin{definition}\label{def:dC}
For $\cC$ as in Theorem~\ref{thm:main}, let $d(\cC)$ be the minimum of the numbers
$\ext^1(E,E)>0$ for the simple objects $E$ of $\cC$; it exists by Corollary~\ref{cor:nonrigid}.
\end{definition}

\begin{proposition}\label{prop:min}
Let $\cC$ be as in Theorem~\ref{thm:main}.
\begin{enumerate}
\item For every locally finite stability condition $\sigma$ on $\cC$, there is a
$\sigma$-stable object $S$ with $\ext^1(S,S)=d(\cC)$.
\item $d(\cC)=2$ if and only if $\cC\simeq\Perf(X,\alpha)$ for a projective surface $X$ which is a
K3 surface or an abelian surface and a class $\alpha\in\Br(X)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} Let $E$ be a simple object with $\ext^1(E,E)=d(\cC)$, and let $\cW$ over $T$ be as in
Proposition~\ref{prop:uncount}. If all $\sigma$-stable factors of the Harder--Narasimhan factors
of all objects $\cW_t$ were rigid, the classes $[\cW_t]$ would lie in a countable subgroup of
$K_0(\cC)$ by Lemma~\ref{lem:rigid}. Hence there are $t\in T(\CC)$ and such a factor $S$ of
$\cW_t$ with $\ext^1(S,S)>0$, and $\ext^1(S,S)\le\ext^1(\cW_t,\cW_t)=d(\cC)$ by
Lemma~\ref{lem:mukai}. Since $S$ is simple, $\ext^1(S,S)=d(\cC)$.

\textup{(b)} If $d(\cC)=2$, let $\tau$ be as in Theorem~\ref{thm:allstable}. By \textup{(a)},
there is a $\tau$-stable object $E$ with $\ext^1(E,E)=2$, that is, $\chi(E,E)=0$. By
Proposition~\ref{prop:produce}, there is a simple family $(M,\alpha,\cU)$ in $\cC$ of dimension
$2$, and $\cC\simeq\Perf(M,\alpha^{-1})$ by Lemma~\ref{lem:surface}. Conversely, a twisted skyscraper
sheaf $k_x$ on a surface $X$ is a simple object of $\Perf(X,\alpha)$ with $\ext^1(k_x,k_x)=2$, and
$d(\cC)\ge2$ by \eqref{eq:tangent}.
\end{proof}

For K3 surfaces, the inequality of Lemma~\ref{lem:mukai} is \cite[Proposition~2.9]{HMS08}.

\subsection{Semistable objects orthogonal to their stable factors}
\begin{lemma}\label{lem:phasegraph}
Let $\cC$ be a connected $2$-Calabi--Yau category with a locally finite stability condition
$\sigma=(Z,\cP)$, and let $0\ne P\in\cP(\phi)$ be such that $\chi(P,S)=0$ for every
$\sigma$-stable factor $S$ of $P$. Then there is a simple object $E\in\cP(\phi)$ with
$\chi(E,E)=0$.
\end{lemma}
\begin{proof}
Let $(S_i)_{i\in I}$ be the pairwise non-isomorphic stable factors of $P$, with multiplicities
$d_i>0$, and put $m_{ij}\coloneqq\ext^1(S_i,S_j)=m_{ji}$ for $i\ne j$. Then $\chi(S_i,S_j)=-m_{ij}$
for $i\ne j$, and the assumption reads
\begin{equation}\label{eq:harmonic}
\chi(S_i,S_i)\,d_i=\sum_{j\ne i}m_{ij}d_j\quad\text{for all }i\in I.
\end{equation}
Consider the graph with vertex set $I$ and $m_{ij}$ edges between $i$ and $j$. If $i$ is an
isolated vertex, then $\chi(S_i,S_i)=0$ and we take $E\coloneqq S_i$. Otherwise, we replace $I$
by a connected component and divide $d$ by the greatest common divisor of its entries; then
\eqref{eq:harmonic} still holds, and $\chi(S_i,S_i)=2$ for all $i$ by \eqref{eq:tangent}. Put
$q(x)\coloneqq\sum_ix_i^2-\sum_{i<j}m_{ij}x_ix_j$. By \eqref{eq:harmonic},
$q(x)=\frac12\sum_{i<j}m_{ij}d_id_j(x_i/d_i-x_j/d_j)^2$, so $q$ is positive semidefinite with
radical $\RR d$, and $q(b)+q(d-b)>0=q(d)$ for all $b\in\ZZ^I$ with $0\le b\le d$ and
$b\notin\{0,d\}$.

If the graph is bipartite, Lemmas~\ref{lem:quiver} and~\ref{lem:extquiver} give an object
$E\in\cP(\phi)$ with $\End(E)=\CC$ and $[E]=\sum_id_i[S_i]$, so $E$ is simple and
$\chi(E,E)=2q(d)=0$. Otherwise, let $I'\subset I$ be the vertex set of a cycle of odd length.
Taking the sum of the equations \eqref{eq:harmonic} over $i\in I'$, we see that every vertex of
$I'$ is joined by exactly one edge to each of its two neighbors in the cycle and by no edge to
any other vertex. Hence $I'=I$, the graph is this cycle, and $d_i=1$ for all $i$. Fix
$0\in I$. The graph on $I\smallsetminus\{0\}$ is a path, so by Lemma~\ref{lem:extquiver} for a
representation with all arrows nonzero there is $B\in\cP(\phi)$ with $\End(B)=\CC$ and
$[B]=\sum_{i\ne0}[S_i]$. Then $\chi(B,B)=2$, $\Hom(S_0,B)=0=\Hom(B,S_0)$ and
$\chi(S_0,B)=-2$, so there is a nonsplit extension $0\to B\to E\to S_0\to0$ in $\cP(\phi)$. Every
endomorphism of $E$ induces scalars on $B$ and on $S_0$ which coincide because the extension
is nonsplit, so $\End(E)=\CC$, and $\chi(E,E)=\chi(B,B)+2\chi(S_0,B)+\chi(S_0,S_0)=0$.
\end{proof}

\subsection{Twisted surfaces}
\begin{proposition}\label{prop:untwist}
\begin{enumerate}
\item For every projective K3 surface (resp.\ abelian surface) $X$ and every $\alpha\in\Br(X)$,
the dg category $\Perf(X,\alpha)$ is deformation equivalent to $\Perf(X')$ for a projective K3
surface (resp.\ an abelian surface) $X'$.
\item For any two projective K3 surfaces (resp.\ abelian surfaces) $X$ and $X'$, the dg
categories $\Perf(X)$ and $\Perf(X')$ are deformation equivalent.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} Put $\Lambda\coloneqq H^2(X,\ZZ)$ with the intersection form, of signature $(3,19)$
(resp.\ $(3,3)$), let $h\in\Lambda$ be a primitive ample class, and let $N\ge1$ with $N\alpha=0$.
Since $H^3(X,\ZZ)$ is torsion-free, there is $B\in\Lambda$ whose image under
$\Lambda\to H^2(X,\mu_N)\to\Br(X)$ is $\alpha$. Let $P\subset h^\perp_\RR$ be the positive definite
plane spanned by the real and imaginary parts of a generator of $H^{2,0}(X)$. By the local
Torelli theorem for polarized K3 surfaces \cite[Chapter~6]{Huy16} (resp.\ for polarized abelian
surfaces, where a class $x\in h^\perp_\CC$ with $(x,x)=0$ near $H^{2,0}(X)$ is decomposable in
$\bigwedge^2H^1(X,\CC)$ and determines the subspace $H^{1,0}$), there is a smooth projective
family $\cX\to T$ of polarized surfaces over a smooth connected variety $T$ with a fiber
$\cX_0=X$ such that every positive definite plane in $h^\perp_\RR$ close to $P$ is the plane of a
fiber $\cX_t$, with respect to the parallel transport along a path in a neighborhood of $0$.
After replacing $T$ by an \'etale neighborhood of $0$, the image of $B$ in $H^2(X,\mu_N)$ is
the restriction of a class in $H^2(\cX,\mu_N)$, which defines a smooth proper $T$-linear
category with fibers $\Perf(\cX_t,\alpha_t)$ \cite[Section~4]{HP24}, where $\alpha_t$ is the
image of the parallel transport of $B$.

Choose $w\in h^\perp_\RR\cap P^\perp$ with $(w,w)<0$ and classes $B_k\in B+N\Lambda$ with
$k^{-1}B_k\to w$ for $k\to\infty$, and let $B_k'$ be the orthogonal projection of $B_k$ to
$h^\perp_\RR$. Then $k^{-1}B'_k\to w$, so the orthogonal projections $P_k$ of $P$ to
$(B'_k)^\perp\cap h^\perp_\RR$ are positive definite planes converging to $P$. For $k\gg0$, there
is $t_k\in T(\CC)$ with plane $P_k$; then $B_k$ is orthogonal to $H^{2,0}(\cX_{t_k})$, so $B_k$ is
the class of a line bundle on $\cX_{t_k}$ and $\alpha_{t_k}=0$ by the Kummer sequence.

\textup{(b)} For abelian surfaces, the polarized abelian surfaces of a given type with a level
structure are the fibers of a smooth projective family over a connected variety
\cite[Chapter~8]{BL04}, and the product $C\times C$ of an elliptic curve $C$ with itself carries
polarizations of all types $(1,d)$. For K3 surfaces, the primitively polarized K3 surfaces of
degree $2d$ are the fibers of a smooth projective family over a connected variety
\cite[Chapters~5 and~6]{Huy16}. Hence it suffices to show that for all $d,e\ge1$ there is a
projective K3 surface $X_0$ with primitive ample classes of degrees $2d$ and $2e$.

Fix an integer $m>2\max(d,e)+2$, and let $N_0=\ZZ h\oplus\ZZ h'$ be the lattice with
$(h,h)=2d$, $(h',h')=2e$ and $(h,h')=m$. It is even of signature $(1,1)$, so there is a projective
K3 surface $X_0$ with $\NS(X_0)\cong N_0$ \cite[Chapter~14, Corollary~3.1]{Huy16}. We claim that
there is no $\delta\in N_0$ with $(\delta,\delta)=-2$ and $(\delta,h)\le0\le(\delta,h')$. Let
$\delta=xh+yh'$ be such a class. If $xy\ge0$, then $(\delta,h)=2dx+my$ and
$(\delta,h')=mx+2ey$ have the same sign as $x$ and $y$, so $\delta=0$. If $x<0<y$, then
$my\le2d|x|$ and $m|x|\le2ey$, which contradicts $m^2>4de$. Hence $x>0>y$, and
$2=x|(\delta,h)|+|y|(\delta,h')$. If $(\delta,h)<0<(\delta,h')$, then $x=|y|=1$ and
$m=2d+1=2e+1$, which is excluded. If $(\delta,h)=0$, then $2dx=m|y|$ and
$2=y^2(m^2-4de)/(2d)>2y^2$, and similarly if $(\delta,h')=0$. This proves the claim. By the
description of the ample cone of $X_0$ as a chamber of the positive cone
\cite[Chapter~8]{Huy16}, there is an isometry $g$ of $N_0$, generated by $-1$ and the
reflections in the classes $\delta$ with $(\delta,\delta)=-2$, such that $g(h)$ and $g(h')$ are
ample.
\end{proof}

The argument for \textup{(a)} is a variant of the proof of the density of the Noether--Lefschetz
locus in families of K3 surfaces; see \cite[Chapter~6]{Huy16}.

\subsection{Proofs of Theorems~\ref{thm:classes} and~\ref{thm:global}}
\begin{proof}[Proof of Theorem~\ref{thm:classes}]
\textup{(a)} and \textup{(b)} follow from Proposition~\ref{prop:untwist}. For \textup{(c)},
let $\cC_T$ be a smooth proper $T$-linear category over a connected complex variety $T$. By
\cite[Theorem~3.5]{Per22}, the number $h_0(\cC_t)$ is independent of $t\in T(\CC)$, and
$\dim\HH^2(\cC)=h_0(\cC)$ for a connected $2$-Calabi--Yau category $\cC$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
The last statement is Proposition~\ref{prop:min}\textup{(b)}.

\textup{(a)}$\Rightarrow$\textup{(b)}: Take $\cC'\coloneqq\Perf(X)$, which satisfies the
assumptions of Theorem~\ref{thm:main} by Proposition~\ref{prop:occur}, and $E\coloneqq k_x$ for a
point $x\in X(\CC)$.

\textup{(b)}$\Rightarrow$\textup{(a)}: By Proposition~\ref{prop:min}\textup{(b)},
$\cC'\simeq\Perf(X',\alpha')$ for a projective K3 or abelian surface $X'$, and
$\Perf(X',\alpha')$ is deformation equivalent to $\Perf(X)$ for a surface $X$ as in
\textup{(a)} by Proposition~\ref{prop:untwist}\textup{(a)}.

\textup{(b)}$\Rightarrow$\textup{(c)}: Let $\sigma'=(Z',\cP')$ be a locally finite stability
condition on $\cC'$. Since $d(\cC')=2$, Proposition~\ref{prop:min}\textup{(a)} gives a
$\sigma'$-stable object $P$ with $\chi(P,P)=0$.

\textup{(c)}$\Rightarrow$\textup{(b)}: By Lemma~\ref{lem:phasegraph}, there is a simple object $E$
of $\cC'$ with $\chi(E,E)=0$, that is, $\ext^1(E,E)=2$.
\end{proof}

\section{Algebraization}\label{sec:effect}

In this section, we give a criterion for a compatible system of categories over the infinitesimal
neighborhoods of the origin of a formal disc to be induced by a smooth proper category over a
complex variety (Lemma~\ref{lem:spread}). It is applied in Section~\ref{sec:K3} to the systems of
Theorem~\ref{thm:marked}.

\begin{lemma}\label{lem:spread}
Let $R\coloneqq\CC[[t_1,\dots,t_d]]$ with maximal ideal $\fm$, $R_k\coloneqq R/\fm^{k+1}$, and let
$(\cC_k)_{k\ge0}$ be a compatible system of smooth proper $R_k$-linear categories such that
$\cC_0$ is a connected $2$-Calabi--Yau category. Let $\cD_R$ be a smooth proper $R$-linear
category and $\cD_k\coloneqq\cD_R\otimes_RR_k$. Assume that there are compatible systems of
$R_k$-linear functors $j_k\colon\cC_k\to\cD_k$ and $p_k\colon\cD_k\to\cC_k$ and of morphisms
$\iota_k\colon\id_{\cC_k}\to p_kj_k$ and $\pi_k\colon p_kj_k\to\id_{\cC_k}$ with
$\pi_k\iota_k=\id$. Then:
\begin{enumerate}
\item There are a smooth connected affine complex variety $S$, a point $o\in S(\CC)$, a morphism
$\psi\colon\Spec R\to S$ mapping the closed point to $o$, and a smooth proper $S$-linear
category $\cC_S$ whose fibers are connected $2$-Calabi--Yau categories, with compatible
equivalences $\cC_S\otimes_SR_k\simeq\cC_k$.
\item Assume that $\cD_R=\Perf(\cX_R,\alpha_R)$ for a smooth projective morphism
$\cX_R\to\Spec R$, a relatively ample line bundle $\cH_R$ on $\cX_R$ and a class
$\alpha_R\in H^2(\cX_R,\mu_N)$. Then, in \textup{(a)}, there are a smooth projective morphism
$\cX_S\to S$, a relatively ample line bundle $\cH_S$ on $\cX_S$, a class
$\alpha_S\in H^2(\cX_S,\mu_N)$ and $S$-linear functors
$j_S\colon\cC_S\to\Perf(\cX_S,\alpha_S)$ and $p_S\colon\Perf(\cX_S,\alpha_S)\to\cC_S$ whose pullbacks under
$\psi$ induce $\cX_R$, $\cH_R$, $\alpha_R$ and the systems $(j_k)$ and $(p_k)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1.} Let $W$ be a classical generator of $\cD_R$ with reductions $W_k\in\cD_k$, and let
$j_k^L$ be the left adjoint of $j_k$. Every $X\in\cC_k$ is a direct summand of $p_kj_kX$, so
$p_kW_k$ is a classical generator of $\cC_k$. Put
$F_k\coloneqq p_kW_k\oplus j_k^LW_k$ and $A_k\coloneqq\RHom(F_k,F_k)$, so that
$\cC_k\simeq\Perf(A_k)$ compatibly. Since $\Perf(R)\simeq\varprojlim_k\Perf(R_k)$ as symmetric
monoidal categories \cite[Lemma~4.2]{Bha16}, there is a dg algebra $A$ over $R$, perfect as a complex of $R$-modules,
with compatible isomorphisms $A\otimes_RR_k\cong A_k$, and the category of the $A$-modules (resp.\
$A^\env$-modules) which are perfect over $R$ is equivalent to the category of the compatible
systems of $A_k$-modules (resp.\ $A_k^\env$-modules) which are perfect over $R_k$. Under this
equivalence, the perfect $A^\env$-modules correspond to the systems in the thick subcategory
generated by $(A_k^\env)_k$.

\emph{Step 2.} We claim that $A$ is smooth over $R$. Since $\cD_R$ is smooth, the identity
functor of $\cD_R$ lies in the thick subcategory of the category of $R$-linear endofunctors of
$\cD_R$ generated by the functor $X\mapsto\RHom(W,X)\otimes W$. Composing with $p_k$ and $j_k$, we see
that the system $(p_kj_k)_k$ lies in the thick subcategory generated by the system of functors
$X\mapsto\RHom(j_k^LW_k,X)\otimes p_kW_k$, whose bimodules are direct summands of $A_k^\env$ because
$j_k^LW_k$ and $p_kW_k$ are direct summands of $F_k$. The system $(\id_{\cC_k})_k$ is a direct
summand of $(p_kj_k)_k$ by assumption. By Step~1, the diagonal bimodule $A$ is perfect over
$A^\env$. Moreover, every $A$-module $X$ which is perfect over $R$ is perfect over $A$, because
$X\cong A\otimes_AX$ lies in the thick subcategory generated by $A\otimes_RX$.

\emph{Step 3.} Since $R$ is a regular local ring containing $\CC$, it is a filtered colimit of
smooth $\CC$-algebras $R_\lambda$ of finite type by Popescu's theorem
\cite[Tag~07GC]{Sta}. By \cite{Toe08}, there are an index $\lambda$ and a smooth proper dg
algebra $A_\lambda$ over $R_\lambda$ with $A_\lambda\otimes_{R_\lambda}R\simeq A$. Let $S$ be the
connected component of $\Spec R_\lambda$ containing the image $o$ of the closed point of
$\Spec R$, and $\cC_S\coloneqq\Perf(A_\lambda)$. By \cite[Theorem~3.5]{Per22}, $\HH_2(\cC_S/S)$ is a
line bundle near $o$; after shrinking $S$, a generator of it defines a morphism from the inverse
dualizing bimodule of $\cC_S$ to $\cC_S[-2]$ which is an isomorphism, since it is one at $o$.
Then the fibers $\cC_s$ are $2$-Calabi--Yau categories with $\HH^0(\cC_s)\cong\HH_2(\cC_s)\cong\CC$.
This proves \textup{(a)}.

\emph{Step 4.} In the situation of \textup{(b)}, the scheme $\cX_R$, the line bundle $\cH_R$ and
the class $\alpha_R$ are defined over $R_\lambda$ for $\lambda\gg0$, by the finite presentation of
these data. The functors $j_k$ and $p_k$ are given by compatible systems of perfect modules
over $A_k^\op\otimes_{R_k}D_k$ and $D_k^\op\otimes_{R_k}A_k$ for a smooth proper dg algebra $D$ over
$R$ with $\cD_R\simeq\Perf(D)$. By the argument of Step~2, these systems are induced by perfect
modules over $A^\op\otimes_RD$ and $D^\op\otimes_RA$, which are defined over $R_\lambda$ for
$\lambda\gg0$.
\end{proof}

Step~2 follows the usual proof that a direct summand of a smooth proper category is smooth; the
descent in Step~3 is the method of \cite{Toe08}.

\section{Projective moduli spaces and numerical classes}\label{sec:K3}

In this section, $\cC$ is a connected $2$-Calabi--Yau category with $\HH^1(\cC)=0$, and
$(M,\alpha,\cU)$ is a simple family of dimension $2n\ge4$ in $\cC$ such that $M$ is projective.
Then $b=22$ and $b_2(M)=23$ by Theorem~\ref{thm:b2}, and we use the notation of
Sections~\ref{sec:moduli}--\ref{sec:moments}. The goal is to prove
Theorem~\ref{thm:K3}\textup{(a)}: we compute the numerical Grothendieck group of $\cC$ in terms
of $M$ (Proposition~\ref{prop:rankident}), we deform $\cC$ together with the polarized variety
$M$ (Proposition~\ref{prop:algebraic}), and we choose a fiber of this deformation with rational
periods.

\subsection{The numerical Grothendieck group}
\begin{proposition}\label{prop:rankident}
Put $V_M\coloneqq H^2(M,\QQ)\cap H^{1,1}(M)$. There is an isometry
$(N(\cC)_\QQ,-\chi)\cong\langle2n-2\rangle\oplus(V_M,q_M)$. In particular,
$\rk N(\cC)=1+\dim V_M$.
\end{proposition}
\begin{proof}
\emph{Step 1.} We show that $q_M|_{V_M}$ is nondegenerate. Since $M$ is projective, the Hodge
structure $H^2(M,\QQ)$ is polarizable, so $H^2(M,\QQ)=V_M\oplus V'$ for a Hodge substructure $V'$.
By Proposition~\ref{prop:form}\textup{(b)}, $q_M$ is a morphism of Hodge structures
$H^2(M,\QQ)^{\otimes2}\to\QQ(-2)$, so $\xi\mapsto q_M(\xi,-)$ is a morphism from $V'$ to a Hodge
structure of type $(1,1)$. Its image is isomorphic to a Hodge substructure of $V'$ of type
$(1,1)$, which is zero. Hence $q_M(V',V_M)=0$, and the claim follows from
Proposition~\ref{prop:form}\textup{(a)}.

\emph{Step 2.} We show that $\rk N(\cC)\le1+\dim V_M$. By the proof of
Proposition~\ref{prop:K3case}, $\rk(\ch(\cE)^{[0]})=b=h_0(\cC)$, so $(\Phi_Y^L)_*$ is injective on
$\HH_0(\cC)$ by Lemma~\ref{lem:rank}\textup{(b)}. By \cite[Theorem~1.2]{MS09} and
\eqref{eq:unorm}, the image of $(\Phi_Y^L)_*$ in $H^*(Y,\CC)$ is the left coefficient space of
$\ch(\cK_Y)\sqrt{\td(Y\times Y)}$, which is $\varrho\cdot f^*(\epsilon(\Theta))$, where $\epsilon$ is
the involution of Lemma~\ref{lem:uformula} and
$\varrho\coloneqq f^*\exp(-\ell_1/(2n-2))\ch(\cL)^{-1}\sqrt{\td(Y)}$. For $A\in\cC$, the class
$\varrho^{-1}\ch(\Phi_Y^LA)\sqrt{\td(Y)}$ is rational of type $\bigoplus_pH^{p,p}(Y)$, hence equal to
$f^*(w_A)$ for a unique $w_A\in\epsilon(\Theta)\cap H^*(M,\QQ)$, and the component
$\psi(A)$ of $w_A$ in $H^0(M,\QQ)\oplus H^2(M,\QQ)$ lies in $\QQ\oplus V_M$. If
$\psi(x)=0$ for $x\in K_0(\cC)_\QQ$, then $w_x=0$ by
Proposition~\ref{prop:K3case}\textup{(c)}, so $(\Phi_Y^L)_*\ch(x)=0$ and $\ch(x)=0$, and then
$\chi(x,-)=0$. Hence $N(\cC)_\QQ$ is a quotient of the image of $\psi$.

\emph{Step 3.} Put $v\coloneqq[\cU_x]\in N(\cC)$ for $x\in M(\CC)$, so that
$\pair vv=2n-2$. Let $g_i\colon C_i\to M$, $i=1,2$, be morphisms from smooth projective curves, and
let $L_i$ be an invertible $g_i^*\alpha^{-1}$-twisted sheaf on $C_i$, which exists since
$\Br(C_i)=0$. Put $A_i\coloneqq\Phi(g_{i*}L_i)$,
$d_i\coloneqq g_i^*\ell_1/(2n-2)+c_1(L_i)\in H^2(C_i,\QQ)$ and
$a_i\coloneqq\int_{C_i}(d_i+\frac12c_1(T_{C_i}))$. Then
\begin{equation}\label{eq:curvechi}
\RHom(A_2,A_1)\cong\RGamma\bigl(C_1\times C_2,(g_1\times g_2)^*\cE\otimes(L_1\boxtimes L_2^{-1})\otimes\pr_2^*\omega_{C_2}\bigr),
\end{equation}
because $A_i$ is the image of $\cO_{C_i}$ under the functor $\Perf(C_i)\to\cC$ with kernel
$(\id\times g_i)^*\cU\otimes L_i$, whose right adjoint has the kernel
$((\id\times g_i)^*\cU\otimes L_i)^\vee\otimes\omega_{C_i}[1]$. Since
$\ch(\cE)=u\cdot(\exp(\ell_1/(2n-2))\boxtimes\exp(-\ell_1/(2n-2)))$ and
$(g_1\times g_2)^*u=2n-2+(g_1\times g_2)^*u_{2,2}$ by \eqref{eq:unorm}, the Riemann--Roch theorem
gives
\begin{equation}\label{eq:curvepair}
\pair v{A_i}=(2n-2)a_i,\qquad
\pair{A_1}{A_2}=(2n-2)a_1a_2-\int_{C_1\times C_2}(g_1\times g_2)^*u_{2,2}.
\end{equation}

\emph{Step 4.} Let $a\in V_M$. The linear form $q_M(a,-)$ on $H^2(M,\QQ)$ is a morphism of Hodge
structures to $\QQ(-1)$, so it is the cup product with a Hodge class in $H^{4n-2}(M,\QQ)$. By the
hard Lefschetz theorem and the Lefschetz theorem on $(1,1)$-classes, there are morphisms
$g_i\colon C_i\to M$ from smooth projective curves and $c_i\in\QQ$ with
$\sum_ic_i\int_{C_i}g_i^*\xi=q_M(a,\xi)$ for all $\xi\in H^2(M,\QQ)$. With $A_i$ and $a_i$ as in
Step~3, put $t_a\coloneqq\sum_ic_i([A_i]-a_iv)\in N(\cC)_\QQ$. By \eqref{eq:curvepair} and
$u_{2,2}=-q_M^\vee$, we get $\pair v{t_a}=0$ and $\pair{t_a}{t_{a'}}=q_M(a,a')$ for $a,a'\in V_M$.
Choosing the curves for the elements of a basis of $V_M$, we obtain an isometric linear map
$\langle2n-2\rangle\oplus(V_M,q_M)\to(N(\cC)_\QQ,\pair{\ }{\ })$, which is injective by Step~1 and
bijective by Step~2.
\end{proof}

For a moduli space $M$ of stable sheaves with Mukai vector $v$ on a K3 surface $X$, the
isometry of Proposition~\ref{prop:rankident} corresponds to the Hodge isometry between
$H^2(M,\ZZ)$ and the orthogonal complement of $v$ in the Mukai lattice of $X$
\cite[Theorem~8.1]{Yos01}.

\subsection{Deformations of the moduli space}
\begin{notation}\label{not:K3setup}
Fix $x_0\in M(\CC)$ and put $E\coloneqq\cU_{x_0}$. Since $\chi(E,E)=2-2n\ne0$, we have $[E]\ne0$ in
$N(\cC)_\QQ$. Let $R=\CC[[t_1,\dots,t_{21}]]$ with maximal ideal $\fm$, $R_k=R/\fm^{k+1}$, and let
$(\cC_k)_{k\ge0}$ and $E_k\in\cC_k$ be as in Theorem~\ref{thm:marked} for $r=1$ and $E_1=E$, so
that the image of the Kodaira--Spencer map of $\cC_1$ is
$V=\ker(\HH^2(\cC)\to\Ext^2(E,E))$. By \cite[Theorem~7.1]{HP24}, the simple objects of $\cC_k$
over $R_k$ have a moduli space, which is an algebraic space locally of finite presentation over
$R_k$, and the stack of these objects is a $\GG_m$-gerbe over it. For $k=0$, the family $\cU$
defines a morphism from $M$ to this space, which is \'etale by
Proposition~\ref{prop:stablefamily} and Definition~\ref{def:family}\textup{(b)} and injective on
$\CC$-points by Definition~\ref{def:family}\textup{(a)}, hence an open immersion. Let $M_k$ be the
open subspace of the moduli space of simple objects of $\cC_k$ over $R_k$ with underlying
topological space $|M|$; then $M_0=M$ and $M_{k+1}\otimes_{R_{k+1}}R_k=M_k$.
\end{notation}

\begin{proposition}\label{prop:relmoduli}
\begin{enumerate}
\item The algebraic space $M_k$ is smooth and proper over $R_k$ for all $k\ge0$.
\item There are compatible classes $\alpha_k\in H^2(M_k,\mu_{2n-2})$ and objects
$\cU_k\in\cC_k\otimes_{R_k}\Perf(M_k,\alpha_k)$ such that $\alpha_0$ maps to $\alpha\in H^2(M,\GG_m)$
and $\cU_0\cong\cU\otimes\cN$ for a line bundle $\cN$ on $M$.
\item The Kodaira--Spencer map $(\fm/\fm^2)^\vee\to H^1(M,T_M)$ of $M_1$ is an isomorphism.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(a)} Assume that $M_k$ is smooth and proper over $R_k$, and put
$I\coloneqq\fm^{k+1}/\fm^{k+2}$. Let $W_k\to M_k$ be an \'etale morphism from an affine scheme
with a family $\cU_{W_k}\in\cC_k\otimes_{R_k}\Perf(W_k)$ inducing it, let $W_{k+1}$ be a smooth
lift of $W_k$ to $R_{k+1}$, and $W_0\coloneqq W_k\otimes_{R_k}\CC$. By \cite[Lemma~4.8]{Per22}, the
obstruction to extending $\cU_{W_k}$ to $\cC_{k+1}\otimes_{R_{k+1}}\Perf(W_{k+1})$ is a class in
$\Ext^2(\cU_{W_0},\cU_{W_0})\otimes I=H^0(W_0,\cO_{W_0})\otimes I$, where we use
$\Tr\colon\cE xt^2_{\pr}(\cU,\cU)\cong\cO_M\otimes\HH_{-2}(\cC)$. These classes are independent
of the choices and compatible with \'etale base change, so they define an element of
$H^0(M,\cO_M)\otimes I=I$. By functoriality, its value at $x_0$ is the obstruction to extending
$E_k$ to $\cC_{k+1}$, which vanishes. Hence $\cU_{W_k}$ extends to a family over $W_{k+1}$, which
defines a morphism $W_{k+1}\to M_{k+1}$ lifting $W_k\to M_k$. Since $W_{k+1}$ is flat over
$R_{k+1}$ and the morphisms $W_0\to M$ form an \'etale covering, the map
$I\otimes\cO_M\to\cO_{M_{k+1}}$ is injective. By the local criterion of flatness, $M_{k+1}$ is flat
over $R_{k+1}$, hence smooth and proper, because $M$ is.

\textup{(b)} Let $\cU_k'$ be a universal object on the $\GG_m$-gerbe over $M_k$. The
determinant of the relative $\RHom$ complex from $E_k$ to $\cU'_k$ is a line bundle of weight
$\chi(E,\cU_x)=2-2n$ on this gerbe, and it defines the reduction to a $\mu_{2n-2}$-gerbe.

\textup{(c)} Both spaces have dimension $21$, since $h^1(T_M)=h^{1,1}(M)=b_2(M)-2$. Let
$\partial\in(\fm/\fm^2)^\vee$ be such that the corresponding deformation of $M$ over
$\CC[\varepsilon]/(\varepsilon^2)$ is trivial. Then the deformation of the $\mu_{2n-2}$-gerbe is
trivial, so $\cU_1$ induces a deformation of $\cU$ over the trivial deformation of
$\Perf(M,\alpha)$ and the deformation of $\cC$ with Kodaira--Spencer class
$\gamma\in V$ corresponding to $\partial$. By \cite[Lemma~4.8]{Per22}, the obstruction to the
existence of such a deformation is $\gamma_\cU\in\Ext^2(\cU,\cU)$. Hence $\gamma_\cU=0$, and
$\gamma=0$ by Lemma~\ref{lem:ext2}.
\end{proof}

By Proposition~\ref{prop:relmoduli}\textup{(b)}, we may and do assume that $\cU_0=\cU$ and that
$\alpha$ is represented by the class $\alpha_0\in H^2(M,\mu_{2n-2})$; this does not change the
complex $\cE$ up to a twist by $\cN\boxtimes\cN^{-1}$, and it does not change $u$ and $q_M$.

\begin{lemma}\label{lem:polarized}
Let $\cH$ be an ample line bundle on $M$ and $h\coloneqq c_1(\cH)$. Then
$\{\kappa\in H^1(M,T_M)\mid\iota_\kappa h=0\}$ has dimension $20$, and there is a surjective
local homomorphism $R\to R'\coloneqq\CC[[\tau_1,\dots,\tau_{20}]]$ with the following property: for
$R'_k\coloneqq R'/(\tau_1,\dots,\tau_{20})^{k+1}$ and $M'_k\coloneqq M_k\otimes_{R_k}R'_k$, there are
compatible line bundles $\cH_k$ on $M'_k$ with $\cH_0=\cH$, and the image of the
Kodaira--Spencer map of $M_1'$ is $\{\kappa\in H^1(M,T_M)\mid\iota_\kappa h=0\}$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:form} and the proof of Proposition~\ref{prop:invariance}\textup{(c)},
$q_M(\iota_\kappa h,\sigma_M)=-q_M(h,\iota_\kappa\sigma_M)$, the classes $\iota_\kappa\sigma_M$ fill
$H^{1,1}(M)$, and $q_M(h,-)\ne0$ on $H^{1,1}(M)$. Hence the
map $\lambda_h\colon H^1(M,T_M)\to H^2(M,\cO_M)\cong\CC$, $\kappa\mapsto\iota_\kappa h$, is
surjective. We construct local homomorphisms $\rho_k\colon R\to R'_k$ with
$\rho_{k+1}\equiv\rho_k$ modulo $(\tau)^{k+1}$ and line bundles $\cH_k$ on
$M_k\otimes_{R_k,\rho_k}R'_k$. For $k=1$, we choose $\rho_1$ such that the Kodaira--Spencer map
of Proposition~\ref{prop:relmoduli}\textup{(c)} maps its tangent space isomorphically onto
$\ker\lambda_h$; then $\cH$ extends, because the obstruction is the image of the
Kodaira--Spencer class under $\lambda_h$. Assume that $\rho_k$ and $\cH_k$ are constructed, and
put $I'\coloneqq(\tau)^{k+1}/(\tau)^{k+2}$. For a lift $\tilde\rho\colon R\to R'_{k+1}$ of
$\rho_k$, the obstruction to extending $\cH_k$ is a class
$o(\tilde\rho)\in H^2(M,\cO_M)\otimes I'$. Any other lift is $\tilde\rho+\partial$ for a
$\CC$-linear map $\partial\colon\fm/\fm^2\to I'$, and
$o(\tilde\rho+\partial)=o(\tilde\rho)+(\lambda_h\otimes\id)(\partial)$, where we regard
$\partial$ as an element of $H^1(M,T_M)\otimes I'$ by
Proposition~\ref{prop:relmoduli}\textup{(c)}: the obstruction is the product of the Atiyah class
of $\cH_k$ with the class of the extension of $M'_k$. Since $\lambda_h$ is surjective, there is a
lift $\rho_{k+1}$ with $o(\rho_{k+1})=0$. Since $H^1(M,\cO_M)=0$, the extensions $\cH_k$ are
unique, hence compatible.
\end{proof}

\subsection{The polarized family}
\begin{proposition}\label{prop:algebraic}
Let $\cH$ be an ample line bundle on $M$ and $h\coloneqq c_1(\cH)$. There are a smooth connected
affine complex variety $S$ with a point $o\in S(\CC)$, a smooth proper $S$-linear category
$\cC_S$, a smooth projective morphism $M_S\to S$ with a relatively ample line bundle $\cH_S$, a
class $\alpha_S\in H^2(M_S,\mu_{2n-2})$ and an object
$\cU_S\in\cC_S\otimes_S\Perf(M_S,\alpha_S)$ with fibers $(\cC_s,M_s,\cH_s,\alpha_s,\cU_s)$ at
$s\in S(\CC)$, such that the following hold.
\begin{enumerate}
\item $(\cC_o,M_o,\cH_o,\alpha_o,\cU_o)\cong(\cC,M,\cH,\alpha,\cU)$.
\item For every $s\in S(\CC)$, $\cC_s$ is a connected $2$-Calabi--Yau category with
$\HH^1(\cC_s)=0$, and $(M_s,\alpha_s,\cU_s)$ is a simple family of dimension $2n$ in $\cC_s$.
\item The image of the Kodaira--Spencer map $T_oS\to H^1(M,T_M)$ of $M_S$ contains
$\{\kappa\in H^1(M,T_M)\mid\iota_\kappa h=0\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1.} Let $R\to R'$, $M'_k$ and $\cH_k$ be as in Lemma~\ref{lem:polarized}, and let
$\cC'_k\coloneqq\cC_k\otimes_{R_k}R'_k$, with the classes $\alpha_k$ and the objects $\cU_k$
induced by those of Proposition~\ref{prop:relmoduli}. By Grothendieck's existence theorem, there
are a smooth projective morphism $M_{R'}\to\Spec R'$ and a relatively ample line bundle
$\cH_{R'}$ inducing $(M'_k,\cH_k)_k$, and by proper base change there is a class
$\alpha_{R'}\in H^2(M_{R'},\mu_{2n-2})$ inducing $(\alpha_k)_k$. Put
$\cD_{R'}\coloneqq\Perf(M_{R'},\alpha_{R'}^{-1})$ with reductions $\cD_k$, let
$\Phi_k\colon\cD_k\to\cC'_k$ be the functor with kernel $\cU_k$, $\Psi_k\coloneqq\Phi_k^L$, and let
$i_k\colon\id\to\Phi_k\Psi_k$ be the unit.

\emph{Step 2.} We construct compatible morphisms $\pi_k\colon\Phi_k\Psi_k\to\id$ with
$\pi_ki_k=\id$. By Proposition~\ref{prop:K3case}\textup{(a)}, $H^{2l+1}(M,\cO_M)=0$ for all $l$.
Hence the $R'_k$-modules $H^l(M'_k,\cO_{M'_k})$ are free and compatible with base change, and
the same holds for $H^0(M'_k,\omega_{M'_k/R'_k})$. Hence there
are compatible trivializations of $\omega_{M'_k/R'_k}$, so that $\Phi_k^R\cong\Psi_k[2n-2]$
compatibly, with counits inducing $p_k\colon\Phi_k\Psi_k\to\id[2-2n]$. By
Lemma~\ref{lem:split}\textup{(a)}, there is $\zeta\in H^{2n-2}(M,\cO_M)$ with
$p_0[2n-2]\circ m_\zeta\circ i_0=\id$. Choose compatible lifts
$\zeta_k\in H^{2n-2}(M'_k,\cO_{M'_k})$ of $\zeta$. Then $c_k\coloneqq p_k[2n-2]\circ m_{\zeta_k}\circ i_k$ is an element of
$\HH^0(\cC'_k/R'_k)\cong R'_k$ which is $1$ modulo $(\tau)$, and we put
$\pi_k\coloneqq c_k^{-1}p_k[2n-2]\circ m_{\zeta_k}$.

\emph{Step 3.} By Lemma~\ref{lem:spread}, applied to $(\cC'_k)_k$, $\cD_{R'}$, $j_k\coloneqq\Psi_k$,
$p_k\coloneqq\Phi_k$, $\iota_k\coloneqq i_k$ and $\pi_k$, there are $(S,o)$,
$\psi\colon\Spec R'\to S$, $\cC_S$, $M_S$, $\cH_S$, $\alpha_S$ and a functor
$\Phi_S\colon\Perf(M_S,\alpha_S^{-1})\to\cC_S$ inducing these data; let $\cU_S$ be the kernel of
$\Phi_S$. Then \textup{(a)} holds, and \textup{(c)} follows from Lemma~\ref{lem:polarized}. After
shrinking $S$, the fibers $\cC_s$ are connected $2$-Calabi--Yau categories, and
$h_1(\cC_s)=h_1(\cC)=0$ by \cite[Theorem~3.5]{Per22}.

\emph{Step 4.} Let $\cE_S$ be the perfect complex on $M_S\times_SM_S$ with fibers
$\RHom(\cU_y,\cU_x)[1]$. The set $O_1$ of the points at which $\cE_S$ is a vector bundle placed
in degree $0$ is open and contains $M\times M\smallsetminus\delta(M)$. Let $x\in M(\CC)$. In a
neighborhood of $(x,x)$ in $M_S\times_SM_S$, the complex $\cE_S$ is isomorphic to a complex
$\cO\xrightarrow{g}\cO^{2n}\xrightarrow{g'}\cO$ in degrees $-1,0,1$ with $g(x,x)=0=g'(x,x)$. As in the
proof of Lemma~\ref{lem:mark}, $g$ and $g'$ vanish on the relative diagonal, and the entries of
$g$, and those of $g'$, generate its ideal in a neighborhood $O_x$ of $(x,x)$, because this
holds on the fiber over $o$. For a point $(x',y')$ of $O_x$ or of $O_1$ over $s\in S(\CC)$, we get
$\Ext^i(\cU_{y'},\cU_{x'})=0$ for $i<0$, $\Hom(\cU_{y'},\cU_{x'})=0$ if $x'\ne y'$, and
$\Hom(\cU_{x'},\cU_{x'})=\CC$; moreover, the Kodaira--Spencer map of $\cU_s$ at $x'$ is an
isomorphism if $(x',x')\in O_x$, since the derivative of $g$ at $(x',x')$ in the normal
directions of the diagonal is an isomorphism. The complement of $O_1\cup\bigcup_xO_x$ is closed, and
its image in $S$ is a closed subset which does not contain $o$. After shrinking $S$, we get
\textup{(b)}.
\end{proof}

\subsection{The signature of the quadratic form}
\begin{proposition}\label{prop:signature}
Let $h\in H^2(M,\QQ)$ be the class of an ample line bundle. Then $q_M(h,h)>0$, the form $q_M$ is
positive definite on $\RR h\oplus\bigl((H^{2,0}(M)\oplus H^{0,2}(M))\cap H^2(M,\RR)\bigr)$ and
negative definite on $h^\perp\cap H^{1,1}(M)\cap H^2(M,\RR)$. In particular, $q_M$ has signature
$(3,20)$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:fujiki}, $\int_Mh^{2n}$ is a positive multiple of $q_M(h,h)^n$, so
$q_M(h,h)\ne0$, and $q_M(h,h)>0$ if $n$ is odd. If $n$ is even, then
$\int_Mc_2(M)h^{2n-2}$ is a positive multiple of $q_M(h,h)^{n-1}$ by Corollary~\ref{cor:c2}, and
$\int_Mc_2(M)h^{2n-2}\ge0$ by \cite[Theorem~1.1]{Miy87}, because $\omega_M\cong\cO_M$; hence
$q_M(h,h)>0$. Let $\xi\in H^2(M,\RR)$ with $q_M(h,\xi)=0$. By \eqref{eq:fujiki}, we have
$\int_Mh^{2n-1}\xi=0$, and $\int_Mh^{2n-2}\xi^2$ is a positive multiple of
$q_M(h,h)^{n-1}q_M(\xi,\xi)$. By the Hodge--Riemann bilinear relations, $\int_Mh^{2n-2}\xi^2<0$ if
$0\ne\xi\in H^{1,1}(M)$, and $\int_Mh^{2n-2}\xi^2>0$ if
$0\ne\xi\in H^{2,0}(M)\oplus H^{0,2}(M)$. The three subspaces are orthogonal by
Proposition~\ref{prop:form}\textup{(b)}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:K3}\textup{(a)}}
Let $h$ and $(S,o)$, $\cC_S$, $M_S$, $\cU_S$ be as in Proposition~\ref{prop:algebraic}. Let
$B\subset S(\CC)$ be a simply connected open neighborhood of $o$ in the analytic topology, and
identify $H^2(M_s,\QQ)$ with $H^2(M,\QQ)$ by parallel transport for $s\in B$. The class
$u$ of $(M_s,\alpha_s,\cU_s)$ is the restriction of a class on $M_S\times_SM_S$, so
$q_{M_s}=q_M$. By Proposition~\ref{prop:signature}, the real points of
$H^{2,0}(M_s)\oplus H^{0,2}(M_s)$ form a positive definite plane $P_s\subset h^\perp_\RR$, and
$h^\perp_\RR$ has signature $(2,20)$. The map $s\mapsto P_s$ from $B$ to the manifold of the
oriented positive definite planes in $h^\perp_\RR$, which has complex dimension $20$, is
holomorphic, and its differential at $o$ maps $\partial\in T_oS$ to the homomorphism
$H^{2,0}(M)\to h^\perp\cap H^{1,1}(M)$, $\sigma_M\mapsto\iota_\kappa\sigma_M$, where $\kappa$ is the
Kodaira--Spencer class of $\partial$. By Proposition~\ref{prop:algebraic}\textup{(c)} and
Proposition~\ref{prop:form}, this differential is surjective. Hence there is $s\in B$ such that
$P_s=P'\otimes\RR$ for a subspace $P'\subset h^\perp\subset H^2(M,\QQ)$ of dimension $2$. By
Proposition~\ref{prop:form}\textup{(b)}, $V_{M_s}=H^2(M_s,\QQ)\cap H^{1,1}(M_s)$ is the
orthogonal complement of $P'$, of dimension $21$ and signature $(1,20)$. By
Proposition~\ref{prop:algebraic}\textup{(b)} and Proposition~\ref{prop:rankident} for $\cC_s$, the
quadratic space $(N(\cC_s)_\QQ,-\chi)\cong\langle2n-2\rangle\oplus(V_{M_s},q_M)$ has rank $22$ and
signature $(2,20)$. \qed

\medskip
Deformations of the derived category of a K3 surface along the deformations of a moduli space
of sheaves are studied in \cite{MM15}.

\section{Moduli spaces of dimension four}\label{sec:four}

In this section, we prove Theorem~\ref{thm:K3}\textup{(b)}. We keep the assumptions of
Section~\ref{sec:K3} and assume $n=2$: $\cC$ is a connected $2$-Calabi--Yau category with
$\HH^1(\cC)=0$, and $(M,\alpha,\cU)$ is a simple family in $\cC$ such that $M$ is a projective
fourfold. We show that $M$ is of $\mathrm{K3}^{[2]}$-type (Lemma~\ref{lem:type4}), and that
$\cC$ is the category of a twisted K3 surface $X$ if $M\cong X^{[2]}$ and $\rk\NS(X)=1$
(Theorem~\ref{thm:hilbert}).

\subsection{The deformation type}
\begin{lemma}\label{lem:type4}
The fourfold $M$ is an irreducible holomorphic symplectic manifold of
$\mathrm{K3}^{[2]}$-type, and $q_M$ is its Beauville--Bogomolov form.
\end{lemma}
\begin{proof}
By Propositions~\ref{prop:irregularity} and~\ref{prop:K3case}, $h^{1,0}(M)=0$ and
$H^0(M,\Omega^2_M)=\CC\sigma_M$, so $M$ is an irreducible holomorphic symplectic manifold by
\cite[Theorem~1]{Sch22}. Let $\Lambda\coloneqq H^2(M,\ZZ)$, which is a free abelian group of rank
$23$. By Proposition~\ref{prop:fujiki}, $\int_M\xi^4=3q_M(\xi,\xi)^2$ and
$\int_M\xi^2\xi'^2=q_M(\xi,\xi)q_M(\xi',\xi')+2q_M(\xi,\xi')^2$. Since a rational number $c$ with
$3c^2\in\ZZ$ or $2c^2\in\ZZ$ is an integer, $q_M$ is integral on $\Lambda$.

We claim that $\Lambda^\vee/\Lambda$ has order at most $2$, where
$\Lambda^\vee\coloneqq\{\xi\in\Lambda_\QQ\mid q_M(\xi,\Lambda)\subset\ZZ\}$. Let
$g_i\colon\Sigma_i\to M$, $1\le i\le23$, be continuous maps from closed oriented surfaces whose
classes form a basis of $H_2(M,\ZZ)$. Since $H^3(\Sigma_i,\ZZ)=0$, there is a topological line
bundle $L_i$ of weight $-1$ on the pullback of the gerbe $\cM$ to $\Sigma_i$, and
$(g_i\times g_j)^*\cE\otimes(L_i\boxtimes L_j^{-1})$ defines a class $\cE_{ij}$ of rank $2$ in the
topological $K$-theory of $\Sigma_i\times\Sigma_j$ with
$\ch(\cE_{ij})=(2+(g_i\times g_j)^*u_{2,2})\cdot(\exp(\delta_i)\boxtimes\exp(-\delta_j))$ for classes
$\delta_i\in H^2(\Sigma_i,\QQ)$. Since $c_1(\cE_{ij})=2\delta_i\otimes1-1\otimes2\delta_j$ is integral,
the numbers $d_i\coloneqq\int_{\Sigma_i}2\delta_i$ are integers, and
$\int_{\Sigma_i\times\Sigma_j}(g_i\times g_j)^*u_{2,2}
=\int\ch_2(\cE_{ij})+\frac12d_id_j\in\frac12d_id_j+\ZZ$,
because $\int\ch_2(\cE_{ij})=-d_id_j-\int c_2(\cE_{ij})$. Hence the matrix of
$q_M^\vee=-u_{2,2}$ in the basis $([\Sigma_i])_i$ is congruent to $(\frac12d_id_j)_{i,j}$ modulo
integral matrices, and its columns generate a subgroup of $\QQ^{23}/\ZZ^{23}$ of order at most
$2$. This proves the claim.

Let $\Lambda_0\subset\Lambda$ be the subgroup of the classes $\xi$ with $q_M(\xi,\xi)\in2\ZZ$. It
is an even lattice of rank $23$ and index at most $2$ in $\Lambda$, so its discriminant group has
order at most $8$ and is generated by at most $3$ elements, and it has signature $(3,20)$ by
Proposition~\ref{prop:signature}. By \cite[Corollary~1.13.5]{Nik79}, $\Lambda_0$ contains a
hyperbolic plane, that is, there are $l,m\in\Lambda$ with $q_M(l,l)=0=q_M(m,m)$ and
$q_M(l,m)=1$. Then $\int_Ml^4=0$ and $\int_Ml^2m^2=2$, so $M$ is of $\mathrm{K3}^{[2]}$-type by
\cite[Theorem~1.5]{DHMV24}. The Beauville--Bogomolov form $q_B$ of $M$ satisfies
$\int_M\xi^4=3q_B(\xi,\xi)^2$ \cite[Section~9]{Bea83}, so $q_M=\pm q_B$, and $q_M=q_B$ because both
forms are positive on ample classes by Proposition~\ref{prop:signature}.
\end{proof}

\subsection{Rational curves}
\begin{lemma}\label{lem:line}
Let $i_C\colon C\to M$ be a closed immersion with $C\cong\PP^1$ such that the bundle
$T_C^\perp/T_C$ is trivial, where $T_C^\perp\subset T_M|_C$ is the orthogonal complement of $T_C$
with respect to $\sigma_M$. Let $L$ be an invertible $i_C^*\alpha^{-1}$-twisted sheaf on $C$,
$A\coloneqq\Phi(i_{C*}L)$ and $v\coloneqq[\cU_x]$. Then $A$ is a simple object of $\cC$, and
$\pair AA=\frac12\pair vA^2-\int_{C\times C}(i_C\times i_C)^*u_{2,2}$.
\end{lemma}
\begin{proof}
By \eqref{eq:curvechi}, $\RHom(A,A)\cong\RGamma(C\times C,\cE_C\otimes\pr_2^*\omega_C)$ with
$\cE_C\coloneqq(i_C\times i_C)^*\cE\otimes(L\boxtimes L^{-1})$, and the formula for $\pair AA$ is
\eqref{eq:curvepair}. In a neighborhood of a point of the diagonal $\delta(C)$, the complex
$\cE_C$ is the restriction of the complex $\cO\xrightarrow{g}\cO^4\xrightarrow{g'}\cO$ of the proof
of Lemma~\ref{lem:mark}, so $g|_{C\times C}=t\,g_1$ and $g'|_{C\times C}=t\,g_1'$ for a local equation
$t$ of $\delta(C)$. The restrictions of $g_1$ and $g'_1$ to $\delta(C)$ are the inclusion
$T_C\to T_M|_C$ and its dual with respect to $\sigma_M$, so $g_1$ is injective on fibers, $g_1'$
is surjective, and $\ker(g_1')/\im(g_1)$ restricts to $T_C^\perp/T_C$ on $\delta(C)$. Hence
$\cH^{-1}(\cE_C)=0$, $\cH^1(\cE_C)$ is supported on $\delta(C)$, and there is an exact sequence
$0\to\cO_{\delta(C)}(\delta(C))\to\cH^0(\cE_C)\to\cW_C\to0$, where $\cW_C$ is a vector bundle of rank
$2$ on $C\times C$ with $\cW_C|_{\delta(C)}\cong\cO^2$. Therefore $\Ext^i(A,A)=0$ for $i<0$. Since
$\cO_{\delta(C)}(-\delta(C))\cong\omega_C$, the restriction of
$\cW_C\otimes\pr_2^*\omega_C(-k\delta(C))$ to $\delta(C)$ is $\cO_{\PP^1}(-2-2k)^2$ for $k\ge0$, so
$H^0(C\times C,\cW_C\otimes\pr_2^*\omega_C)=0$, and
$\Hom(A,A)=H^0(\delta(C),\cO_{\delta(C)}(\delta(C))\otimes\omega_C)=\CC$.
\end{proof}

\subsection{Hilbert squares}
\begin{theorem}\label{thm:hilbert}
Assume that $M=X^{[2]}$ is the Hilbert scheme of two points on a projective K3 surface $X$
with $\rk\NS(X)=1$. Then $\cC\simeq\Perf(X,\beta)$ for some $\beta\in\Br(X)$.
\end{theorem}
\begin{proof}
\emph{Step 1.} Let $j\colon D\to M$ be the divisor of the non-reduced subschemes, with the
projection $p\colon D=\PP(T_X)\to X$ and the fibers $C_x\coloneqq p^{-1}(x)\cong\PP^1$. By
\cite[Sections~6 and~9]{Bea83} and Lemma~\ref{lem:type4}, $H^2(M,\QQ)=H^2(X,\QQ)\oplus\QQ\delta$
with $2\delta=[D]$, the form $q_M$ is the orthogonal sum of the intersection form of $X$ and
of the form with $q_M(\delta,\delta)=-2$, and $j^*a=2p^*a$ for $a\in H^2(X,\QQ)$,
$\int_{C_x}\delta=-1$, $\int_{C_x}a=0$. Hence
\begin{equation}\label{eq:Cx}
\int_{C_x\times C_y}u_{2,2}=-q_M^\vee([C_x],[C_y])=\tfrac12\quad\text{for all }x,y\in X(\CC).
\end{equation}
Since $H^0(D,\Omega^2_D)=p^*H^0(X,\Omega^2_X)$, the tangent spaces of the curves $C_x$ lie in the
kernel of $\sigma_M|_D$, so $T_{C_x}^\perp=T_D|_{C_x}$ and $T_{C_x}^\perp/T_{C_x}\cong T_xX\otimes\cO_{C_x}$.

\emph{Step 2.} Since $p^*\colon\Br(X)\to\Br(D)$ is an isomorphism, there are $\beta\in\Br(X)$ and
an invertible sheaf $L$ on $D$ twisted by $j^*\alpha^{-1}\cdot p^*\beta^{-1}$. Let
$\Phi_D\colon\Perf(X,\beta)\to\cC$ be the functor $G\mapsto\Phi(j_*(L\otimes p^*G))$, and put
$A_x\coloneqq\Phi_D(k_x)=\Phi(i_{C_x*}(L|_{C_x}))$. By Lemma~\ref{lem:line} and \eqref{eq:Cx},
$A_x$ is simple and $\pair{A_x}{A_x}=\frac12(\pair v{A_x}^2-1)$, so $\pair v{A_x}$ is an odd
integer, independent of $x$. Replacing $L$ by $L\otimes\cO_D(k)$ changes $\pair v{A_x}$ by $2k$, so
we may assume $\pair v{A_x}=1$. Then $\chi(A_x,A_x)=0$ and $\ext^1(A_x,A_x)=2$. For $x\ne y$, the
curves $C_x$ and $C_y$ are disjoint, so $\Ext^i(A_y,A_x)=0$ for $i\notin\{0,1,2\}$ by
\eqref{eq:curvechi}.

\emph{Step 3.} Let $\cK_X$ be the kernel of $\Phi_D^L\Phi_D$, which is a perfect complex on
$X\times X$ twisted by $\beta\boxtimes\beta^{-1}$, with fibers $\RHom(A_x,A_y)[2]$ at $(x,y)$, and
let $T_X\subset H^2(X,\QQ)$ be the orthogonal complement of $\NS(X)_\QQ$, with dual tensor
$q_{T}^\vee\in T_X\otimes T_X$ of the intersection form. We claim that the component of
$\ch_2(\cK_X)$ in $T_X\otimes T_X$ is $q_T^\vee$. By \eqref{eq:curvechi} and the
Grothendieck--Riemann--Roch theorem for $p\times p$, the class $\ch(\cK_X)$ is the image under the
involution exchanging the factors of
\[
(p\times p)_*\bigl((j\times j)^*u\cdot(\varrho_1\boxtimes\varrho_2)\bigr),\qquad
\varrho_1\coloneqq\exp(d)\td(T_{D/X}),\quad\varrho_2\coloneqq\exp(-d)\ch(\omega_{D/X})\td(T_{D/X}),
\]
where $d\coloneqq\frac12j^*\ell_1+c_1(L)$. As in Step~3 of the proof of
Proposition~\ref{prop:rankident}, the components of degree $0$ of $p_*\varrho_1$ and
$p_*\varrho_2$ are $\frac12\pair v{A_x}=\frac12$ and $-\frac12$. Since $\cE$ is a vector bundle of rank
$2$ on $M\times M\smallsetminus\delta(M)$, the class $u_{(3)}$ vanishes there, hence
$u_{(3)}=0$, because $H^6(M\times M,\QQ)\to H^6(M\times M\smallsetminus\delta(M),\QQ)$ is
injective. By Lemma~\ref{lem:uformula}\textup{(b)}, we get $L_2=0$ and
$u_{4,4}=\frac12p\otimes p$, so the components of $u$ in $H^i(M,\QQ)\otimes H^{i'}(M,\QQ)$ with
$i,i'\le4$ are $2$, $p\otimes1$, $1\otimes p$, $-q_M^\vee$ and $\frac12p\otimes p$. The classes
$j^*p$, $j^*\delta$, $\varrho_1$, $\varrho_2$ and the pullbacks of the elements of $\NS(X)_\QQ$ are
Hodge classes on $D$, and $p_*$ maps the Hodge classes in $H^4(D,\QQ)$ to $\NS(X)_\QQ$. Hence the
component of $\ch_2(\cK_X)$ in $T_X\otimes T_X$ is that of
$(p\times p)_*\bigl(-4(p\times p)^*q_T^\vee\cdot(\varrho_1\boxtimes\varrho_2)\bigr)$, which is
$-4\cdot\frac12\cdot(-\frac12)\,q_T^\vee=q_T^\vee$.

\emph{Step 4.} We claim that $\KS_x\colon T_xX\to\Ext^1(A_x,A_x)$ is an isomorphism for all $x$. By
\cite[Lemma~2.4]{HP24}, there is a finite flat surjective morphism $f_X\colon Y_X\to X$ from a
smooth projective surface with $f_X^*\beta=0$. We apply Lemma~\ref{lem:formcomponent} to the
family $\cV'$ on $Y_X$ obtained from the kernel of $\Phi_D$ by pullback and by a twist with an
invertible twisted sheaf: the corresponding kernel is the pullback of $\cK_X$ twisted by line
bundles on the two factors, and $\sigma'=f_X^*\sigma_D$ for the two-form $\sigma_D$ on $X$ with
$\sigma_D(w,w')=\tr_{A_x}(\KS_x(w)\circ\KS_x(w'))$. By Step~3, the component of $\ch_2(\cK_X)$ in
$H^{0,2}(X)\otimes H^{2,0}(X)$ is that of $q_T^\vee$, which is nonzero. Hence $\sigma_D\ne0$, so
$\sigma_D$ has no zeros, and $\KS_x$ is injective. Since $\ext^1(A_x,A_x)=2$, the claim follows.

\emph{Step 5.} Let $P_0$ be the cone of the morphism $\delta_*\cO_X\to\cK_X$ defined by the unit
of the adjunction, where $\delta_*\cO_X$ is the kernel of the identity. For $x\in X(\CC)$, the map
$\Ext^i(k_x,k_x)\to\Ext^i(A_x,A_x)$ induced by $\Phi_D$ is an isomorphism for all $i$, by Steps~2
and~4 and as in the proof of Lemma~\ref{lem:surface}. Hence the support of $P_0$ is disjoint from
$\delta(X)$. Since $\NS(X\times X)_\QQ=\pr_1^*\NS(X)_\QQ\oplus\pr_2^*\NS(X)_\QQ$ and $\rk\NS(X)=1$,
every nonzero effective divisor on $X\times X$ restricts to an ample divisor on $\delta(X)$. Hence
the support of $P_0$ has codimension at least $2$. By Step~2, $P_0$ has Tor-amplitude in
$[-2,0]$. Since $\cE xt^i(G,\cO_{X\times X})=0$ for every coherent sheaf $G$ whose support has
codimension greater than $i$, the dual of $P_0$ has cohomology sheaves in degrees $0,1,2$ with
supports of codimension at least $2$, and dualizing again we see that $P_0$ is a sheaf whose
support, if nonempty, has a component of codimension $2$. Then $\ch_2(P_0)$ is the class of a
nonzero effective cycle $Z$ of codimension $2$ with $Z\cap\delta(X)=\emptyset$.

\emph{Step 6.} We have $\ch_2(P_0)=\ch_2(\cK_X)-[\delta(X)]$, and the component of
$[\delta(X)]$ in $T_X\otimes T_X$ is $q_T^\vee$. By Step~3, the component of $\ch_2(P_0)$ in
$T_X\otimes T_X$ vanishes, and its components in $T_X\otimes\NS(X)_\QQ$ and in
$\NS(X)_\QQ\otimes T_X$ vanish because $T_X$ contains no nonzero Hodge class. Hence
$[Z]=a\,[\mathrm{pt}]\otimes1+b\,h_X\otimes h_X+c\,1\otimes[\mathrm{pt}]$ for an ample generator
$h_X$ of $\NS(X)_\QQ$ and $a,b,c\in\QQ$. Intersecting $Z$ with $\pr_2^*h_X^2$, with
$\pr_1^*h_X\cdot\pr_2^*h_X$ and with $\pr_1^*h_X^2$, we get $a,b,c\ge0$, and $(a,b,c)\ne0$ because
$Z$ is a nonzero effective cycle. Then $\int_{X\times X}[Z]\cdot[\delta(X)]=a+b\int_Xh_X^2+c>0$, which
contradicts $Z\cap\delta(X)=\emptyset$. Therefore $P_0=0$, the functor $\Phi_D$ is fully
faithful, and it is an equivalence as in the proof of Lemma~\ref{lem:surface}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:K3}\textup{(b)}}
Let $\cH$ be an ample line bundle on $M$ whose class $h$ is primitive in $H^2(M,\ZZ)$, and let
$(S,o)$, $\cC_S$, $M_S$, $\cH_S$, $\cU_S$ be as in Proposition~\ref{prop:algebraic}. By
Lemma~\ref{lem:type4}, the fibers $(M_s,\cH_s)$ are polarized irreducible holomorphic symplectic
fourfolds of $\mathrm{K3}^{[2]}$-type, of constant degree and divisibility. Their moduli space
$\mathscr M$ is an irreducible quasi-projective variety of dimension $20$ \cite[Section~3.1]{DM19}.
By the proof of Theorem~\ref{thm:K3}\textup{(a)}, the period map of $M_S$ has a surjective
differential at $o$, so the image of the classifying morphism $S\to\mathscr M$ has dimension
$20$ and contains a nonempty open subset of $\mathscr M$. By \cite[Propositions~7.1
and~7.9]{DM19}, $\mathscr M$ contains infinitely many hypersurfaces whose very general points
correspond to the Hilbert squares $X^{[2]}$ of K3 surfaces $X$ with $\rk\NS(X)=1$. Hence there is
$s\in S(\CC)$ with $M_s\cong X^{[2]}$ for such a surface $X$. By
Proposition~\ref{prop:algebraic}\textup{(b)} and Theorem~\ref{thm:hilbert},
$\cC_s\simeq\Perf(X,\beta)$ for some $\beta\in\Br(X)$. Hence $\cC\simeq\cC_o$ is deformation
equivalent to $\Perf(X,\beta)$, and to $\Perf(X')$ for a projective K3 surface $X'$ by
Proposition~\ref{prop:untwist}\textup{(a)}. \qed

\medskip
Steps~5 and~6 of the proof of Theorem~\ref{thm:hilbert} replace the vanishing of
$\Ext^\bullet(A_x,A_y)$ for $x\ne y$ in the criterion of \cite[Theorem~1.1]{Bri99} by a
computation of the class $\ch_2(\cK_X)$.

\end{document}